\documentclass[10pt,a4paper]{article}

\newcommand{\PaperSideMargin}{25mm}
\newcommand{\PaperTopMargin}{25mm}
\newcommand{\PaperBottomMargin}{25mm}
\newcommand{\PaperLineStretch}{1.00}
\usepackage[left=\PaperSideMargin,right=\PaperSideMargin,
  top=\PaperTopMargin,bottom=\PaperBottomMargin,footskip=10mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx,booktabs}
\usepackage{aliascnt}
\usepackage[hidelinks]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newcommand{\SharedTheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}%
}
\SharedTheorem{lemma}{Lemma}
\SharedTheorem{proposition}{Proposition}
\SharedTheorem{corollary}{Corollary}
\SharedTheorem{conjecture}{Conjecture}
\SharedTheorem{claim}{Claim}

\theoremstyle{definition}
\SharedTheorem{definition}{Definition}
\SharedTheorem{problem}{Problem}

\theoremstyle{remark}
\SharedTheorem{remark}{Remark}

\Crefname{theorem}{Theorem}{Theorems}
\Crefname{lemma}{Lemma}{Lemmas}
\Crefname{proposition}{Proposition}{Propositions}
\Crefname{corollary}{Corollary}{Corollaries}
\Crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{claim}{Claim}{Claims}
\Crefname{definition}{Definition}{Definitions}
\Crefname{problem}{Problem}{Problems}
\Crefname{remark}{Remark}{Remarks}

\numberwithin{equation}{section}
\makeatletter
\renewcommand{\@maketitle}{%
  \newpage
  \null\vspace{-0.5em}%
  \begin{center}%
    {\Large\bfseries\@title\par}%
    \vskip 0.9em
    {\begin{tabular}[t]{c}\@author\end{tabular}\par}%
    \ifx\@date\@empty\else\vskip 0.6em{\small\@date\par}\fi
  \end{center}%
  \par\vspace{0.4em}%
}
\makeatother

\newcommand{\AuthorNote}[3]{%
  \thanks{#1. Email: \href{mailto:#2}{\nolinkurl{#2}}. #3}%
}
\newcommand{\keywords}[1]{%
  \par\smallskip\noindent\textbf{Keywords:} #1%
}

\usepackage{enumitem}
\setlist{leftmargin=*,topsep=.4em,itemsep=.2em}
\allowdisplaybreaks[2]
\newcommand{\eint}{\mathop{\textstyle\int}\nolimits_{\!E}}
\newcommand{\vint}{\mathop{\textstyle\int}\nolimits_{\!V}}

\newcommand{\F}{\mathbb F_2^2}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\mathbin{\dot\cup}}

\newcommand{\ind}{\mathbf 1}
\hypersetup{bookmarksnumbered=true,pdfauthor={Jianfeng Hou and Yixiao Zhang},
  pdftitle={Latin square completion and avoidance via triangle decompositions},
  pdfkeywords={Partial Latin squares, avoidable arrays, tripartite graphs, fractional triangle decompositions, Daykin\textendash{}H\"aggkvist conjecture}}
\title{Latin square completion and avoidance\\ via triangle decompositions}
\author{%
  Jianfeng~Hou\AuthorNote
    {Center for Discrete Mathematics, Fuzhou University, Fuzhou, China}
    {jfhou@fzu.edu.cn}{}%
  \and
  Yixiao~Zhang\AuthorNote
    {Center for Discrete Mathematics, Fuzhou University, Fuzhou, China}
    {fzuzyx@gmail.com}{}%
}
\date{\today}
\begin{document}
\maketitle

\begin{abstract}
We prove a triangle decomposition theorem for tripartite graphs with
forbidden triangles and apply it to Latin square completion and avoidance.
Let $n$ be sufficiently large and let $P$ be a partial Latin square of
order $n$ with at most $p$ entries in each row and column and at most $p$
occurrences of each symbol. Let $A$ be an $n\times n$ array that forbids
at most $f$ symbols in each cell and each symbol at most $f$ times in any
row or column. If no entry of $P$ is forbidden by $A$ and
$p+f\le\lfloor n/4\rfloor$, then $P$ has a completion avoiding $A$.

We determine the exact thresholds for three related problems.
\begin{enumerate}[label=\textup{(\roman*)},parsep=0pt]
\item We settle the triangle case of a conjecture of Barber, K\"uhn, Lo,
Osthus and Taylor~\cite{BKLOT} with a necessary parity correction.
For locally balanced tripartite graphs with $n$ vertices in each class,
we determine the exact minimum partite degree threshold for a triangle
decomposition and characterize all exceptions at the conjectured bound.

\item We prove the conjecture of Daykin and H\"aggkvist~\cite{DH} that
every partial Latin square of order $n$ in which each row, column and
symbol occurs in at most $\lfloor n/4\rfloor$ entries can be completed.

\item We determine the exact threshold for the general form of
H\"aggkvist's avoidance problem~\cite{Hagg}. For $f\le\lfloor n/4\rfloor$,
an $n\times n$ array is avoidable if each cell forbids at most $f$ symbols
and each symbol is forbidden at most $f$ times in any row or column.
This bound is sharp. We also determine the exact threshold in the original
setting, where each cell forbids exactly $f$ symbols.
\end{enumerate}
Our proof uses a local criterion for fractional triangle decompositions.
We also determine the sharp thresholds for fractional Latin square
avoidance and fractional Steiner triple systems. For $r\ge4$, we give
sufficient degree conditions for $K_r$-decompositions of ordinary graphs
and locally balanced $r$-partite graphs.
\end{abstract}

\section{Introduction}\label{sec:introduction}

A \emph{Latin square} of order $n$ is an $n\times n$ array in which each
of $n$ symbols occurs once in each row and column. In a \emph{partial
Latin square}, cells may be empty and each symbol occurs at most once in
each row and column. When can we complete a partial Latin square while
avoiding a given set of entries?

Let $X,Y,Z$ be disjoint sets indexing the rows, columns and symbols,
respectively. Identify the symbol $z$ in cell $(x,y)$ with the triple
$xyz$. For a partial Latin square $P\subseteq X\times Y\times Z$, let
$\Delta(P)$ be the largest of its row sizes, column sizes and symbol
multiplicities.

A \emph{forbidden array} $A\subseteq X\times Y\times Z$ is
\emph{compatible} with $P$ if $P\cap A=\varnothing$. A Latin square
avoids $A$ if it is disjoint from $A$. We call $A$ \emph{avoidable} if
such a square exists. Write $m(A)$ for the maximum, over all pairs
from distinct classes, of the number of triples of $A$ containing the pair.

Andr\'en, Casselgren and Markstr\"om~\cite{ACM} proved that for some
constants $\alpha,\beta>0$, every partial Latin square $P$ with
$\Delta(P)\le\alpha n$ has a completion avoiding any given compatible
array $A$ with $m(A)\le\beta n$.

\begin{theorem}\label{thm:unified}
For all sufficiently large $n$, if $P$ and $A$ are compatible and
\[
                 \Delta(P)+m(A)\le\lfloor n/4\rfloor,
\]
then $P$ has a completion avoiding $A$. The bound is sharp for both
$A=\varnothing$ and $P=\varnothing$.
\end{theorem}

We deduce Theorem~\ref{thm:unified} from a triangle decomposition theorem
for tripartite graphs with forbidden triangles. We determine the exact
thresholds for three related problems.

\subsection{Triangle decompositions of tripartite graphs}\label{subsec:tripartite}

A \emph{$K_r$-decomposition} of a graph $G$ is a partition of $E(G)$ into
copies of $K_r$. A necessary condition for an $r$-partite graph $G$ to
have a $K_r$-decomposition is that each vertex $v$ has the same degree
$d_{\rm p}(v)$ into each of the other classes. We call such a graph
\emph{locally balanced} and write $\hat\delta(G)=\min_v d_{\rm p}(v)$
for its minimum partite degree. We call the bipartite graphs between
pairs of classes the \emph{layers} of $G$. Local balance implies that all
layers have the same number of edges.

Barber, K\"uhn, Lo, Osthus and Taylor~\cite[Conjecture~1.3]{BKLOT}
conjectured that, for fixed $r\ge3$ and sufficiently large $n$, every
locally balanced $r$-partite graph $G$ with $n$ vertices in each class
and $\hat\delta(G)\ge(1-1/(r+1))n$ has a $K_r$-decomposition. As they
noted, this conjecture was implicit in Gustavsson's 1991
thesis~\cite{Gustavsson}. For triangles the conjectured bound is
$\hat\delta(G)\ge3n/4$ (see also~\cite[Conjecture~1.5]{DHLP}
and~\cite[Conjecture~1.1]{ABLP}).

A fractional triangle decomposition assigns nonnegative weights to
triangles so that the weights through each edge sum to one. For $r=3$,
Barber et al.~\cite{BKLOT} showed that the asymptotic
minimum partite degree thresholds for triangle decompositions and
fractional triangle decompositions coincide. For the fractional problem,
He and Cheng~\cite{HC} proved that $\hat\delta(G)\ge4n/5$ suffices,
and Allsop, Bowtell, Lesgourgues and Petrova~\cite{ABLP} proved that
$\hat\delta(G)\ge(0.769-\eta)n$ suffices for some $\eta>0$.

At $\hat\delta(G)=3n/4$, a parity obstruction may prevent an integral
triangle decomposition. For an integer
$t\ge1$, partition the classes $X,Y,Z$ of $K_{4t,4t,4t}$ into groups
$X_i,Y_i,Z_i$, respectively, of size $t$ for $0\le i\le3$. For a
permutation $\pi$ of $\{0,1,2,3\}$, let $G_\pi(t)$ be the graph obtained
by deleting the complete bipartite graphs
\[
           X_iY_i,\qquad Y_iZ_i,\qquad X_iZ_{\pi(i)}
           \qquad (0\le i\le3).
\]
The obstruction occurs when $\pi$ is a transposition and $t$ is odd.
We also allow a family of forbidden triangles.

\begin{theorem}\label{thm:main}
Let $n$ be sufficiently large and let $G$ be a locally balanced
tripartite graph with $n$ vertices in each class. Set
$p=n-\hat\delta(G)$. Let $\mathcal F$ be a family of triangles of $G$
such that each edge lies in at most $f$ members of $\mathcal F$, where
$f\ge0$. Suppose that $p+f\le n/4$. Then $G$ has a triangle decomposition
avoiding $\mathcal F$ unless $n=4t$ with $t$ odd and $G$ is isomorphic,
up to a permutation of the classes, to $G_{(0\,1)}(t)$. In this case
$f=0$ and $G$ has no triangle decomposition.
\end{theorem}

Taking $f=0$ settles the triangle case of the conjecture of Barber et al.
with a necessary parity correction. Let $D(n)$ be the least nonnegative
integer $d$ such that every locally balanced tripartite graph with $n$
vertices in each class and minimum partite degree at least $d$ has a
triangle decomposition.

\begin{corollary}\label{cor:threshold}
For all sufficiently large $n$,
\[
 D(n)=\left\lceil\frac{3n}{4}\right\rceil+\mathbf 1_{\{n\equiv4\pmod8\}}.
\]
\end{corollary}

For odd $t$, the graph $G_{(0\,1)}(t)$ has minimum partite degree $3t$
and no triangle decomposition (Proposition~\ref{prop:obstruction}).
This accounts for the extra unit when $n\equiv4\pmod8$. We prove
Corollary~\ref{cor:threshold} in Section~\ref{sec:threshold}.

A Latin square corresponds to a triangle decomposition of $K_{n,n,n}$
with classes $X,Y,Z$. Each entry $xyz$ gives a triangle, and each pair
from distinct classes lies in exactly one such triangle.

\begin{proof}[Proof of Theorem~\ref{thm:unified} assuming Theorem~\ref{thm:main}]
Delete the edges of the triangles in $P$ from $K_{n,n,n}$. The remaining
graph $G$ is locally balanced with $p=\Delta(P)$. Forbid the triangles
of $G$ that belong to $A$ and take $f=m(A)$.

The deleted edges have a triangle decomposition. In the tripartite
complement of $G_{(0\,1)}(t)$ no edge of $X_0Y_0$ lies in a
triangle, since the neighbourhoods of its endpoints in $Z$ are $Z_1$
and $Z_0$, respectively. Thus the exception in Theorem~\ref{thm:main} cannot occur.
Apply the theorem and restore the triangles in $P$. Since $P\cap A=\varnothing$, the resulting Latin square avoids $A$. For sharpness, see
Section~\ref{sec:threshold} when $A=\varnothing$ and
Proposition~\ref{upper} when $P=\varnothing$.
\end{proof}

\subsection{Completion of partial Latin squares}\label{subsec:completion}

Daykin and H\"aggkvist~\cite{DH} conjectured that every partial Latin
square $P$ of order $n$ with $\Delta(P)\le n/4$ can be completed.
For sufficiently large $n$, Barber et al.~\cite{BKLOT} proved this
under the condition $\Delta(P)\le(1/25-\varepsilon)n$ for any fixed
$\varepsilon>0$. Allsop, Bowtell, Lesgourgues and Petrova~\cite{ABLP}
proved that $\Delta(P)\le0.231n$ suffices for large $n$.

\filbreak
Taking $A=\varnothing$ in Theorem~\ref{thm:unified} proves the
Daykin--H\"aggkvist conjecture for all sufficiently large orders.

\begin{corollary}\label{cor:completion}
For all sufficiently large $n$, every partial Latin square $P$ of order
$n$ with $\Delta(P)\le\lfloor n/4\rfloor$ can be completed. This bound
is sharp.
\end{corollary}

A fractional completion of $P$ assigns nonnegative weights to all
triples, with weight one on each triple of $P$ and total weight one
through each pair from distinct classes. For $4\mid n$ and $n\ge8$,
Allsop et al.~\cite{ABLP} constructed a partial Latin square $P$ with
$\Delta(P)=n/4+1$ and no fractional completion. The construction for the
lower bound on $D(n)$ in Section~\ref{sec:threshold} gives such a $P$
with $\Delta(P)=\lfloor n/4\rfloor+1$ for every $n\ge8$.

\subsection{Avoidance of arrays}\label{subsec:avoidance}

H\"aggkvist~\cite[p.~254]{Hagg} considered arrays $A$ of order $n$ with
exactly $m$ forbidden symbols in each cell and each symbol forbidden
at most $m$ times in each row and column. Each row contains $nm$
forbidden entries, so each symbol is forbidden exactly $m$ times in
that row. The same holds for columns. Thus every pair from distinct
classes lies in exactly $m$ triples of $A$. We call such an array
\emph{$m$-regular}. H\"aggkvist conjectured that there is a constant
$c>0$ such that every $m$-regular array with $m\le cn$ is avoidable.
He suggested that $c=1/3$ might suffice.

In the general version, each cell contains at most $m$ forbidden
symbols and the row and column restrictions are unchanged. Equivalently,
$m(A)\le m$.
Cutler and \"Ohman~\cite[Conjecture~10]{CO} conjectured that every such
array of order $cm$ is avoidable for $m\ge2$ and $c\ge3$.
Let $a(n)$ be the largest integer $m$ such that every array $A$ of order
$n$ with $m(A)\le m$ is avoidable. Andr\'en's
conjecture~\cite[Conjecture~4.2(b)]{Andren} would give
$a(n)\ge\lfloor n/3\rfloor$ for $n>3$. By the results of Andr\'en~\cite{Andren}
and Andr\'en, Casselgren and \"Ohman~\cite{ACO}, $a(n)=\Omega(n)$.

For the original problem, let $a_{\rm reg}(n)$ be the largest integer
$r$ such that every $m$-regular array of order $n$ is avoidable for
each $0\le m\le r$. We determine both thresholds.

\begin{theorem}\label{thm:array-thresholds}
For all sufficiently large $n$, the following hold.
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*),parsep=0pt]
\item\label{it:general-avoidance} $a(n)=\lfloor n/4\rfloor$.
\item\label{it:regular-avoidance}
$\displaystyle a_{\rm reg}(n)=\lfloor n/4\rfloor+
 \begin{cases}
  1 & \text{if }n\equiv 0,2,5,7\pmod 8,\\
  2 & \text{if }n\equiv 1,3,4,6\pmod 8.
 \end{cases}$
\end{enumerate}
\end{theorem}

For part~\ref{it:general-avoidance}, taking $P=\varnothing$ in
Theorem~\ref{thm:unified} gives the lower bound. For every $n$,
Proposition~\ref{upper} gives an array $A$ with
$m(A)=\lfloor n/4\rfloor+1$ that meets every Latin square an odd number
of times. This gives the upper bound. In particular,
$m(A)\le\lfloor n/3\rfloor$ for $n\ge9$, and for $n=3m$ the same
construction gives $m(A)\le m$ for every $m\ge2$.

We prove part~\ref{it:regular-avoidance} in
Section~\ref{subsec:regular-arrays}. For all sufficiently large $n$,
the construction there gives an unavoidable $m$-regular array with
$m=a_{\rm reg}(n)+1\le\lfloor n/3\rfloor$.

\subsection{Outline of the proof}\label{subsec:outline}

We outline the proof of Theorem~\ref{thm:main}. Call a triangle
\emph{allowed} if it does not belong to $\mathcal F$. In
Section~\ref{sec:frac} we prove a local criterion for a fractional
decomposition into allowed triangles. To apply it, note that for either
ordering of an edge $uv$, the number of allowed triangles containing
$uv$ is at least
\[
 d_{\rm p}(u)+d_{\rm p}(v)-n-f
 \ge \tfrac23d_{\rm p}(u)+\tfrac13(n-4p-3f)
 \ge \tfrac23d_{\rm p}(u)+f/3.
\]
Given any sequence with $n\to\infty$, we may pass to a subsequence
on which either $f=\Omega(n)$ or $f=o(n)$.
When $f=\Omega(n)$, the above bound gives enough slack to assign weight of order
$1/n$ to every allowed triangle. When $f=o(n)$, we use the dual
inequality from Section~\ref{subsec:weighted-proof} to obtain the same
weight bounds outside two extremal cases (Section~\ref{sec:stability}).
In each extremal case, every layer has $n^2/4-o(n^2)$ missing pairs. In the
binary case each class splits into two nearly equal sets labelled $+$
and $-$, and almost all missing pairs join vertices of the same sign.
In the nine-cycle case the vertices split into nine nearly equal
groups $V_0,\ldots,V_8$ in cyclic order. The groups $V_i$ and $V_j$
lie in the same class if and only if $i\equiv j\pmod3$. Almost all
missing pairs join consecutive groups.

In Sections~\ref{sec:nonext} and~\ref{sec:down} we use these weights
and iterative absorption to find a decomposition when $f=\Omega(n)$
or when $f=o(n)$ and the graph is non-extremal. In the latter case we
use paths in the links and alternating four-cycles to absorb the
remaining edges. For $f=\Omega(n)$ we use exchanges in common links.
When a parity condition prevents us from absorbing triangles one at a
time, we absorb them in pairs.

For $f=o(n)$ it remains to treat the two extremal cases. We orient
edges with prescribed indegrees to split the problem into smaller
locally balanced graphs to which Theorem~\ref{thm:transfer} applies.
In Section~\ref{sec:splitting} we complete the decomposition in the
nine-cycle case. In the binary case the indegree conditions lead to
the parity obstruction in Theorem~\ref{thm:main}
(Sections~\ref{sec:near} and~\ref{sec:proof-main}).

For $G=K_{n,n,n}$ the same absorption argument characterizes the
unavoidable arrays with $m(A)\le n/4+O(1)$ for large $n$
(Theorem~\ref{thm:down}\textup{(K)}). Each such array contains all
zero-sum triples for some labelling of the vertices by $\mathbb F_2^2$
using all four labels in each class. Every Latin square meets this set
of zero-sum triples an odd number of times.
In Section~\ref{subsec:regular-arrays} we use this description to bound
$m$ from below for unavoidable $m$-regular arrays and construct arrays
attaining the bound. This proves
Theorem~\ref{thm:array-thresholds}\textup{\ref{it:regular-avoidance}}.

In Section~\ref{subsec:latin-arrays} we show that the fractional
avoidance threshold is $\lfloor n/3\rfloor$ for every $n$.
In Sections~\ref{subsec:frac-sts} and~\ref{subsec:cliques} we prove a
conjecture of Lee~\cite[Conjecture~5.1]{Zheng} on fractional Steiner
triple systems and give degree conditions for $K_r$-decompositions
when $r\ge4$.

\section{Weighted fractional decompositions}\label{sec:frac}

Let $\mathcal T$ be a family of allowed triangles in a graph $G$. For
$uv\in E(G)$, let $t_{\mathcal T}(uv)$ be the number of triangles in
$\mathcal T$ containing $uv$. A fractional decomposition using
$\mathcal T$ assigns nonnegative weights to its triangles so that the
weights through each edge of $G$ sum to one.

\begin{theorem}\label{thm:local}
Let $G$ be a graph and $\mathcal T$ a family of its triangles. Take
$d(v)=d_G(v)$ in general. If $G$ is tripartite and locally balanced,
one may instead take $d(v)=d_{\rm p}(v)$. If every edge $uv$ satisfies
\[
                t_{\mathcal T}(uv)\ge\tfrac23\max\{d(u),d(v)\},
\]
then $G$ has a fractional triangle decomposition using $\mathcal T$.
\end{theorem}

The factor $2/3$ is sharp in both cases (see
Sections~\ref{subsec:latin-arrays} and~\ref{subsec:frac-sts}).
We deduce Theorem~\ref{thm:local} in Section~\ref{subsec:graph-demands}
from a weighted version. We allow nonconstant pair demands to reserve
weight on each allowed triangle and, in Section~\ref{subsec:cliques},
to condition on a vertex of a larger clique.

\subsection{Notation and the weighted theorem}\label{subsec:weighted-statement}

We identify a graph $F$ with its edge set and write $|F|$ for its size. In tripartite graphs, we consider only pairs and triples whose vertices lie in distinct classes. Packings consist of edge-disjoint triangles. Paths are simple. We may discard finitely many terms of a sequence and, in proofs by contradiction, pass to subsequences. All estimates for individual vertices or pairs are uniform. For a nonnegative sequence $J$, we write $a=o(J)$ if $|a|\le\varepsilon_n J$ for some $\varepsilon_n\to0$. In a hierarchy, $a\ll b$ means that $a$ is sufficiently small in terms of $b$ and the constants to its right.

Assign a positive mass to each vertex in the finite sets $X,Y,Z$. Integrals are finite sums with respect to these measures or their products. Write $\vint$ and $\eint$ for the sums of integrals over the three classes and the three unordered pairs of classes, respectively. A symmetric density $W$ on cross-pairs is \emph{locally balanced} if, for $i\in I$ and the other classes $J,K$,
\[
 \int_J W_{ij}\,dj=\int_K W_{iz}\,dz=:d_i .
\]
A triple density $w$ realizes $W$ if its three pair marginals agree with $W$. That is, $\int_K w(i,j,z)\,dz=W_{ij}$ on every pair, with the coordinates ordered by class.

Fix a locally balanced $W\ge0$. We call a pair active if $W_{ij}>0$. Let $\mathcal T$ be any family of triples all of whose pairs are active, and let $\chi_{ijz}$ denote its indicator. For an active pair $ij$ put
\begin{equation}\label{eq:weighted-codegree}
 b_{ij}(z)=\chi_{ijz}\min\{W_{iz},W_{jz}\},
 \qquad c_{ij}=\int_K b_{ij}(z)\,dz .
\end{equation}
With counting measure and an edge indicator as the demand, $c_{ij}$ counts the allowed extensions of $ij$. At a vertex $i\in I$ let
\[
 s_i=\tfrac12\left(\min_{j\in J:W_{ij}>0}c_{ij}
                +\min_{z\in K:W_{iz}>0}c_{iz}\right)
\]
if $d_i>0$, and set $s_i=0$ otherwise. We can average the two minima because the auxiliary weighting in the proof is locally balanced.
\goodbreak
\begin{theorem}\label{thm:weighted}
If $s_i\ge 2d_i/3$ at every vertex, then $W$ is realized by a nonnegative triple density supported on $\mathcal T$.
\end{theorem}

The demands may exceed one and the classes may have different masses. The simpler condition $c_{ij}\ge(2/3)\max\{d_i,d_j\}$ on each active pair suffices.

\subsection{The Proof of Theorem~\ref{thm:weighted}}\label{subsec:weighted-proof}

In the dual argument, two rows contribute to the coefficient of each pair. The next inequality bounds their combined contribution and gives the extra term needed for stability in Section~\ref{sec:stability}.

For $0<\eta<1$, call a nonnegative triple $(a,b,c)$ \emph{separated} if its maximum is positive and its minimum is at most $1-\eta$ times its maximum. Write $E_\eta(a,b,c)$ for the indicator of separation.
\begin{lemma}\label{lem:scalar}
For every $0<\eta<1$ there is a $\gamma_\eta>0$ such that, with
\[
 L_\eta(a,b;c)=\frac{3(a^2+b^2)}{4(a^3+b^3+c^3)}
       \big(1+\gamma_\eta E_\eta(a,b,c)\big),\qquad L_\eta(0,0;0)=0,
\]
we have $aL_\eta(a,b;c)+cL_\eta(c,d;a)\le1$ for all $a,b,c,d\ge0$, with equality precisely when $a=b=c=d>0$.
\end{lemma}
\begin{proof}
The case $a=c=0$ is immediate. Assume $a+c>0$. Put $u=3a(a^2+b^2)/(2(a^3+b^3+c^3))$ and define $v$ similarly with $(c,d,a)$ in place of $(a,b,c)$. For $B(x)=2x^3/(1+3x^2)$ we have $B(u)\le a^3/(a^3+c^3)$, since
\[
 a^3(1+3u^2)-2u^3(a^3+c^3)=(a-ub)^2(a+2ub).
\]
Similarly $B(v)\le c^3/(a^3+c^3)$. Thus $B(u)+B(v)\le1$. As $B$ is strictly increasing on $[0,\infty)$, $B(2)>1$ and
\[
 B(u)+B(2-u)-1=\frac{3(u-1)^4}{(1+3u^2)(1+3(2-u)^2)},
\]
we have $u+v\le2$, with equality only at $u=v=1$.

Normalize $a^3+c^3=1$. If $u+v\to2$, compactness of $[0,2]^2$ gives $u,v\to1$ and the bounds on $B(u),B(v)$ give $a^3,c^3\to1/2$. The square identities then force $b-a,d-c\to0$. Thus if either triple is separated, $u+v\le2-\delta_\eta$ for some $\delta_\eta>0$. Taking $\gamma_\eta=\delta_\eta/4$ gives strict inequality in this case. Otherwise equality holds exactly when $a=b=c=d>0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:weighted}]
Assume $W\ne0$. The cone of demands realized by nonnegative densities supported on $\mathcal T$ is closed since it is generated by the pair marginals of finitely many allowed triples. By separation with respect to $\langle A,B\rangle=\eint AB$, it suffices to show that for prices $\phi$ on active pairs, extended by zero elsewhere, satisfying
\[
 f(i,j,z)=\phi_{ij}+\phi_{jz}+\phi_{zi}\ge0
 \quad\text{for }ijz\in\mathcal T,
\]
we have $D=\eint W\phi\ge0$.

Minimize
\begin{equation}\label{eq:quartic}
 \eint\phi Q+\tfrac14\vint k_i^4
\end{equation}
over nonnegative locally balanced densities $Q$ on active pairs, where $k_i$ is the common degree of $Q$ at $i$. A minimum exists by coercivity, since $\eint Q=\vint k_i$ and all atom masses are positive. The fourth power produces the cubes in the denominator of $L_\eta$.

Let $\mathcal B$ be the space of locally balanced densities on active pairs. Writing $k_i$ as the average of the two row sums gives the derivative $\ell_{ij}=\phi_{ij}+(k_i^3+k_j^3)/2$ at a minimizer $Q$. The directional derivatives towards $0$ and $2Q$ give $\langle\ell,Q\rangle=0$. Adding any nonnegative $R\in\mathcal B$ preserves feasibility, so $\langle\ell,R\rangle\ge0$. Hence Farkas' lemma gives $\ell=g+h$ with $g\ge0$ and $h\in\mathcal B^\perp$.

Thus $\langle g,Q\rangle=0$. Also $h$ sums to zero on each triangle of active pairs, since assigning $1/(\mu_i\mu_j)$ to each of its pairs $ij$ and zero elsewhere gives an element of $\mathcal B$, where $\mu_i$ is the mass at $i$. Using $W\in\mathcal B$ gives
\begin{equation}\label{eq:prices}
 Q_{ij}g_{ij}=0,\qquad
 f(i,j,z)=g_{ij}+g_{iz}+g_{jz}-k_i^3-k_j^3-k_z^3,\qquad
 D=\eint Wg-\vint d_i k_i^3 .
\end{equation}
The identity for $f$ holds on all triples of active pairs. Extend $g,Q$ by zero on inactive pairs.

To bound $\eint Wg$ from below, fix a root $ij$ with $Q_{ij}>0$ and write $a=k_i$, $b=k_j$, $c=k_z$. Since $g_{ij}=0$, for every allowed extension $z$ we have
\[
 g_{iz}+g_{jz}\ge a^3+b^3+c^3 .
\]
Fix $\eta\in(0,1)$. Multiply by $Q_{ij}b_{ij}(z)L_\eta(a,b;c)$ and integrate over all three choices of root layer. For fixed $i,z$, only roots $ij$ and $zj$ contribute to the coefficient of $g_{iz}$. Since $b_{ij}(z),b_{zj}(i)\le W_{iz}$, its coefficient relative to $di\,dz$ is at most
\[
 W_{iz}\left(\int_J Q_{ij}L_\eta(a,k_j;c)\,dj
            +\int_J Q_{zj}L_\eta(c,k_j;a)\,dj\right)\le W_{iz}.
\]
Indeed, the two rows have masses $a,c$, respectively. Average the inequality in Lemma~\ref{lem:scalar} over independent choices of $b=k_j$ and $d=k_{j'}$ with laws $Q_{ij}\,dj/a$ and $Q_{zj'}\,dj'/c$, using a point mass at zero for any row of mass zero.

On the right, the sum of cubes cancels the denominator in $L_\eta$. Put
\[
 \mathcal E_\eta=\eint Q_{ij}(k_i^2+k_j^2)
             \int_K b_{ij}(z)E_\eta(k_i,k_j,k_z)\,dz ,
\]
where $K$ is the class opposite $ij$ and $b_{ij}(z)=c_{ij}=0$ on inactive pairs. Thus
\begin{equation}\label{eq:weighted-master}
 \eint Wg\ \ge\ \tfrac34\eint Q_{ij}(k_i^2+k_j^2)c_{ij}
              +\tfrac34\gamma_\eta\mathcal E_\eta .
\end{equation}
At $i\in I$ both rows of $Q$ have mass $k_i$, so the definition of $s_i$ gives
$\int_J Q_{ij}c_{ij}\,dj+\int_K Q_{iz}c_{iz}\,dz\ge2s_i k_i$.
Multiply by $k_i^2$, integrate over vertices and use~\eqref{eq:prices} to obtain
\begin{equation}\label{eq:dual-gap}
 D\ \ge\ \vint\big(\tfrac32 s_i-d_i\big)k_i^3+\tfrac34\gamma_\eta\mathcal E_\eta .
\end{equation}
We derived~\eqref{eq:dual-gap} without a lower bound on $s_i$. Since $s_i\ge2d_i/3$, we obtain $D\ge0$.
\end{proof}

We record the equality conditions. Suppose $s_i\ge2d_i/3$ throughout, $f\ge0$ on $\mathcal T$ and $D=0$. Then $s_i=2d_i/3$ wherever $k_i>0$. Equality in the row bound after~\eqref{eq:weighted-master} shows that for each root $ij$ with $Q_{ij}>0$, $c_{ij}$ attains both row minima in its layer, at $i$ and at $j$. Applying~\eqref{eq:dual-gap} to the same $Q$ for every $\eta$ gives $\mathcal E_\eta=0$ for all $\eta$. Thus $k_i=k_j=k_z>0$ on every allowed extension $z$ of this root. The root inequality holds with equality since its multiplier is positive. Thus $f(i,j,z)=0$. Each pair $iz$ with $g_{iz}>0$ receives its full coefficient $W_{iz}$ and hence occurs in such an extension. It follows that $k_i=k_z>0$ and $g_{iz}\le3k_i^3$.

\subsection{Edge demands and bounds on triangle weights}\label{subsec:graph-demands}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
In the locally balanced tripartite case, use counting measure and let $W$ be the edge indicator. Then $c_{ij}=t_{\mathcal T}(ij)$ on every edge. Theorem~\ref{thm:weighted} gives the desired weights.

For ordinary graphs we use a weighted version of Montgomery's construction~\cite{MontgomeryPartite}. Let $W$ be a symmetric nonnegative demand on $E(G)$, extended by zero elsewhere. Take three copies of the vertex set and assign to each lift of $uv$ the demand $W_{uv}$, with $W_{uu}=0$. Allow all six lifts of each allowed triangle whose three edges have positive demand. Local balance is automatic, and Theorem~\ref{thm:weighted} applies if
\[
 \sum_{z:\,uvz\in\mathcal T}\min\{W_{uz},W_{vz}\}
 \ \ge\ \tfrac23\max\Big\{\sum_z W_{uz},\sum_z W_{vz}\Big\}
 \quad\text{whenever }W_{uv}>0 .
\]
Average over permutations of the copies and give each original triangle the common weight of its six lifts. The weights through $uv$ sum to $W_{uv}$ by the marginal condition at any lift of this edge. Now take $W$ to be the edge indicator.
\end{proof}

Write $\partial w$ for the pair marginals of $w$, so $\partial w(e)=\sum_{T\supset e}w(T)$ with counting measure. The next lemma uses feasibility after deletions to bound the triple weights. The bounds are uniform here and proportional to products of pair weights in Section~\ref{subsec:cliques}.

\begin{lemma}\label{lem:capacity}
Let $W$ be a nonnegative pair demand and $U$ a nonnegative capacity on a finite family $\mathcal T$ of triples. Suppose that whenever $\mathcal B\subseteq\mathcal T$ satisfies $\partial(U\mathbf1_{\mathcal B})\le W$, there is a nonnegative realization of $W$ on $\mathcal T\setminus\mathcal B$. Then $W$ has a realization $0\le w\le U$ on $\mathcal T$.
\end{lemma}
\begin{proof}
By compactness, we may maximize $t\in[0,1]$ subject to $\partial w=tW$ and $0\le w\le U$. The saturated triples $\mathcal B=\{T:w(T)=U(T)\}$ satisfy $\partial(U\mathbf1_{\mathcal B})\le\partial w=tW\le W$. If $t<1$, add a sufficiently small positive multiple of a nonnegative realization of $W$ on the remaining triples, contradicting maximality.
\end{proof}

Use counting measure and suppose that each edge has at most $n$ allowed extensions. In the tripartite case, assume local balance. For $0\le u<1$, $v\ge0$, suppose all demands in $[1-u,1]$ (locally balanced in the tripartite case) remain realizable by nonnegative weights after any deletion of at most $vn$ allowed triangles per edge. Reserve $u/n$ on each allowed triangle. The residual demands lie in this interval and retain local balance. For $v>0$, apply Lemma~\ref{lem:capacity} with capacity $1/(vn)$, since any deleted family in its hypothesis meets each edge at most $vn$ times. Restoring the reserve gives
\begin{equation}\label{eq:reserve}
               u/n\le w(T)\le (u+1/v)/n
\end{equation}
on all allowed triangles, omitting the upper bound if $v=0$.

\begin{corollary}\label{cor:domain}
Let $G$ be a graph on at most $n$ vertices or a locally balanced tripartite graph on at most $n$ vertices in each class. As in Theorem~\ref{thm:local}, use $d(x)=d_G(x)$ in the first case and $d(x)=d_{\rm p}(x)$ in the second. Suppose $d(x)\ge(1-a)n$ at every vertex and at most $bn$ triangles through each edge are forbidden. If $a,b\ge0$ and $4a+3b\le1$, then for any $u,v\ge0$ with $u+v=(1-4a-3b)/3$ there is a fractional decomposition on the allowed triangles satisfying~\eqref{eq:reserve}.
\end{corollary}
\begin{proof}
For either ordering of an edge $xy$, the number $t(xy)$ of allowed extensions satisfies
\[
 t(xy)-\tfrac23d(x)\ge\tfrac13d(x)+d(y)-n-bn\ge(u+v)n.
\]
With demands and deletions as above, the weighted extension sum is at least $(1-u)(t(xy)-vn)\ge t(xy)-(u+v)n$, since $t(xy)\le n$. The weighted degrees are at most the original degrees. Apply Theorem~\ref{thm:weighted} or its ordinary graph version.
\end{proof}
In a recent breakthrough, Delcourt and Postle~\cite{DP} settled the long-standing Nash-Williams conjecture on triangle decompositions. They also proved its fractional version. Delcourt, Lesgourgues and Postle~\cite{DLP} gave sufficient conditions for fractional triangle decompositions of graphs with forbidden triangles.

By Corollary~\ref{cor:domain} with $a=1/4$ and $b=0$, every locally balanced tripartite graph $G$ with $n$ vertices in each class and $\hat\delta(G)\ge3n/4$ has a fractional triangle decomposition.

\section{Stability at minimum partite degree \texorpdfstring{$3n/4$}{3n/4}}\label{sec:stability}

We use the remainder in~\eqref{eq:dual-gap} to study small perturbations of the edge demands. We first define the two types of extremal sequences.

Consider locally balanced tripartite graphs with $n$ vertices in each class, where $n\to\infty$ and $\hat\delta\ge3n/4$. Let $m$ be the number of missing pairs in each layer and let $h_v\le n/4$ be the number of nonneighbours of $v$ in each of the other two classes. In both definitions below we require $m=n^2/4-o(n^2)$.
\begin{itemize}[label=$\bullet$]
\item In a \emph{binary sequence}, each class is partitioned into a plus set and a minus set of size $n/2+o(n)$ each. Only $o(n^2)$ missing pairs join vertices of opposite signs.
\item In a \emph{nine-cycle sequence}, nine groups $V_0,\ldots,V_8$ of size $n/3+o(n)$ partition the vertices, with $V_i,V_j$ in the same class exactly when $i\equiv j\pmod3$. All but $o(n^2)$ missing pairs join cyclically consecutive groups.
\end{itemize}
A sequence is \emph{non-extremal} if it has no subsequence of either type. The graphs of unused pairs of partial Latin squares cannot form a nine-cycle sequence. Since the nine-cycle is triangle-free, each of the $m$ prescribed triangles would contain a distinct missing pair between nonconsecutive groups.

\begin{theorem}\label{thm:robust}
Let $H$ run through a non-extremal sequence of locally balanced tripartite
graphs with $n$ vertices in each class and minimum partite degree at least
$3n/4$. There exists $\epsilon>0$ such that the following holds for all
sufficiently large members. Forbid at most $\epsilon n$ triangles
through each edge. Every locally balanced demand $R$ on $E(H)$ with
$|R_e-1|\le\epsilon$ is realized by nonnegative weights on the remaining
triangles.
\end{theorem}

\subsection{Concentration of the auxiliary degrees}\label{sec:concentration}

We first work without the non-extremality assumption in Theorem~\ref{thm:robust}. Give each vertex mass $4/n$, so ordinary triangle weights are $4/n$ times the densities. Let $W$ be the edge indicator of $H$, $N=1-W$ and $r_i=d_i-3=1-4h_i/n\in[0,1]$. After forbidding $o(n)$ triangles per edge, inclusion--exclusion gives
\begin{equation}\label{eq:active-codegree}
 c_{ij}\ge 2+r_i+r_j-o(1)
 \qquad\text{on each active pair}.
\end{equation}

If a small perturbation admits a separating price vector, the auxiliary degrees are nearly constant and the number of missing pairs is close to its maximum.
\begin{lemma}\label{lem:concentrate}
Suppose that on a subsequence there are locally balanced demands
$R=1+o(1)$ uniformly on $E(H)$ and prices $\phi$ with
$f\ge0$ on allowed triangles and $\eint R\phi<0$.
Extend $R$ by zero off $H$. After rescaling $\phi$ by a positive factor, we may assume that $\vint k_i^3=12$ for a minimizer of~\eqref{eq:quartic}. Then
\begin{equation}\label{eq:stab-regular}
 \vint |k_i-1|^3=o(1),\qquad \vint r_i=o(1),\qquad
 \eint Wg=36+o(1).
\end{equation}
\end{lemma}

\begin{proof}
Apply~\eqref{eq:dual-gap} to $R$. As $R$ and $W$ have the same active pairs, they give the same minimization problem~\eqref{eq:quartic}. For $R=1+o(1)$ on edges, \eqref{eq:active-codegree} gives
\[
 d_i(R)=3+r_i+o(1),\qquad s_i(R)\ge2+r_i-o(1),\qquad
 \tfrac32s_i(R)-d_i(R)\ge r_i/2-o(1).
\]
Since $D_R=\eint R\phi<0$, \eqref{eq:prices} implies $k\ne0$. Scaling $Q,k$ by the same factor and $\phi,g$ by its cube preserves optimality and~\eqref{eq:prices}. Normalize $\vint k_i^3=12$. The negative error terms in~\eqref{eq:dual-gap} now sum to $o(1)$. Since $b^R_{ij}(z)=(1+o(1))\chi_{ijz}$ on edges, we obtain $D_R=o(1)$ and, for every fixed $\eta\in(0,1)$,
\begin{equation}\label{eq:stab-slacks}
 \mathcal E_\eta=o(1),\qquad \vint r_i k_i^3=o(1),\qquad
 \eint Wg=(1+o(1))\eint Rg=36+o(1),
\end{equation}
where $\mathcal E_\eta$ is computed with $W$. For the last estimate, use $\eint Rg=D_R+\vint d_i(R)k_i^3=36+o(1)$ from~\eqref{eq:prices}.

Fix $0<a<b$. We claim that allowed triples with $k_i>b$ and $k_j,k_z\le a$ have mass $o(1)$. Choose $a<c<b$ and $0<\eta<1-a/c$. First discard the triples whose auxiliary degrees are $\eta$-separated. In each remaining triple, if one auxiliary degree is at most $a$, then all three are at most $c$. Form $\bar g$ by replacing $g_{ij}$ by zero if $k_i\le a$ and $k_j>b$ or vice versa, and capping $g_{ij}$ at $k_i^3+k_j^3+c^3$ if $k_i,k_j\le a$.

The root inequalities still hold on the remaining triples. None contains a pair of the first kind, and any term reduced in the second case is at least the sum of the three cubes. Repeating~\eqref{eq:weighted-master} with $W,\bar g$ on these triples gives
\[
 \eint W\bar g\ge \tfrac32\vint s_i k_i^3-\tfrac34\mathcal E_\eta\ge36-o(1),
\]
since omitting these extensions subtracts exactly $3\mathcal E_\eta/4$ from the first term. Thus $\eint W(g-\bar g)=o(1)$ by~\eqref{eq:stab-slacks}. On a triple in the claim, $\bar g_{ij}=\bar g_{iz}=0$ and $\bar g_{jz}\le k_j^3+k_z^3+c^3$. By~\eqref{eq:prices}, the sum of the three entries therefore decreases by at least $b^3-c^3$. Integrating proves the claim, since the extensions of any pair have total mass at most four.

If $k$ does not tend to one in $L^3$, some class $J$ and fixed $\delta>0$ satisfy $\int_{J\cap\{k>1+4\delta\}}k^3=\Omega(1)$ on a subsequence. Otherwise $\vint(k_i^3-1)_+\to0$, and the normalization gives the same for the negative part, so $\vint|k_i-1|^3\le\vint|k_i^3-1|\to0$. Put $H_t=\{i:k_i>1+t\delta\}$ and fix $0<\eta<\delta/(1+4\delta)$. In each of the other classes $I,K$, the set $H_3$ has mass at least $2-o(1)$. Indeed, a fixed deficit in $K$ would leave a mass of separated extensions bounded away from zero at every active $ij$ with $i\in I$, $j\in J\cap H_4$, by~\eqref{eq:active-codegree}. Integrating against $k_j^2 Q_{ij}$ contradicts~\eqref{eq:stab-slacks}, since $\int_I k_j^2 Q_{ij}\,di=k_j^3$.

By local balance and H\"older's inequality, the $Q$-mass of each layer is $\frac13\vint k_i\le4$. Thus $J_0=J\setminus H_1$ has mass at least $4\delta/(1+\delta)$. For $y\in J_0$ let $S_K(y)$ be its neighbours in $K\cap H_2$, and define $S_I(y)$ similarly. Each $y$ has neighbours of total mass at least $1-o(1)$ among the vertices $i\in I\cap H_3$. By averaging the bound in the claim with $a=1+2\delta$, $b=1+3\delta$, for all but $o(1)$ mass of $y\in J_0$ some such $i$ has only $o(1)$ mass of allowed extensions of $iy$ outside $H_2$. Thus $S_K(y)$ has mass at least $2-o(1)$ by~\eqref{eq:active-codegree}, as does $S_I(y)$ by symmetry outside another set of mass $o(1)$.

For these $y$, inclusion--exclusion gives
\[
 \int_{S_I(y)\times S_K(y)}Q
 \ge \int_{S_I(y)}k+\int_{S_K(y)}k-4\ge8\delta-o(1).
\]
Integrate over these $y$. For each root $iz$, the forbidden choices of $y$ have mass $o(1)$. Their total contribution is $o(1)$ since $\int_{I\times K} Q\le4$. Every remaining extension counted is separated with $k_i,k_z>1$, contradicting $\mathcal E_\eta=o(1)$. Thus $k\to1$ in $L^3$. Since $0\le r_i\le1$ and $k^3\to1$ in $L^1$, \eqref{eq:stab-slacks} gives $\vint r_i=o(1)$.
\end{proof}

\subsection{The Proof of Theorem~\ref{thm:robust}}\label{subsec:stability-proof}

To recover the partition from the dual prices, we need a bounded coupling. Since the entries of $Q$ need not be bounded, we multiply a normalized version of $Q$ by the matrix of missing pairs.

\begin{proof}
If the theorem fails, pass to a subsequence with $o(n)$ forbidden triangles per edge and infeasible locally balanced demands $R=1+o(1)$ uniformly. Separation gives prices as in Lemma~\ref{lem:concentrate}. With the normalization in that lemma, put
\[
 T_{ij}=N_{ij}+W_{ij}\min\{1,g_{ij}/3\}.
\]
Thus $0\le T\le1$, $Q_{ij}T_{ij}=0$, and by~\eqref{eq:stab-regular} both $Q,N$ have marginals tending to one in $L^1$ in every layer. In particular
\begin{equation}\label{eq:Tbudget}
 \eint T\le \eint N+\tfrac13\eint Wg\le24+o(1).
\end{equation}
Outside a set of vertices of mass $o(1)$, we have $k_i=1+o(1)$. For triples on these vertices outside the forbidden family,
\begin{equation}\label{eq:metric}
 T_{xy}+T_{xz}+T_{yz}\ge 1-o(1),
\end{equation}
since the inequality is immediate if any term is one and follows from~\eqref{eq:prices} otherwise.

On a layer $I\times J$, call a nonnegative matrix $B$ a coupling if its marginals are at most one, its mass is $4-o(1)$ and $\iint B_{ij}T_{ij}\,di\,dj=o(1)$. In each layer, we obtain a coupling from $Q$ by dividing $Q_{ij}$ by $\max(1,k_i)\max(1,k_j)$. Scaling rows and then columns loses at most $\vint(k_i-1)_+=o(1)$ in total.

Write $T_i^K$ for the row of $i$ on the third class. Every coupling satisfies
\begin{equation}\label{eq:complement}
 \iint B_{ij}\|T_i^K+T_j^K-1\|_1\,di\,dj=o(1).
\end{equation}
By~\eqref{eq:metric} the $B$-weighted integral of the negative part of $T_{iz}+T_{jz}-1$ over $i,j,z$ is $o(1)$. Indeed, the contribution of $T_{ij}$ is $o(1)$ by definition. The marginal bounds control the exceptional vertices, and the forbidden extensions of each pair have mass $o(1)$. Since the marginals tend to one in $L^1$, the signed integral is $\int_{I\times K}T+\int_{J\times K}T-16+o(1)$. For any choice of one coupling per layer the three signed integrals are each at least $-o(1)$ and sum to $2\eint T-48+o(1)\le o(1)$ by~\eqref{eq:Tbudget}. This proves~\eqref{eq:complement}.

For a coupling $B_{IJ}$ on $I\times J$, the product $A=B_{IJ}N_{JK}$ is a coupling on $I\times K$ with every entry at most one. Indeed,
\[
 A_{ik}=\int_J B_{ij}N_{jk}\,dj\le\int_J B_{ij}\,dj\le1.
\]
The marginals of $A$ are at most one. Its mass is $4-o(1)$ since it is the integral over $J$ of the product of two marginals bounded by one and tending to one in $L^1$. Whenever $N_{jk}=1$, we have $T_{ik}=|T_{ik}+T_{jk}-1|$, so~\eqref{eq:complement} gives $\iint A_{ik}T_{ik}\,di\,dk=o(1)$. Fix one such coupling in each layer, with $A_{KI}=A_{IK}^{\mathsf T}$.

Fix distinct classes $I,J,K$. By~\eqref{eq:complement} for $A_{IJ}$, choose $\varepsilon_n\to0$ slowly enough that for all but $o(1)$ mass of $i\in I$ the set
\[
       D_i=\{j\in J:\|T_i^K+T_j^K-1\|_1\le\varepsilon_n\}
\]
has mass at least $1-o(1)$. Indeed, the $A$-mass of this part of the row is $1-o(1)$ and $A\le1$. Among these $i$ take a maximal collection whose rows on $K$ have pairwise $L^1$ distance greater than $2\varepsilon_n$. Their sets $D_i$ are disjoint, so there are at most four such rows. Assign each nonexceptional vertex to a chosen row within $2\varepsilon_n$.

The common refinement of the partitions for the two choices of $K$ has at most sixteen groups in each class. Assign exceptional vertices arbitrarily. Pass to a subsequence on which group masses and block averages of $T,A,N$ converge, and ignore groups of vanishing mass. Replacing $T$ by its block averages costs $o(1)$ in $L^1$, first averaging rows and then columns. Thus the integrals of $A_{ij}T_{ij}$ and $N_{ij}(1-T_{ij})$ change by $o(1)$ when all three matrices are averaged, since $A,N\le1$ and averaging preserves integrals against block-constant functions.

In the finite limit, $A,N$ have unit marginals, $T=0$ on the support of $A$ and $T=1$ on that of $N$. The exceptional triples have vanishing relative mass in each surviving triple of groups, so averaging~\eqref{eq:metric} gives $T_{xy}+T_{xz}+T_{yz}\ge1$. The proof of~\eqref{eq:complement} now gives exact complementarity on the support of $A$.

Within each class, merge groups with identical $T$-rows on both other classes. Agreement on one class suffices. Indeed, if $x,x'$ agree on $Z$, pick $z$ with $A_{xz}>0$. Then $T_{x'z}=T_{xz}=0$ and $T_{x'y}\ge1-T_{zy}=T_{xy}$ for every $y$. Interchanging $x,x'$ gives equality. Averaging $A,N$ with the group masses preserves the unit marginals and the support conditions. On the quotient,~\eqref{eq:complement} still holds and $N_{jk}>0$ implies $T_{jk}=1$. Hence $A_{IJ}N_{JK}$ is again a coupling.

In each layer the support of $A$ is a perfect matching. Indeed, two partners of one group would agree on the third class and hence would have been merged. Since the marginals are one and $A\le1$, matched groups have equal mass at least one. Thus each class has at most four groups. Index them as $X_i,Y_i,Z_i$ with $X_i$ paired to $Y_i,Z_i$, and $Y_i$ to $Z_{\pi(i)}$. Thus $\mu(X_i)=\mu(Y_i)=\mu(Z_i)=\mu(Z_{\pi(i)})$, where $\mu$ denotes limiting mass. Each product $A_{IJ}N_{JK}$ is supported on the same matching as $A_{IK}$ because it too is a coupling and complementary rows have unique partners. Taking $(I,J)=(X,Y)$ shows that $N$ pairs $Y_i$ with $Z_i$, so $\pi$ has no fixed point as $T$ separates the two supports. Taking $(I,J)=(Y,X),(Z,X)$ gives the other two matchings of $N$.

Up to $o(n^2)$ exceptions, the missing pairs join $Y_i$ to $Z_i$
or, for a permutation arc $i\to j$, $Y_i$ to $X_j$ and $X_i$ to $Z_j$.
Each layer has $n^2/4-o(n^2)$ missing pairs by $\vint r_i=o(1)$.
If all cycles of the permutation are even, alternate signs along each cycle in $Y,Z$
and reverse them in $X$. Each sign has limiting mass two in each class. Apart from the stated exceptions, the missing
pairs join vertices of the same sign. This gives a binary subsequence. Otherwise the
permutation is a three-cycle since there are at most four groups. All three masses are
$4/3$ and, numbering along the cycle, we obtain a nine-cycle subsequence
in the order
\[
 Y_0,\ X_1,\ Z_2,\ Y_2,\ X_0,\ Z_1,\ Y_1,\ X_2,\ Z_0 .
\]
Both outcomes contradict non-extremality.
\end{proof}

\section{Local conditions and absorbers}\label{sec:nonext}

We return to counting measure. Let $G$ be the graph to be decomposed, $\mathcal F$ the family of forbidden triangles and $H$ the family of allowed triangles. Unless otherwise stated, $G$ has classes $X,Y,Z$ of size $n$, each vertex misses at most $p$ neighbours in each other class and at most $f$ forbidden triangles contain any pair. Write $\partial T$ for the three edges of a triangle $T$ and $\partial w(e)=\sum_{T\supset e}w(T)$ for the weight through $e$.

Write $K=K_{n,n,n}$ and $\Gamma=\F=\{0,1,2,3\}$, with $0$ the zero vector. For a labelling $\lambda:V(K)\to\Gamma$, put
\[
 A_0(\lambda)=\{xyz:\lambda(x)+\lambda(y)+\lambda(z)=0\}.
\]
We call these triples \emph{zero-sum triples}. The next theorem also describes the obstructions to avoidance near $n/4$. We prove it in Section~\ref{sec:down}.

\begin{theorem}\label{thm:down}
Consider a sequence of locally balanced graphs $G$ as above, with
$n\to\infty$ and $p\le n/4$. All sufficiently large members have
an allowed decomposition in either of the following cases.
\begin{enumerate}[leftmargin=2.15em]
\item[(D)] $p+f\le n/4$ and $f\ge\eta n$ for a fixed $\eta>0$.
\item[(S)] $f=o(n)$ and the sequence is non-extremal.
\end{enumerate}

\noindent\textup{(K)} For each fixed $C>0$ and all sufficiently large $n$, an array $A$ of order $n$ with $m(A)\le n/4+C$ is unavoidable if and only if there is a labelling $\lambda$ using all four labels in each class such that $A_0(\lambda)\subseteq A$ and every Latin square meets $A_0(\lambda)$ an odd number of times.
\end{theorem}

We use \textup{(D)} and \textup{(S)} in the proof of Theorem~\ref{thm:main} and \textup{(K)} in the proof of Theorem~\ref{thm:array-thresholds}\textup{\ref{it:regular-avoidance}}.

\subsection{A local criterion for decomposition}\label{subsec:local-criterion}

We reduce case \textup{(S)} of Theorem~\ref{thm:down} to a local criterion, Theorem~\ref{thm:transfer}. We also use this criterion in Section~\ref{sec:cyclic} for the graphs obtained by orienting edges.

Let $G$ have nonempty classes $X,Y,Z$ of size at most $m$. Write $N_C(v_1,\ldots,v_k)$ for the common neighbourhood in $C$. The link $L_x(G)$ is the graph induced by the neighbours of $x$. The allowed link $L_x(H)$ has the same vertex set and consists of the edges $yz$ with $xyz\in H$. The following counts refer to $G$ before we impose $\mathcal F$.

A \emph{rectangle} $[y,y';z,z']$ consists of two distinct vertices of $Y$ and two
of $Z$. Call this rectangle rich if it has at least $\gamma m$
common neighbours in $X$, for a fixed parameter $\gamma>0$.
For $u\in Y\setminus\{y,y'\}$ and $v\in Z\setminus\{z,z'\}$, subdivide it into
\[
  [y,u;z,z'],\qquad [u,y';z,v],\qquad [u,y';v,z'] .
\]
The subdivision is \emph{admissible} if $uz,uz',uv,y'v$ are edges and all three displayed rectangles are rich. The four original edges need not be present.

We say $G$ satisfies $\mathcal P(\gamma,m)$ if
\begin{enumerate}[leftmargin=2.5em]
\item[(P1)] any pair in different classes has at least $\gamma m$ common neighbours, and each set of one to three vertices in $Y$ has at least $\gamma m$ common neighbours in $Z$,
\item[(P2)] in each link every pair on opposite sides is joined by at least $\gamma m^2$ paths of length three,
\item[(P3)] for every rectangle, some order of $y,y'$ admits at least $\gamma m^2$ choices of $(u,v)$ for an admissible subdivision.
\end{enumerate}
These conditions imply that every partite degree is at least $\gamma m$. Deleting a subgraph of maximum degree $d$ with $d/m\ll\gamma$ preserves $\mathcal P(\gamma/2,m)$. Each common neighbourhood loses at most $4d$ vertices. In (P2) we need only consider pairs that remain in the link. As in (P3), each required edge then has a free endpoint. A fixed endpoint loses at most $d$ neighbours and only $O(dm)$ edges between free vertices are deleted. Thus each test loses $O(dm)$ paths or subdivisions.

When $f=o(n)$ these local counts suffice to turn an approximate fractional decomposition with two-sided weight bounds into an allowed decomposition.
\begin{theorem}\label{thm:transfer}
Let $G$ run through a sequence of locally balanced tripartite graphs
with at most $n$ vertices in each class, satisfying $\mathcal P(\gamma,n)$ for some fixed $\gamma>0$, with
$n\to\infty$. Suppose $f=o(n)$ and there are weights on the allowed
triangles with
\[
       a/n\le w(T)\le A/n,\qquad \partial w(e)=1+o(1)
\]
uniformly, for constants $0<a<A$. Then all sufficiently large members
admit an allowed decomposition.
\end{theorem}

It suffices to have the indicated weights on all triangles of $G$, since
discarding the forbidden ones costs at most $Af/n$ at any edge.

We verify the local conditions in both cases. In \textup{(S)}, failure of \textup{(P3)} would force a binary subsequence.
\begin{lemma}\label{lem:nonext-rich}
In cases \textup{(D)} and \textup{(S)} of Theorem~\ref{thm:down}, for some fixed $\gamma>0$ and all sufficiently large $n$, $G$ satisfies $\mathcal P(\gamma,n)$. Each edge has at least $\gamma n$ allowed extensions, and \textup{(P2)} holds even in the allowed links. In \textup{(D)} we can take $\gamma$ depending only on $\eta$.
\end{lemma}
\begin{proof}
Any set of one to three vertices outside a class has at least $n-3p$ common neighbours in it, giving \textup{(P1)}. Both sides of each allowed link have size $d\ge3n/4$, and each vertex has at most $b=p+f\le n/4+o(n)$ nonneighbours on the opposite side. Thus each edge has at least $d-b$ allowed extensions, and any opposite pair in the link has at least $(d-b-1)(d-2b-1)$ three-edge paths. Indeed, for endpoints $y,z$ choose a neighbour $z'\ne z$ of $y$, then a common neighbour of $z,z'$ other than $y$.

In \textup{(D)} every rectangle has at least $n-4p\ge4\eta n$ common neighbours. For \textup{(P3)} choose $u\in N_Y(z,z')$ and then $v\in N_Z(u,y')$ outside the rectangle, with at least $n-2p-2$ choices each. Now consider \textup{(S)}.

Suppose (P3) fails at $[y,y';z,z']$ along a subsequence with $\gamma\to0$. Put $A=N_X(z,z')$, $C=N_Y(z,z')\setminus\{y,y'\}$ and write $\overline N_X(w)=X\setminus N_X(w)$. Call $u\in C$ typical if, for each order of $y,y'$, at most $\sqrt\gamma n$ choices of $v$ give an admissible subdivision. Counting admissible pairs shows that all but $o(n)$ of these vertices are typical. For $u\in C$ put
\[
    r_y=|A\cap N_X(y,u)|,\qquad r_{y'}=|A\cap N_X(y',u)|.
\]
For typical $u$, $\min(r_y,r_{y'})=o(n)$. Indeed, if $r_y\ge\gamma n$, each $x$ counted by $r_{y'}$ sees at least $n/4-2$ vertices $v\in N_Z(u,y')\setminus\{z,z'\}$ and witnesses both remaining rectangles. Each unsuccessful $v$ has fewer than $\gamma n$ such witnesses, and only $o(n)$ choices succeed. Hence $(n/4-2)r_{y'}\le\gamma n^2+o(n^2)$.

Each vertex of $A\cap N_X(y,y')$ contributes to both counts whenever it sees $u$. Thus
\[
 (|C|-n/4)|A\cap N_X(y,y')|\le\sum_{u\in C}\min(r_y,r_{y'})=o(n^2).
\]
Since $|C|\ge n/2-2$, $\overline N_X(y)$ and $\overline N_X(y')$ cover all but $o(n)$ of $A$. Each has size at most $n/4$ and $|A|\ge n/2$, so $|A|=n/2+o(n)$ and they partition $A$ into two sets of size $n/4+o(n)$ up to $o(n)$ errors. For each typical $u$ order the rows so that $r_{y'}=o(n)$. Then $\overline N_X(u)$ agrees with $A\cap N_X(y')$ up to $o(n)$ errors, so $r_y=n/4+o(n)$.

Put $A'=X\setminus A$ and keep this order for each typical $u$. For all but $o(n)$ vertices $v\in N_Z(u,y')$, one of the last two rectangles has fewer than $\gamma n$ witnesses. Now $N_X(u,y')$ agrees with $A'$ up to $o(n)$ vertices. Thus $v$ must miss at least $n/4-o(n)$ vertices of $A'$, since each of $z,z'$ misses at most $n/4$.

Let $C'$ be the set of all vertices in $Z$ missing at least $n/4-o(n)$ vertices of $A'$, with the uniform error just obtained. Thus $|C|,|C'|\ge n/2-o(n)$, with matching upper bounds by summing missing degrees on $A,A'$, respectively. For typical $u\in C$, at least $n/2-o(n)$ vertices of $N_Z(u,y')$ lie in $C'$, so $u$ sees all but $o(n)$ vertices of $C'$.

There are $n^2/8-o(n^2)$ missing pairs in each of $A\times C$ and $A'\times C'$. Summing the equal missing degrees into $Y,Z$ over $A,A'$ gives $n^2/4-o(n^2)$ missing pairs in each layer. In $YZ$ the vertices of $C$ thus miss $n^2/8-o(n^2)$ pairs, almost all into $Z\setminus C'$, exhausting its missing degrees up to $o(n^2)$. Thus $(Y\setminus C)\times(Z\setminus C')$ is almost complete. The plus sets $A,C,Z\setminus C'$ give a binary subsequence, a contradiction.
\end{proof}

In \textup{(S)} take $0<\epsilon<1$ from Theorem~\ref{thm:robust}. Eventually $f\le\epsilon n/2$, allowing another $\epsilon n/2$ deletions per edge. Thus~\eqref{eq:reserve} with $u=\epsilon$, $v=\epsilon/2$ gives $\epsilon/n\le w(T)\le(\epsilon+2/\epsilon)/n$. With Lemma~\ref{lem:nonext-rich} this reduces \textup{(S)} to Theorem~\ref{thm:transfer}, proved together with \textup{(D)} and \textup{(K)} in Section~\ref{sec:down}.

\subsection{Correcting demands and constructing absorbers}\label{subsec:correcting-demands}

We use paths in links and alternating four-cycles to correct edge demands. For a bounded locally balanced graph the same construction gives an absorber.

An \emph{absorber} for $F\subseteq G$ is a graph $A\subseteq G\setminus F$ with allowed decompositions of $A$ (the empty state) and $A\cup F$ (the full state). It \emph{protects} a set $S$ if no edge of $A$ has both endpoints in $S$.

To prescribe the demands on $XY$ and $XZ$, we first correct the row and column sums in each link at $X$. The same calculation gives the distribution on matchings in Section~\ref{sec:down}.

\begin{lemma}\label{lem:link}
Let a bipartite graph have sides $Y,Z$ of sizes $p,q\in[cm,2m]$, respectively, and at least $cm^2$ three-edge paths between every opposite pair. Signed margins $f_y,g_z$ of equal total $S$, bounded in absolute value by $\eta$, can be realized by edge weights of absolute value at most $C(c)\eta/m$.

In particular, if $p=q$ and weights in $[a/m,A/m]$ on its edges have sums $1\pm\eta$ at all vertices, with $C(c)\eta\le a/2$, there is a distribution on perfect matchings using each edge with probability at most $2A/m$.
\end{lemma}
\begin{proof}
On the complete bipartite graph the matrix
\[
 M_{yz}=f_y/q+g_z/p-S/(pq)
\]
has the required margins. Spreading each entry equally over paths $yz'y'z$ with signs $+,-,+$ preserves them. Each path carries $O_c(\eta/m^3)$ and each edge lies on at most $3pq$ paths, proving the bound. For the second assertion, the deviations of the vertex sums from one have the same total on both sides. Changing each edge weight by at most $a/(2m)$ gives a doubly stochastic matrix with entries in $[0,2A/m]$. Apply the Birkhoff--von Neumann theorem.
\end{proof}

To correct the remaining error on $YZ$ without changing the other layers, we use four-cycles with alternating signs $+1,-1$. Such a cycle is rich if its vertices form a rich rectangle.

\begin{lemma}\label{lem:alternating}
Let $J$ satisfy $\mathcal P(\gamma',m)$. Let $R$ be a real weighting
of its $YZ$-edges with zero sum at every vertex. Then $R$ is a
nonnegative linear combination of rich alternating four-cycles,
with total coefficient through each edge at most
$O_{\gamma'}(\|R\|_\infty)$.

If $R$ takes values in $\{0,\pm1\}$ and its support has bounded size $h$,
we may instead take $O(h)$ such cycles with coefficient one for all
sufficiently large $m$. Each support edge occurs once with its given
sign and each added edge occurs once with each sign. Every added edge has an endpoint outside the vertex set of the support. All new vertices may avoid
a specified set of at most $\alpha m$ vertices in each class,
where $\alpha\ll\gamma',1$.
\end{lemma}
\begin{proof}
Write $[y,y';z,z']$ for the vector positive on $yz,y'z'$ and negative on $yz',y'z$, taking it to be zero for repeated rows or columns. Fix an auxiliary row $a\in Y$. In each column $z$ pair the positive mass of $R$ with the negative mass, splitting as necessary. For a match of weight $w$ between rows $y$ (positive) and $y'$ (negative), choose $b\in N_Z(a,y,y')$ by \textup{(P1)} and subtract
\[
 w[y,y';z,b].
\]
This moves both signed entries to column $b$. Now pair opposite masses in each row $y$, whose sum remains zero. A match of weight $w$ from $b$ to $b'$ now gives $w[y,a;b,b']$. This realizes the remainder, since the terms transferred to $a$ cancel by the zero column sums. All edges used are present by construction.

In the integral case take a single fresh $a$ and a different fresh $b$ for each match in the first step, avoiding the support and the specified set throughout. Each first match creates two entries in its own column, so $ab$ occurs once with each sign in the second step. The two moved entries also occur once with each sign across the two steps. Only $O(h)$ rectangles are used.

In the real case put $B=\|R\|_\infty$. For fixed $a$ split each first match equally over all possible $b$. The total mass moved to any position $yb$ is $O_{\gamma'}(B)$ since the sum of absolute values in the row is at most $mB$ and there are at least $\gamma'm$ choices. This bounds the load at both steps except for entries transferred to $a$, whose load per position is at most the incoming mass of a whole column, $O_{\gamma'}(mB)$. Averaging over $a$ gives load $O_{\gamma'}(B)$ everywhere.

Discard zero vectors and subdivide each rectangle by \textup{(P3)}, reversing all signs in the three new rectangles if we exchange the rows. The four new edges occur with both signs, and the original edges retain their signs. Use fresh vertices in the integral case. In the real case, split uniformly over the admissible pairs. A fixed new edge with one old endpoint receives an $O_{\gamma'}(1/m)$ fraction of the $O_{\gamma'}(mB)$ load at that endpoint. For an edge with two new endpoints, the corresponding bounds are $O_{\gamma'}(1/m^2)$ and $O_{\gamma'}(m^2B)$.
\end{proof}

The construction below corrects edge sums after sparse deletions in Section~\ref{sec:down}. For a bounded remainder its two signs give the two states of an absorber.
\begin{lemma}\label{lem:inverse}
Let $J$ satisfy $\mathcal P(\gamma',m)$ for sufficiently large $m$,
with at most $\zeta m$ forbidden triangles at each pair, where
$\zeta\ll\gamma',1$.
\begin{enumerate}[leftmargin=2.5em]
\item[(i)] Every locally balanced real edge demand $D$ admits real
weights $w$ on allowed triangles such that
\[
 \partial w=D,\qquad \|w\|_\infty\le C_0(\gamma')\|D\|_\infty/m .
\]
\item[(ii)] For fixed $b$, every locally balanced $F\subseteq J$ on
at most $b$ vertices has an absorber with $O(|E(F)|)$ edges protecting
$V(F)$. Its new vertices may avoid any prescribed set of at most
$\alpha m$ vertices in each class, where $\alpha\ll\gamma',1$.
\end{enumerate}
\end{lemma}
\begin{proof}
The allowed link at any $x\in X$ loses at most $\zeta m$ edges at
each vertex. For fixed endpoints this destroys at most $3\zeta m^2$
paths of length three. Likewise every rich four-cycle in $YZ$ still
has at least $(\gamma'-4\zeta)m$ common neighbours making all four
triangles allowed.
At each $x\in X$ weight the allowed triangles $xyz$ to realize the link margins $D_{xy},D_{xz}$. In (i) the margins have equal totals by local balance of $D$, so use Lemma~\ref{lem:link} with $c=\gamma'/2$. In (ii) set $D=\mathbf1_{E(F)}$ and pair the incident $F$-edges across the two sides. Use a signed path $yz'y'z$ for each pair. The path bound allows fresh internal vertices. Fresh vertices always avoid $V(F)$, the prescribed set and earlier choices.

The weighting $P$ realizes $D$ on $XY,XZ$. By local balance of $\partial P,D$, the difference $R=\partial P-D$ on $YZ$ has zero sum at each vertex. Apply Lemma~\ref{lem:alternating} to $R$. For each resulting four-cycle choose a common neighbour in $X$ making all four triangles allowed and put the signed cycle weights on the four triangles through it. Opposite signs at each cycle vertex cancel on the edges to this neighbour. This gives $Q$ with $\partial Q=R$, so $w=P-Q$ satisfies $\partial w=D$.

In (i) we have $\|P\|_\infty=O_{\gamma'}(\|D\|_\infty/m)$, hence $\|R\|_\infty=O_{\gamma'}(\|D\|_\infty)$. Each cycle has at least $\gamma'm/2$ allowed common neighbours. Averaging over these neighbours and applying the edge load estimate gives the required bound.

In (ii) $R$ consists of the pairwise edge-disjoint paths with their signs and the edges of $F[Y,Z]$ with sign $-$. Thus its values lie in $\{0,\pm1\}$ and its support has size $O(b^2)$. Use fresh vertices for the splitting and for all chosen common neighbours. Only $O(|E(F)|)$ choices are needed. In $P-Q$, each edge of $F$ occurs once positively. Every other edge used occurs once with each sign. Indeed, the path edges in $YZ$ cancel between $P$ and $Q$, the auxiliary $YZ$-edges from the splitting cancel within $Q$, and each new edge at $X$ receives opposite signs by alternation. These other edges all have a fresh endpoint and form $A$. The negative and positive triangles thus decompose $A$ and $A\cup F$, respectively.
\end{proof}

\subsection{Exchanges in common links}\label{sec:local}

We consider \textup{(D)} of Theorem~\ref{thm:down} and the complete tripartite graph $G=K$ with $\mathcal F=A$, $p=0$ and $f=n/4+C$ in \textup{(K)}. Fix $S$ with $|S|\le s$, where $s$ is constant. A vertex or triangle is \emph{ordinary} if it avoids $S$, and a pair is \emph{visible} if it has an ordinary endpoint. All estimates are uniform for fixed $s,C,\eta$.

Write $N_{\mathcal A}(uv)$ for the vertices extending $uv$ to a triple of $\mathcal A$, $L_a=L_a(H)$ for the allowed link and $F_a=\{yz:ayz\in\mathcal F\}$ for the forbidden link at $a$. Write $F_a(y)$ for the neighbourhood of $y$ in $F_a$ and $A_a^I$ for the nonneighbours of $a$ in another class $I$.

Let $abc$ be a forbidden ordinary triangle with $a\in X,b\in Y,c\in Z$ and let $d\in N_H(bc)\setminus S$.
An odd path from $b$ to $c$ of length $\ell$ in the visible part of $L_a\cap L_d$ gives an absorber for $\partial(abc)$ with $3\ell$ edges protecting $S$. Take the path, the edges joining its internal vertices to both centres $a,d$, and $db,dc$. For the empty state assign successive edges of the path alternately to $d,a$, starting and ending at $d$. In the full state reverse the assignment and add $dbc$.

We first describe the common links when no such short path exists.
\begin{lemma}\label{mx:root}
Suppose an ordinary triangle $abc$ has no absorber for $\partial(abc)$ with at most $21$ edges protecting $S$. Then $abc$ is forbidden and $G=K$. For each $d\in D_X:=N_H(bc)\setminus S$ there are partitions $Y=U_0\dd U_1$, $Z=V_0\dd V_1$ with $b\in U_0$, $c\in V_0$ and all four sizes $n/2+O(1)$. For $P_d=(U_0\times V_0)\cup(U_1\times V_1)$ we have
\begin{equation}\label{cutid}
 \Delta(F_a\setminus P_d)+\Delta\big(F_d\triangle(P_d\setminus F_a)\big)=O(1).
\end{equation}
Here $\triangle$ denotes symmetric difference. Every vertex of $Y\cup Z$ has degree $n/4+O(1)$ in $F_a$.
\end{lemma}
\begin{proof}
If $abc$ were allowed, the empty graph would absorb it. For any $d\in D_X$, let $J_{ad}$
be the common link restricted to visible edges on the sides
\[
 Y_d=Y\setminus(A_a^Y\cup A_d^Y),\qquad
 Z_d=Z\setminus(A_a^Z\cup A_d^Z).
\]
Every $y\in Y_d$ has degree at least $|Z_d|-p-2f-s\ge |Z_d|/2-O(1)$, and similarly on the other side. In \textup{(D)} this follows from $|Z_d|\ge n-2p\ge2p+4f$. If $b,c$ were connected, a shortest path would have length at most seven. If it were longer, its vertices at positions $0,4,8$ would have pairwise disjoint neighbourhoods in $Z_d$, a contradiction. Such a path would give an absorber with at most $21$ edges. Hence $J_{ad}$ has exactly two components. Each contains half the vertices of each side up to an error of $O(1)$.

In \textup{(D)} every ordinary vertex has degree at least half the opposite side. Each component contains ordinary vertices on both sides, so both sides split exactly in half. Thus $|Z_d|/2\ge |Z_d|-p-2f$, forcing $|Z_d|=n-2p=2p+4f$, and likewise for $Y_d$. Hence
$n=4(p+f)$ and in each of $I=Y,Z$ the two missing neighbourhoods
$A_a^I,A_d^I$ are disjoint of size $p$. For ordinary $y\in Y_d$,
the sets
\begin{equation}\label{mx:saturation}
 A_y^Z,\qquad N_{\mathcal F}(ay),\qquad N_{\mathcal F}(dy)
\end{equation}
are disjoint subsets of $Z_d$ of sizes $p,f,f$, as they must account
for all $p+2f$ nonneighbours there.

If $p>0$, we are in \textup{(D)}. Take $z\in A_d^Z$. Then $z\notin A_a^Z$.
Since $|D_X|\ge n-2p-f-s>p$, some $d'\in D_X$ sees $z$, so $z\in Z_{d'}$.
Even if $z\in S$, its component in $J_{ad'}$ meets only half of
$Y_{d'}$. From the at least $p+2f$ nonneighbours of $z$ in $Y_{d'}$
exclude $S,A_d^Y,N_{\mathcal F}(d'z)$. At least $f-s>0$ choices
remain. Any such $y$ is ordinary and belongs to $Y_d$. As $yz$ is
visible and absent from $J_{ad'}$, we have
$z\in A_y^Z\cup N_{\mathcal F}(ay)\subseteq Z_d$ by
\eqref{mx:saturation}, a contradiction.

Thus $G=K$ in both cases. Write the components as $(U_0,V_1)$ and $(U_1,V_0)$ with $b\in U_0$ and $c\in V_0$. Every visible pair in $P_d$ belongs to $F_a\cup F_d$. In each row and column these links therefore cover at least $n/2-O(1)$ entries of $P_d$, and each has at most $n/4+O(1)$ entries in total. This gives the degree estimate and~\eqref{cutid}, including at vertices of $S$.
\end{proof}

We next use two of these partitions to label the vertices. We only need to bound forbidden triples outside $A_0(\lambda)$.

\begin{lemma}\label{root}
Under the hypotheses of Lemma~\ref{mx:root}, there is a labelling $\lambda$ with $n/4+O(1)$ vertices of each label in each class such that every vertex lies in $O(n)$ triples of $\mathcal F\setminus A_0(\lambda)$.
\end{lemma}
\begin{proof}
At most $n/4+O(1)$ vertices $d\in D_X$ give the same $P_d$. Indeed, fix $y\in Y$ and put $W=P_d(y)\setminus F_a(y)$. Then $|W|=n/4+O(1)$ and each such $d$ satisfies $|F_d(y)\cap W|=|W|-O(1)$. If $q$ vertices give this split, counting over $z\in W$ gives $q(|W|-O(1))\le f|W|$, as required. Since $|D_X|\ge3n/4-O(1)$, there are two distinct partitions.

Intersect their two splits of $Y$ and likewise those of $Z$, matching the blocks with the same two indices. Each vertex of a nonempty block has $n/4-O(1)$ or more $F_a$-neighbours in the corresponding block by~\eqref{cutid}. Thus corresponding blocks are either both empty or both of size at least $n/4-O(1)$. If one intersection were empty, the diagonally opposite intersection would have size $O(1)$ and hence also be empty. Since $b,c$ have indices $00$, the partitions would coincide. Thus all four blocks on each side have size $n/4+O(1)$.

Give corresponding blocks the same label in $\Gamma$, with $b,c$ labelled zero. Write $Y_i,Z_i$ for the blocks. Each $F_a$-neighbourhood differs from its corresponding block by $O(1)$ vertices. No further split can separate two vertices in the same block, since their common $F_a$-neighbourhood has size $n/4-O(1)$ by~\eqref{cutid}. Corresponding blocks must lie on matching sides of the split. Thus each split pairs the four labels, and the resulting involution is $i\mapsto i+t$ for some $t\ne0$. By~\eqref{cutid}, for each $d\in D_X$ there is such a $t=t(d)$ with
\[
 |F_d(y)\triangle Z_{\lambda(y)+t}|=O(1),\qquad
 |F_d(z)\triangle Y_{\lambda(z)+t}|=O(1)
\]
for every $y,z$. Put $D_X(t)=\{d\in D_X:t(d)=t\}$. Each type determines its split, so $|D_X(t)|\le n/4+O(1)$. Since $|D_X|\ge3n/4-O(1)$, all three types occur $n/4+O(1)$ times each.

Repeat the argument at $b$, obtaining blocks $X_i,Z'_i$ with $a,c$ labelled zero and types on $D_Y=N_H(ac)\setminus S$. The equality $F_a(b)=F_b(a)$ identifies $Z'_0$ with $Z_0$ up to $O(1)$ vertices. For $d\in D_X(t)$ the equality $F_d(b)=F_b(d)$ identifies the block $Z'_i$ indexed by $d\in X_i$ with $Z_t$ up to $O(1)$ vertices. All three types occur, so we may rename the labels to have $|Z'_i\triangle Z_i|=O(1)$ and $D_X(t)\subseteq X_t$. Every permutation fixing zero is linear on $\Gamma$. Similarly $F_y(a)=F_a(y)$ gives $D_Y(t)\subseteq Y_t$. Use the blocks $X_i,Y_i,Z_i$ for $\lambda$.

Fix $y\in Y$. The vertices of $D_X$ contribute only $O(n)$ forbidden nonzero-sum triples at $y$. For $t\ne0$ put $W=Z_{\lambda(y)+t}$. Then
\[
 \sum_{x\notin D_X(t)}|F_x(y)\cap W|
 \le f|W|-|D_X(t)|\big(|W|-O(1)\big)=O(n).
\]
Summing over $t\ne0$ bounds the contribution from $X_0$. Only $O(1)$ vertices of $X$ remain. The same column count works at every $z\in Z$. At $x\in X$ use the types on $D_Y$, replacing $Z'_i$ by $Z_i$ at a cost of $O(1)$ per row.
\end{proof}

We record an exchange used here and in Section~\ref{subsec:parity-absorption}. For disjoint triples $T=abc,U=uvw$ in class order write $M(T,U)$ for
the six cross-class edges between them. We allow a change $T\to U$ if
\[
 ubc,\ avc,\ abw,\qquad uvc,\ ubw,\ avw
\]
all belong to $H$. The first three decompose $M(T,U)\cup\partial T$,
and the other three decompose $M(T,U)\cup\partial U$.

\begin{lemma}\label{mx:triple}
Suppose that for every ordinary triangle $V$ of $G$, $\partial V$ has an absorber with at most $21$ edges protecting $S$. Then for every triangle $T$ in $G[S]$, $\partial T$ has an absorber with at most $39$ edges protecting $S$.
\end{lemma}
\begin{proof}
Write $T=abc$. To find $U=uvw$ with $T\to U$, choose $u,v,w$ in order.
They must be adjacent in $G$ to $\{b,c\},\{a,u,c\},\{a,b,u,v\}$,
respectively, and satisfy one, two and three forbidden-triple
restrictions. Thus the numbers available before excluding $S$ and
previous vertices are at least
\[
 n-2p-f,\qquad n-3p-2f,\qquad n-4p-3f.
\]
The last bound is at least $f\ge\eta n$ in \textup{(D)} and at least $n/4-3C$ in \textup{(K)}. Applying these bounds twice gives $\Omega(n^6)$ ordered pairs of disjoint triples $U,V$ outside $S$ with $T\to U\to V$. Fix $V$ admitting $\Omega(n^3)$ choices of $U$. Since $V$ is a triangle of $G$, by hypothesis $\partial V$ has an absorber $B'$ with at most $21$ edges protecting $S$. We can now choose $U$ avoiding all
vertices incident with $B'$, since this excludes $O(n^2)$ choices.
Each edge of $M(T,U)$ and $M(U,V)$ meets $U$, and $B'$ avoids $\partial V$ by definition. Thus the desired absorber is the edge-disjoint union
\[
 B'\ \dot\cup\ M(T,U)\ \dot\cup\ M(U,V)\
       \dot\cup\ \partial U\ \dot\cup\ \partial V .
\]
In its empty state use $B'$ and the two changes with $\partial U$ and
$\partial V$, in that order. In the full state use the changes with
$\partial T$ and $\partial U$, and decompose $B'\cup\partial V$.
\end{proof}

\subsection{Absorption with a parity condition}\label{subsec:parity-absorption}

Let $\lambda$ be a labelling by $\Gamma$ and $A_0=A_0(\lambda)$. Orient the layers cyclically from $X$ to $Y$ to $Z$ to $X$. For an edge $uv$ in this order define, over $\mathbb F_2$,
\[
 \omega(uv)=\ind_{\lambda(u)=0}+[\lambda(u),\lambda(v)],\qquad
 [i,j]=i_1j_2+i_2j_1,\qquad
 \phi(J)=\sum_{e\in E(J)}\omega(e).
\]
Expanding $\ind_{i=0}=(1+i_1)(1+i_2)$ gives
\begin{equation}\label{eq:zero-sum-parity}
 \phi(\partial T)=\ind_{T\in A_0}.
\end{equation}
Thus every Latin square meets $A_0$ in $\phi(K)$ triples modulo two. Writing $s_I$ for the sum of the labels in class $I$ and $z_I$ for the number of its zero labels, we have
\begin{equation}\label{par}
 \phi(K)=n(z_X+z_Y+z_Z)+[s_X+s_Z,s_Y+s_Z].
\end{equation}

\emph{Sparse packings.} Suppose we need $h=o(n^2)$ edge-disjoint triangles in a graph on $O(n)$ vertices. Each request has either $\Omega(n^3)$ allowed choices or $\Omega(n)$ allowed choices through a specified edge. The specified edges are distinct, fixed in advance and form a graph $R$ with $\Delta(R)=o(n)$. Even if the types are chosen successively, there is such a packing with maximum degree at most $2\Delta(R)+2\lceil\sqrt h\rceil$.

Choose greedily, avoiding used edges and all edges of $R$ except the one requested, if any. Use each vertex at most $\lceil\sqrt h\rceil$ times apart from requests specifying an incident edge. This gives the degree bound and excludes at most $3h/\lceil\sqrt h\rceil=O(\sqrt h)$ vertices from free choices when $h>0$. Used and reserved edges together have maximum degree $o(n)$, so we lose only $o(n^3)$ choices for an unrestricted request and $o(n)$ for one with a specified edge.

We apply this argument to pairs with many forbidden nonzero-sum extensions.
\goodbreak\begin{lemma}\label{lem:parity-cover}
Suppose $G=K$, $f\le n/4+C$ and $\lambda$ satisfies the conclusion of Lemma~\ref{root}. If $\phi(K)=0$ or $A_0\not\subseteq\mathcal F$, there is an allowed packing whose removal leaves a graph $J$ with
\[
 \phi(J)=0,\qquad \hat\delta(J)\ge n-O(n^{3/4}),
\]
such that every edge of $J$ lies in at most $\sqrt n$ triples of $\mathcal F\setminus A_0$.
\end{lemma}
\begin{proof}
If $\phi(K)=1$, first take one triangle in $A_0\setminus\mathcal F$. Call a pair bad if it lies in more than $\sqrt n$ triples of $\mathcal F\setminus A_0$. The bound on $\mathcal F\setminus A_0$ gives $O(\sqrt n)$ bad pairs at each vertex and $O(n^{3/2})$ in total.

Let $R$ consist of the uncovered bad pairs. In the remaining graph each edge of $R$ has at least $n-f-n/4-O(1)\ge n/2-O(1)$ allowed nonzero-sum extensions. Apply the sparse packing argument above with $h=|R|$ to cover these edges by such triangles. The maximum degree of this packing is $O(\Delta(R)+\sqrt h)=O(n^{3/4})$, and~\eqref{eq:zero-sum-parity} gives $\phi(J)=0$.
\end{proof}

We now allow only nonzero-sum triangles. Two zero-sum triangles can be absorbed together.

\begin{lemma}\label{lem:pair-absorption}
Let $G$ be locally balanced with $\hat\delta(G)=n-o(n)$. Suppose each class has $n/4+O(1)$ vertices of each label. Assume all zero-sum triangles are forbidden and each edge lies in at most $o(n)$ other forbidden triangles. For every fixed $s$ and all sufficiently large $n$, every locally balanced $F\subseteq G[S]$ with $|S|\le s$ and $\phi(F)=0$ has an absorber with $O(|E(F)|)$ edges protecting $S$.
\end{lemma}
\begin{proof}
We first absorb the edges of a nonzero-sum triangle $T$ of $G$ by taking a fresh triple $U$ with the same labels in class order. Require $T\to U$ and $U\in H$. Then $M(T,U)\cup\partial U$ absorbs $\partial T$.

Next let $T_1,T_2$ be edge-disjoint zero-sum triangles. If they meet, take the class of their common vertex first. Write their labels as $(a_i,b_i,c_i)$ for $i=1,2$. Choose
\[
 r\notin\{a_1,a_2\},\qquad s_i\notin\{b_i,b_i+a_i+r\},\qquad s_1\ne s_2.
\]
Each $s_i$ has at least two choices. Take $U_i=xy_i z_i$ with labels $(r,s_i,r+s_i)$, using fresh vertices except for the shared $x$. In the change $T_i\to U_i$ the three label increments are the three distinct nonzero elements of $\Gamma$. Hence all six mixed triples have nonzero sum. The two sets $M(T_i,U_i)$ are disjoint by our choice of the first class.

Take a fresh $x'$ of label $r+k$, where $k\notin\{0,s_1+s_2\}$. The two rows below decompose a graph $B$ and $B\cup\partial U_1\cup\partial U_2$, respectively, into nonzero-sum triangles.
\[
 \begin{array}{ll}
  \text{Empty}& x'y_1z_2,\ x'y_2z_1,\\
  \text{Full}& xy_1z_2,\ xy_2z_1,\ x'y_1z_1,\ x'y_2z_2.
 \end{array}
\]
Add $M(T_i,U_i)\cup\partial U_i$ for $i=1,2$ to $B$. In the empty state use the first row and the changes with $\partial U_i$. In the full state use the second row and the changes with $\partial T_i$.

In both constructions choose the fresh vertices uniformly without replacement in their label classes, avoiding any bounded set. Each required new edge is missing with probability $o(1)$. For each required nonzero-sum triple, expose one fresh vertex last. If the other two vertices are adjacent, only $o(n)$ choices for the last vertex are forbidden. A union bound gives all required triangles in $H$.

Finally, ignoring prohibitions, apply Lemma~\ref{lem:inverse}\textup{(ii)} to $F$, with all new vertices outside $S$. Here $\mathcal P(\gamma,n)$ holds for a fixed $\gamma>0$ since $\hat\delta(G)=n-o(n)$. Let $B_0$ be the resulting absorber. The decompositions of $B_0$ and $B_0\cup F$ have the same parity of zero-sum triangles by~\eqref{eq:zero-sum-parity}. If both counts are odd, add the same zero-sum triangle of $G$ outside $S\cup V(B_0)$ to $B_0$ and both decompositions. Such a triangle exists by the degree and class sizes.

In each decomposition separately pair the zero-sum triangles. Construct an absorber for each pair and each remaining triangle, using fresh vertices outside $S$, $V(B_0)$ and all earlier choices. Take the union of these absorbers with $B_0$. For either decomposition use the full states of its absorbers and the empty states of all others. This protects $S$ and uses $O(|E(F)|)$ edges, with an absolute implied constant. For $F=\varnothing$ take the empty absorber.
\end{proof}

\section{Iterative absorption}\label{sec:down}

We prove Theorems~\ref{thm:down} and~\ref{thm:transfer} by iterative absorption. We reserve absorbers only for remainders of parity zero. When there is no parity restriction we set all edge weights defining $\phi$ to zero.

\subsection{Absorbers, packings and paths}\label{subsec:absorption-tools}

We first reduce \textup{(D)} and \textup{(K)} to the same absorption argument. In the following lemma $\phi(J)$ denotes the sum over $E(J)$ of fixed edge weights in $\mathbb F_2$.

\begin{lemma}\label{mx:absorber}
If \textup{(D)} or \textup{(K)} of Theorem~\ref{thm:down} fails, there is a sequence of locally balanced graphs $G$ with class size $n\to\infty$. None admits an allowed decomposition, and all satisfy the following conditions for some fixed $\eta_0,\gamma>0$.
\begin{enumerate}[leftmargin=2.5em]
\item[(i)] $1-4p/n-3f/n\ge\eta_0$ and $G$ satisfies $\mathcal P(\gamma,n)$. Every edge has at least $\gamma n$ allowed extensions and every opposite pair in each allowed link has at least $\gamma n^2$ three-edge paths.
\item[(ii)] $\phi(G)=0$ and $\phi(\partial T)=0$ for every allowed triangle $T$.
\item[(iii)] For each fixed $s$ and all sufficiently large $n$, every locally balanced $F\subseteq G[S]$ with $|S|\le s$ and $\phi(F)=0$ has an absorber with $O(|E(F)|)$ edges protecting $S$, with the implied constant independent of $s$.
\end{enumerate}
\end{lemma}
\begin{proof}
In \textup{(K)} the stated obstruction precludes an avoiding Latin square. If \textup{(K)} fails, take a sequence of unavoidable arrays with no such obstruction and put $G=K$. If \textup{(D)} fails, take a sequence of counterexamples to \textup{(D)}. Whenever $G=K$ in this second case, the same obstruction is absent. Indeed, if every label occurs in each class and $A_0\subseteq\mathcal F$, each label class has size at most $f\le n/4$ since it is the set of zero-sum extensions of some pair. All sizes would then be $n/4$, giving $\phi(K)=0$ by~\eqref{par}.

First suppose that for every fixed $s$ and all sufficiently large $n$, given any set $S$ of size at most $s$ and any triangle $T$ outside $S$, there is an absorber for $\partial T$ with at most $21$ edges that protects $S$. Take $\phi\equiv0$. In \textup{(D)}, (i) follows from $1-4p/n-3f/n\ge f/n\ge\eta$ and Lemma~\ref{lem:nonext-rich}. In \textup{(K)}, $1-3f/n\ge1/5$ for large $n$, and the link counts follow from minimum degree at least $3n/4-C$ in each allowed link.

For (iii), ignore prohibitions and apply Lemma~\ref{lem:inverse}\textup{(ii)} to $F$ with all new vertices outside $S$. Let $B$ be the resulting absorber. Apply Lemma~\ref{mx:triple} separately to each triangle in the decompositions of $B$ and $B\cup F$, each time protecting $S\cup V(B)$ and the vertices of all earlier absorbers. Each of the $O(|E(F)|)$ steps adds at most $39$ edges, so the protected set has size $O_s(1)$. Combine the states as at the end of the proof of Lemma~\ref{lem:pair-absorption}.

Otherwise, for some fixed $s$ we may pass to a subsequence with sets $S$ and ordinary triangles as in Lemma~\ref{mx:root}. Thus $G=K$ and Lemma~\ref{root} gives a labelling $\lambda$. Use the edge weights defined by this labelling. Since the stated obstruction is absent, Lemma~\ref{lem:parity-cover} applies. Delete the edges of the resulting packing from $G$ and forbid all remaining zero-sum triangles in addition to the original prohibitions. A decomposition would extend to one of the original graph. Now (ii) holds by~\eqref{eq:zero-sum-parity}, and (iii) follows from Lemma~\ref{lem:pair-absorption}.

For this new graph we have $p=O(n^{3/4})$ and $f\le n/4+O(\sqrt n)$, so $1-4p/n-3f/n\ge1/5$ for large $n$. Since $p=o(n)$, every rectangle has $n-o(n)$ common neighbours and $\mathcal P(\gamma,n)$ holds for small fixed $\gamma$. Each allowed link has sides of equal size $d\ge n-p$ and minimum degree at least $d-p-f$. Thus every opposite pair has at least $(d-p-f-1)(d-2p-2f-1)$ three-edge paths. This proves (i).
\end{proof}

We control the uncovered degrees by testing all vertex stars simultaneously.
\begin{lemma}\label{lem:packing}
Fix $C\ge1$. Let $J$ have at most $Cm$ vertices and minimum degree at least $m/C$. Suppose a family of its triangles has weights $w(T)$ in $[0,C/m]$ summing to $1\pm\sigma$ at each edge, where $0\le\sigma\le1/4$. Then some edge-disjoint subfamily leaves an uncovered graph of maximum degree $O_C((\sigma+m^{-1/900})m)$.
\end{lemma}
\begin{proof}
It suffices to consider large $m$ in terms of $C$. Put $D=m/(2C)$ and retain each triangle $T$ independently with probability $Dw(T)$. In the resulting $3$-graph $\mathcal H$ on $E(J)$ the expected degrees are $(1\pm\sigma)D$. By Chernoff bounds we may assume all degrees are $(1\pm s)D$, where $s=\sigma+m^{-1/3}$. Write $\Delta=\Delta(\mathcal H)=\Theta_C(m)$. The codegrees are at most $1\le\Delta^{1/2}$.

Apply Ehard, Glock and Joos~\cite[Theorem~1.2]{EGJ} with $r=3$, $\delta=1/2$ and $\nu=\delta/(50r^2)=1/900$. Both $e(\mathcal H)$ and the number of tests are polynomial in $m$, hence at most $\exp(\Delta^{\nu^2})$ for large $m$. For each $v\in V(J)$, use the indicator of the triangles containing $v$ as a test function on $E(\mathcal H)$. This test has maximum weight one and total weight equal to half the sum of the hypergraph degrees on the star at $v$, hence at least $(1-s)D\deg_J(v)/2>\Delta^{3/2}$. Each matched triangle containing $v$ covers two edges of its star. A single matching therefore covers a proportion at least $(1-\Delta^{-\nu})(1-s)D/\Delta$ of each star, leaving an uncovered proportion at most $2s+\Delta^{-\nu}$.
\end{proof}

Directed paths restore local balance here and correct indegrees in Section~\ref{sec:cyclic}.
\goodbreak\begin{lemma}\label{lem:routing}
Partition the vertices of an oriented graph into $k\ge2$ cyclically ordered groups of size at least two. Suppose that any two distinct vertices in groups $i,i+2$, respectively, are joined in this order by at least $h$ directed two-edge paths through group $i+1$. Given $P$ ordered pairs of distinct vertices (repetitions allowed) with at most $d$ endpoint occurrences per vertex and $1/h,d/h,P/h^2\ll1/k$, we can join them by edge-disjoint directed paths whose union has maximum degree $O_k(1+d+P/h)$.
\end{lemma}
\begin{proof}
For each request choose the unique length in $\{2,\ldots,k+1\}$ that leads cyclically to the target group. Choose distinct internal vertices greedily along unused edges, avoiding both endpoints and reserving the last two steps. Use each vertex internally at most $\lceil4kP/h\rceil$ times. For $P>0$ this excludes at most $h/4$ vertices since there are at most $kP$ internal occurrences. By hypothesis each vertex has at least $h$ out-neighbours in the next group and loses at most $d+2\lceil4kP/h\rceil\ll h$ edges. This permits the greedy steps, and at most $h/4+2d+4\lceil4kP/h\rceil+O(k)<h$ paths are lost in the last two steps.
\end{proof}

\subsection{The Proof of Theorems~\ref{thm:down} and~\ref{thm:transfer}}\label{subsec:absorption-proof}

\begin{proof}
By the reduction of \textup{(S)} in Section~\ref{subsec:local-criterion}, it suffices to rule out a sequence of counterexamples to Theorem~\ref{thm:transfer} and a sequence as in Lemma~\ref{mx:absorber}. We call the latter the dense case. In this case put $\beta=1-4p/n-3f/n\ge\eta_0$. Corollary~\ref{cor:domain} with $u=v=\beta/6$ gives the weight bounds of Theorem~\ref{thm:transfer} with $a=\eta_0/6$, $A=1/6+6/\eta_0$.

In Theorem~\ref{thm:transfer} take $\phi\equiv0$. Lemma~\ref{lem:inverse}\textup{(ii)} gives the absorbers in Lemma~\ref{mx:absorber}\textup{(iii)} by choosing all new vertices outside $S$. The prohibitions exclude $o(n)$ extensions of each edge and $o(n^2)$ paths between any two opposite vertices in a link. Thus in both cases $\mathcal P(\gamma,n)$ holds for some fixed $\gamma>0$. Each edge has at least $\gamma n$ allowed extensions, and any two opposite vertices in an allowed link are joined by at least $\gamma n^2$ three-edge paths. Extend $w$ by zero to all other triples.

\emph{Step 1. Choosing the nested sets and absorbers.} Choose constants with
\[
 1/n\ll 1/M\ll\kappa\ll\xi\ll\rho\ll\epsilon\ll\lambda
 \ll\alpha\ll\tau\ll\gamma,a,1/A,1.
\]
In the dense case take $\gamma\le\eta_0$. We require $\epsilon+\xi/\rho\ll\lambda\alpha^2$, $\lambda\ll\tau\alpha/A$, $\rho\ll\epsilon\alpha$ and $\kappa\ll\rho^2\alpha$. All implicit constants below may depend on $\gamma,a,A$. The constants in the concentration bounds may also depend on the fixed sampling and error parameters. Take $m_0=n$ and $m_{i+1}=\lfloor\alpha m_i\rfloor$, stopping at the last size $m_\ell\ge M$. In each class $C$ choose a uniform random order independently and use its first $\lfloor m_i|C|/n\rfloor$ vertices to form the nested sets $V_i$. Put $V_{\ell+1}=\varnothing$ and $d(v)=d_{\rm p}(v)/n$.

At each stage $i<\ell$, Steps~2--4 cover all remaining edges meeting $V_i\setminus V_{i+1}$ and leave $G[V_{i+2}]$ intact.

At scale $i$ take $(V,r)=(V_i,m_i)$ and, if $i<\ell$, also $(V,r)=(V_{i+1},m_{i+1})$. In (1) and (2) the prescribed vertices (roots) lie in $V_i$ and the remaining vertices are counted in $V$.
\begin{enumerate}
\item Each $v\in V_i$ has $(d(v)\pm\xi)r$ neighbours in each other class of $V$. At each edge of $G[V_i]$ the sum of $(n/r)w$ over triangles with third vertex in $V$ is $1\pm\xi$.
\item The common-neighbour counts in \textup{(P1)} and the allowed extension counts at edges are at least $\gamma r/2$ in $V$. In each allowed link, opposite endpoints have at least $\gamma r^2/2$ three-edge paths with both internal vertices in $V$. The roots here are the centre and both endpoints. Each edge has at most $(f/n+\xi)r$ forbidden extensions in $V$.
\item $G[V_i]$ satisfies $\mathcal P(\gamma/2,m_i)$.
\end{enumerate}

To allow for later deletions, first replace $\xi,\gamma/2$ by $\xi/2,3\gamma/4$, respectively. Condition on the roots lying in $V_i$. For any fixed family of ordered $j$-tuples of distinct non-root vertices, $j=1,2$, the expected count in $V$ is its size times $(r/n)^j$ up to $O(r^{j-1})$. Indeed, fixing which roots lie in $V$ and exposing the free vertices successively gives conditional probabilities $r/n+O(1/n)$ since each class has size at least $\gamma n$. This holds uniformly in the root positions, also for bounded weights such as $nw$. A swap in the sample changes the count by $O(r^{j-1})$. Bounded differences for the $O(r)$ draws without replacement give failure probability $\exp(-\Omega(r))$ for a deviation of any fixed positive multiple of $r^j$.

For \textup{(P3)} we count the original admissible pairs and separately require each originally rich rectangle in $V_i$ to retain at least $3\gamma m_i/4$ common neighbours. For each $k\le4$ the sum of the selection probabilities over ordered $k$-tuples of roots is $O(m_i^k)$, since it counts such tuples in $V_i$ in expectation. Thus the failure probability at scale $i$ is $O(m_i^4)\exp(-\Omega(\alpha m_i))$. Summing over the geometrically spaced scales gives a bound below $1/2$ for large $M$.

Expose only $V_\ell$, without conditioning on the sampling estimates. Its classes have size at most $B=\lceil(M+1)/\alpha\rceil$. For each of the at most $2^{3B^2}$ locally balanced $F\subseteq G[V_\ell]$ with $\phi(F)=0$, in a fixed order choose an absorber as in Lemma~\ref{mx:absorber}\textup{(iii)} protecting $V_\ell$ and the endpoints of earlier absorbers. The number of vertices to protect stays bounded in terms of $B$, since each absorber has $O(B^2)$ edges. The absorbers are edge-disjoint and their choice depends only on $V_\ell$.

Let $T$ be the set of their endpoints outside $V_\ell$. Given $V_\ell$, the remaining orders are uniform. Let $V_i$ be the largest of the nested sets with $m_i\le\sqrt n$. Each vertex of $T$ lies in this set with probability $O(n^{-1/2})$. By nesting and a union bound we can meet the stronger sampling estimates while avoiding $T$ at all these scales.

Remove $T$ from every $V_i$ with $i>0$. Each affected scale exceeds $\sqrt n$ and loses $O_B(1)$ vertices. This costs $O_B(r^{j-1})$ in a count with $j$ free vertices and $O_B(A/r)$ in a normalized weight sum. In \textup{(P3)} we lose $O_B(1)$ witnesses and $O_B(r)$ admissible pairs. Thus the stated tolerances hold. Every reserved edge meets $T$ since the absorbers protect $V_\ell$, so none lies in $V_1$. Delete these edges from the uncovered graph, keeping $G$ for the original graph. Their union is locally balanced by the empty states.

Deletions may cause errors of order $\alpha$. Since $\kappa\ll\alpha$, we correct the edge sums before applying Lemma~\ref{lem:packing}.

\begin{claim}\label{cl:scale}
Let $i<\ell$ and $m=m_i$. If $J_0\subseteq G[V_i]$ is locally balanced and $\Delta(G[V_i]\setminus J_0)\le3\alpha m$, then an allowed packing in $J_0$ leaves maximum degree at most $\kappa m$.
\end{claim}
\begin{proof}[Proof of the claim]
Under the hypotheses of Theorem~\ref{thm:transfer}, $J_0$ satisfies $\mathcal P(\gamma/4,m)$ and each edge has at most $2\xi m$ forbidden extensions. Restrict $(n/m)w$ to allowed triangles of $J_0$. Each edge loses at most $6\alpha m$ extensions ($3\alpha m$ per endpoint), so the locally balanced discrepancy is at most $\xi+6A\alpha$ in absolute value. Choose $\alpha$ and then $\xi$ so that $C_0(\gamma/4)(\xi+6A\alpha)\le a/2$. Lemma~\ref{lem:inverse}(i) corrects the weights to a fractional decomposition with weights in $[a/(2m),2A/m]$.

In the dense case the degree deficit at scale $m$ is at most $p/n+\xi+3\alpha$ and the forbidden proportion is at most $f/n+\xi$. The slack in Corollary~\ref{cor:domain} is at least $\beta-7\xi-12\alpha\ge\eta_0/2$. Taking $u=0$ gives $v\ge\eta_0/6$ there, hence weights at most $6/(\eta_0 m)$.

In both cases $\delta(J_0)\ge\gamma m/4$. Apply Lemma~\ref{lem:packing} with $\sigma=0$ and a fixed $C$ independent of the scale, choosing $M$ so that $O_C(m^{-1/900})\le\kappa$ for all $m\ge M$.
\end{proof}

\emph{Step 2. Balancing the reserve.}
At stage $i$ the uncovered graph $J$ on $V_i$ is locally balanced and satisfies
\[
 G[V_{i+1}]\subseteq J\subseteq G[V_i],
 \qquad \Delta(G[V_i]\setminus J)\le\epsilon m_i .
\]
This holds at $i=0$ since the reserved graph has $O_B(1)$ edges and none inside $V_1$. Suppose $i<\ell$ and put
\[
 m=m_i,\qquad U=V_{i+1},\qquad u=m_{i+1},\qquad
 W=V_i\setminus U,\qquad U'=V_{i+2}.
\]
We must cover every edge meeting $W$ without touching $G[U']$. The edges used inside $G[U]$ must have maximum degree at most $\epsilon u$.

Put $J_U=G[U]$ and orient all edges cyclically by class, taking divergence to be outdegree minus indegree. Take each crossing edge of $J$ between $W$ and $U$ independently with probability $\rho$ to form $R^0$. Put
\[
 t=\rho u,\qquad \delta=\rho\epsilon+\xi.
\]
For $x\in W$, let $B_x^0$ be the set of its $R^0$-neighbours in either of the other two classes, as specified by the context. We may arrange the following simultaneously.
\begin{enumerate}
\item $|B_x^0|=(d(x)\pm O(\epsilon/\alpha+\xi))t$ and $|B_x^0\cap U'|\le2\alpha t$. Every vertex of $U$ has $R^0$-degree at most $3\rho m$.
\item For $x\ne x'$ in $W$ and a common target class we have
\[
 |B_x^0\cap B_{x'}^0|\le2\rho t,\qquad
 \text{and if $xx'\in E(G)$,}\quad
 |\{z\in B_x^0\cap B_{x'}^0:xx'z\in H\}|\ge\gamma\rho t/4.
\]
\item For $x\in W$ and any opposite pair $y,z\in U$ in $L_x(H)$, at least $\gamma t^2/3$ three-edge paths between them in that link have their internal vertices in the two sets $B_x^0$. At every vertex $y$ of this link in $U$,
\[
 \sum_{z\in B_x^0}(n/t)w(xyz)=1\pm O(\xi+\epsilon/\alpha)
\]
where $B_x^0$ is in the class opposite $xy$.
\item All divergences of $J_U\cup R^0$ are $O(\delta m)$ in absolute value.
\end{enumerate}

In (3) only the internal vertices of a path must be neighbours of $x$ in $J$ before sampling. The missing crossing edges cost at most $2\epsilon mu$ such paths, at most $A\epsilon m/u$ in the normalized sum and at most $2\epsilon m$ common neighbours in (2). Each remaining path or common neighbour is counted with probability $\rho^2$. In the sum, each term survives with probability $\rho$. Rescaling from $u$ to $t$ cancels this factor. Also, $U'$ has at most $\alpha u$ vertices in each class. At a vertex of $U$, local balance of $J$ makes the expected divergence $1-\rho$ times its divergence in $J_U$, which is $O(\xi u)$ by Step~1. At an outer vertex it is $O(\rho(\xi u+\epsilon m))$.

Chernoff bounds give (1), (2) and (4). For (3) use bounded differences on $O(u)$ independent choices, each affecting at most $2u$ paths or weight at most $A/t$. With fixed constants the failure probabilities are exponentially small in $m$, so a union bound suffices.

The divergences sum to zero. Route each negative unit to a positive unit along unused crossing edges in the cyclic order $W_1,U_2,W_3,U_1,W_2,U_3$, with subscripts denoting classes. For an intermediate vertex in $W$ we must exclude $U$ from $V_i$. Thus by (P1) and Step~1 the number of available two-edge paths per test is at least
\[
 \min\{\gamma u/2,\gamma m/2-u\}-2(\epsilon+3\rho)m\ge h:=\gamma u/4 .
\]
Here $d=O(\delta m)$ and $P=O(\delta m^2)$. Since $\delta\ll\lambda\rho\alpha^2$, Lemma~\ref{lem:routing} gives paths whose union has maximum degree $O_\gamma(1+\delta m/\alpha)\le\lambda t$. Adding them to $R^0$ gives $R$ with $J_U\cup R$ locally balanced.

\emph{Step 3. Covering the edges within $W$.} Put $J_0=J\setminus(J_U\cup R)$. This graph is locally balanced and satisfies
\[
 \Delta(G[V_i]\setminus J_0)\le \epsilon m+2u+3\rho m+\lambda t\le3\alpha m
\]
by the inductive bound, the size of $U$ and the degree bounds on $R$. Claim~\ref{cl:scale} gives a packing in $J_0$ leaving maximum degree at most $\kappa m$.
Cover every remaining edge within $W$ by an allowed triangle with two edges of $R^0$ into $U$. At least $\gamma\rho t/4-2\kappa m>0$ choices remain at each step by (2). By local balance each $x\in W$ now has equally many remaining neighbours in the two eligible classes of $U$. Denote either set by $B_x$, according to the target class. Compared with $B_x^0$ we added at most $\lambda t$ reserve neighbours, lost at most $\kappa m$ in this last covering, and gained at most $\kappa m$ uncovered neighbours from $J_0$. Thus
\[
 \gamma t/2\le |B_x|\le 2t,\qquad
 |B_x\cap U'|\le3\alpha t,\qquad
 |B_x\cap B_{x'}|\le4\lambda t\quad(x\ne x')
\]
for a common target class. Each vertex of $U$ belongs to at most $3\rho m+\lambda t+\kappa m\le4\rho m$ sets, by the degree bounds on $R^0$, the added paths and the uncovered edges of $J_0$.

\emph{Step 4. Covering the crossing edges.}
Process $W$ in a fixed order. At $x$ we need a perfect matching between its two sets in $J_U\cap L_x(H)$, avoiding edges inside $U'$ and all earlier matchings. To control losses in later links, let $b(v,B)$ count the edges of earlier matchings from $v$ into $B$, and let $r_v$ count unprocessed steps for which $v$ belongs to one of the two sets. With $p_*=8A\lambda$ keep the potential
\[
 \Phi=\sum_{v,B} 2^{b(v,B)}(1+p_*)^{r_v}
\]
nonincreasing, where $v$ runs over $U$ and $B$ over the two sets of each unprocessed step. Initially $\Phi\le O(m^2)(1+p_*)^{4\rho m}<2^{\tau t}$ since $A\lambda\ll\tau\alpha$. Thus every relevant $b(v,B)$ stays below $\tau t$.

Suppose the bound holds just before step $x$. The available link has at least $\gamma t^2/4$ three-edge paths between each opposite pair, and $(n/t)w(xyz)$ gives sums $1\pm O(\tau)$ at all vertices. Indeed, (3) in Step~2 applies even to endpoints added to $B_x^0$ later, since it tested all link vertices in $U$. Changing the two sets affects $O(\lambda t)$ vertices per side, and the excluded edges inside them have maximum degree at most $(3\alpha+\tau)t$. These changes cost $O((\lambda+\alpha+\tau)t^2)$ paths and $O(A(\lambda+\alpha+\tau))$ in weight sums.

The surviving edge weights lie in $[a/t,A/t]$. Choose $\tau$ small enough that the error in the sums times $C(\gamma/4)$ is at most $a/2$. Lemma~\ref{lem:link} at scale $t$ gives a distribution on perfect matchings with edge probabilities at most $2A/t$.

For $v$ matched at this step and $B$ from a later step, the partner of $v$ lies in $B$ with probability at most $(2A/t)4\lambda t=p_*$ by the intersection bound. The expected value of $2^{b(v,B)}$ increases by a factor of at most $1+p_*$. Since $r_v$ decreases by one, the expected value of this summand does not increase. Dropping the two current sets, we can choose a matching that does not increase $\Phi$ and complete it to allowed triangles through $x$.

The remaining graph lies in $U$, is locally balanced and contains $G[U']$. Only the matchings used edges inside $G[U]$, and each vertex belongs to at most $4\rho m\le\epsilon u$ matchings. This proves the induction.

The final remainder $F$ is locally balanced on $V_\ell$. Each reserved absorber has parity zero by its empty state, and every triangle used has parity zero. Since $\phi(G)=0$, we have $\phi(F)=0$. Use its reserved absorber in the full state and the others in their empty states, a contradiction.
\end{proof}

\section{Orientations and the nine-cycle case}\label{sec:splitting}

For $f=o(n)$, it remains to treat the two extremal cases. In both cases we find matchings in the links of exceptional vertices and orient the edges between consecutive groups.

\subsection{Matchings, local optimality and sparse packings}\label{sec:choices}
At an exceptional vertex we prescribe the number of matching edges between each pair of groups. Only pairs of groups with a positive prescribed count need to be dense.

\begin{lemma}\label{lem:table}
Let each side of a bipartite graph be partitioned into at most four groups. Let $(a_{ij})$ be a nonnegative integer matrix whose row and column sums are the group sizes. For each pair of groups with $a_{ij}>0$, suppose that each vertex has $o(\rho n)$ nonneighbours in the other group and that at least one group has size at least $\rho n$, where $\rho n\to\infty$. Then, for sufficiently large $n$, there is a perfect matching with exactly $a_{ij}$ edges in each pair of groups.
\end{lemma}
\begin{proof}
Among bijections respecting the prescribed counts, which exist by the margin conditions, choose one using the fewest nonedges. Suppose that $x$ is paired with a nonneighbour $y$. By symmetry, we may assume that the group of $x$ has size at least $\rho n$. All but $o(\rho n)$ vertices there see $y$, and all but $o(\rho n)$ have partners adjacent to $x$, summing over at most four groups. Swapping partners with such a vertex reduces the number of nonedges without changing the counts.
\end{proof}

\emph{Local optimality.} Fix the admissible labels at each vertex. Suppose the score of a labelling is a sum over pairs of bounded functions of their endpoint labels. Suppose that at all but $o(n)$ vertices, any admissible change of label decreases the score by $\Omega(n)$. Keeping all other labels fixed, choose the labels of the exceptional vertices to maximize the score. This gives a local optimum after $o(n)$ changes, since the gain from any change elsewhere varies by only $o(n)$.

\emph{Sparse packings.} We use the greedy argument before Lemma~\ref{lem:parity-cover}. In each application $h=o(n^2)$ and $\Delta(R)=o(n)$, so the packing has maximum degree $o(n)$.

\subsection{Orientations with prescribed indegrees}\label{sec:cyclic}

We orient the edges between consecutive groups at random and then correct the indegrees by reversing directed paths. We first consider the two random layers arising from such an orientation.

\begin{lemma}\label{lem:randomlayer}
Let $X,Y,Z$ have sizes $\Theta(n)$ and let $D$ be a bipartite graph on $X,Y$ with all degrees $|Z|/2+o(n)$ and $\Omega(n^2)$ three-edge paths between every opposite pair. Keep $D$ and add each pair in $XZ,YZ$ independently with probability $1/2$. For any $\eta_n\to0$, with high probability every locally balanced graph obtained by changing the two random layers in maximum degree at most $\eta_n n$ admits a decomposition avoiding any family of at most $\eta_n n$ forbidden triangles through each pair.
\end{lemma}
\begin{proof}
Enlarge the scale $n$ by a constant factor if necessary so that all class sizes are at most $n$. Expected codegrees are $|Z|/4$ in $XY$ and $|Z|/4+o(n)$ in $XZ,YZ$ by the degrees in $D$. By Chernoff bounds, with high probability all cross-pair codegrees are $|Z|/4+o(n)$ and every set of at most three vertices in $X\cup Y$ has $\Omega(n)$ common neighbours in $Z$.

With high probability, for every $W\subset Z$ of size at most three, its common neighbourhood contains a positive fraction of every $D$-neighbourhood and both internal vertices of $\Omega(n^2)$ three-edge paths in $D$ between each opposite pair. Indeed, for fixed $W$ the membership indicators are independent with mean at least $1/8$. Changing one affects $O(n)$ paths per pair, so bounded differences and a union bound give failure probability $\exp(-\Omega(n))$. Changing the two random layers affects only $o(n)$ vertices of each such common neighbourhood.

This proves \textup{(P1)} and gives \textup{(P2)} in links at vertices of $Z$. In the link at $x\in X$, join $y$ to $z$ by a path $yz'uz$. Choose $u\in N_D(x)\setminus\{y\}$ adjacent to $z$, then a common neighbour $z'\ne z$ of $x,y,u$ in $Z$. At each step there are $\Omega(n)$ choices. The case of $Y$ is symmetric.

For \textup{(P3)} choose $v\in Z\setminus\{z,z'\}$ seeing $y'$ and take $W=\{z,z',v\}$. Choose $x'\in N_D(y')$ seeing $W$, then a path $y\,x\,u\,x'$ in $D$ with $x,u$ seeing $W$ and $u\ne y'$. For each of $\Omega(n)$ choices of $v$ this gives $\Omega(n^3)$ triples $(x,u,x')$, so $\Omega(n)$ choices of $u$ each admit $\Omega(n^2)$ pairs $(x,x')$. This gives $\Omega(n)$ distinct witnesses $x$ for the first rectangle and $\Omega(n)$ distinct $x'$ for both others.

Thus $\mathcal P(\gamma,n)$ holds for a fixed $\gamma>0$. Assigning weight $4/|Z|$ to each allowed triangle gives edge sums $1+o(1)$. Theorem~\ref{thm:transfer} applies uniformly, since any violating choices along a subsequence would contradict that theorem.
\end{proof}

Consider six or nine groups $V_i$ in cyclic order, with classes given by $i\bmod3$. All edges lie in $E_i$ between $V_i,V_{i+1}$ or in $D_i$ between $V_{i-1},V_{i+1}$ for some $i$. Each edge of $D_i$ is to be the base of a triangle centred in $V_i$. Direct the two other edges towards the centre. We prescribe indegrees for each block of bases.

\begin{lemma}\label{lem:mixed}
Let $Q=\Theta(n)$ and forbid at most $o(n)$ triangles through each pair. Suppose that a locally balanced graph of the above form satisfies
$\sum_i|E_i|=2\sum_i|D_i|$ and $|V_i|=2Q+o(n)$ for all $i$. In each $E_i$, every vertex has $o(n)$ nonneighbours on the opposite side. Suppose each $D_i$ is a disjoint union of one or two blocks $D_i^h$ on sides $L_i^h\subseteq V_{i-1}$ and $R_i^h\subseteq V_{i+1}$ partitioning the two groups. Each side has size $2Q+o(n)$ if there is one block and $Q+o(n)$ if there are two. Each block has all degrees $Q+o(n)$ and $\Omega(n^2)$ paths of length three between every opposite pair.
For $v\in V_i$, define
\[
 r_v=d_{E_{i-1}}(v)-d_{D_{i-1}}(v)
     =d_{E_i}(v)-d_{D_{i+1}}(v)=Q+o(n),
\]
where the equality follows by local balance. This is the number of triangles to be centred at $v$. A quota $r_{v,h}$ counts those with base in block $D_i^h$, so it prescribes the indegree at $v$ from \emph{each} side of that block.

Suppose there are integer quotas $r_{v,h}$ with vertex sums $r_v$ and block sums $|D_i^h|$, with $r_{v,h}=Q/2+o(n)$ in the two-block case. Require the following balance in each rectangle of $E_i$, for all $i,h,k'$.
\begin{equation}\label{eq:near-rect}
 \sum_{v\in L_{i+1}^{k'}}r_{v,h}+
 \sum_{w\in R_i^h}r_{w,k'}=e_{E_i}(L_{i+1}^{k'},R_i^h).
\end{equation}
Then the graph has a decomposition into allowed triangles with one edge in some $D_i$ and centre in $V_i$. If each $D_i$ is a single block, the quota conditions hold automatically.
\end{lemma}

\begin{proof}
Summing the two expressions for $r_v$ over $V_i$ shows that
$|E_i|-|D_i|-|D_{i+1}|$ is constant in $i$, by local balance alone.
Since the sum of these differences is zero by hypothesis,
\begin{equation}\label{eq:near-r}
 |E_i|=|D_i|+|D_{i+1}|,\qquad \sum_{v\in V_i}r_v=|D_i|.
\end{equation}
In the single-block case this gives all conditions with $r_{v,1}=r_v$.

The rectangles $L_{i+1}^{k'}\times R_i^h$ partition $V_i\times V_{i+1}$. Orient all consecutive pairs independently and uniformly, including missing pairs for now. For each $D_i^h$ the pairs directed from $L_i^h,R_i^h$ into $V_i$ form the two random layers of Lemma~\ref{lem:randomlayer}.

Discard the missing pairs. In each rectangle, the target indegree of each vertex differs from half the size of the opposite side by $o(n)$. By Chernoff bounds, with high probability every indegree differs from its mean by at most $n^{2/3}$ and each ordered pair of distinct vertices on one side has $\Omega(n)$ directed two-edge paths. Thus every indegree differs from its target by $o(n)$. By~\eqref{eq:near-rect}, the total deficit equals the total surplus in each rectangle. Pair each unit of deficit with a unit of surplus in the same rectangle. By Lemma~\ref{lem:routing} with $k=2$, $h=\Omega(n)$, $P=o(n^2)$ and $d=o(n)$, reverse paths from deficits to surpluses, changing the orientation of $o(n)$ edges at each vertex. Each reversal adds one at its start and subtracts one at its end, with no other change in indegrees.

In the graph formed by a block $D_i^h$ and its two corrected layers, each $v\in V_i$ receives $r_{v,h}$ edges from each side. At $u\in L_i^h$, exactly $d_{E_{i-1}}(u)-r_u=d_{D_i}(u)$ edges point to $V_i$, and similarly on $R_i^h$. Hence each graph is locally balanced. Lemma~\ref{lem:randomlayer} applies simultaneously to all blocks by a union bound, taking $\eta_n\to0$ slowly enough to cover both the changes and the given forbidden degrees. The edge sets of these graphs partition the original edge set, giving the desired decomposition.
\end{proof}

\subsection{The nine-cycle case}\label{sec:nine}

In the nine-cycle case we first cover the edges between consecutive groups. We then apply Lemma~\ref{lem:mixed} to the remaining graph.

\begin{theorem}\label{thm:nine}
Let $G$ run through a nine-cycle sequence of locally balanced graphs with minimum partite degree at least $3n/4$. If at most $f=o(n)$ triangles through each edge are forbidden, all sufficiently large members have an allowed triangle decomposition.
\end{theorem}

\begin{proof}
Put $s=n/3$, $q=n/4$ and index the groups $V_i$ cyclically modulo nine. Direct each edge from $V_i$ to $V_j$ with $j-i\equiv1\pmod3$. The step $j-i$ modulo nine has representative $1,-2$ or $4$. Call the absolute value of the step its length and let $C_k$ count the remaining edges of length $k$. Local balance makes this orientation Eulerian. Consequently $U=(4C_1+C_2-2C_4)/9$ is integral. Each group index occurs equally often at heads and tails, so the steps sum to zero modulo nine, and the numerator is congruent to four times this sum. Each triangle is directed cyclically, so its steps also sum to zero modulo nine, giving length types $112,144,224$. Only the removal of a triangle of type $112$ changes $U$, decreasing it by one.
Every decomposition therefore uses exactly $U$ triangles of type $112$. We next use type $144$ to cover the remaining length-one edges and apply Lemma~\ref{lem:mixed} to type $224$.

Let $M_j$ count the initial missing pairs of length $j$ for $j=2,4$. Let $m$ be the number of missing pairs in each layer. Put $\delta=nq-m$ and $J=\delta+M_2+M_4=o(n^2)$. We have
\begin{equation}\label{eq:nine-cost}
 \max_i\big||V_i|-s\big|=O(J/n),\qquad
 U=\tfrac43\delta+\tfrac13 M_2+\tfrac23 M_4+O(J^2/n^2)
\end{equation}
initially. In fact the number of missing pairs between $V_i$ and $V_{i+1}$ differs from both $q|V_i|$ and $q|V_{i+1}|$ by $O(J)$, by summing the deficits from $q$ and the missing pairs of other lengths. Thus consecutive sizes differ by $O(J/n)$, proving the first estimate. For $j=1,2,4$ we have $\sum_i |V_i||V_{i+j}|=9s^2+O(J^2/n^2)$ by cancellation of the linear terms. The respective missing counts are $3m-M_2-M_4$, $M_2$ and $M_4$, giving the stated expansion of $U$. In particular $U\ge J/4$ for large $n$.

The quantity $U$ also determines where to place the exceptional vertices. For $v\in V_i$ partition its out-neighbours into $A,B,C$ at offsets $1,4,-2$ and its in-neighbours into $A',B',C'$ at offsets $-1,-4,2$, respectively. Moving $v$ to $V_{i+3}$ or $V_{i-3}$ changes $U$ by
\[
              |B|-|A'|\qquad\text{or}\qquad |B'|-|A|,
\]
respectively. Indeed, in the first move the two classes contribute $|B|-d/3$ and $d/3-|A'|$, where $d$ is the common degree. At all but $o(n)$ vertices the two sets at distance four have size $s+o(n)$ and those at distance one have size $s-q+o(n)$, so both changes are $q+o(n)$. By Section~\ref{sec:choices}, we may locally minimize $U$ while preserving the nine-cycle hypothesis. Recompute $M_2,M_4,J,U$ for these groups, retaining~\eqref{eq:nine-cost}.

Choose $\eta\to0$ slowly with $1+f=o(\eta n)$ and $J=o(\eta^2n^2)$. Recall that $h_v$ counts nonneighbours in each of the other two classes. Call $v$ bad if $q-h_v$ plus its number of missing pairs of lengths two and four is at least $\eta n$. Summing gives $b\eta n\le3\delta+2M_2+2M_4$ for the number $b=o(\eta n)$ of bad vertices. Good vertices miss $O(\eta n)$ neighbours at distances two and four and have degree $s/4+o(n)$ to each adjacent group.

Cover each edge between bad vertices by an allowed triangle with a good third vertex. At least $n/2-f-O(b)$ choices remain at each step. At each bad $v$ in turn use the notation above for the remaining neighbourhoods. Each of the six sets has size between $s/4-o(n)$ and $s+o(n)$ and $d\ge9s/4-O(b)$. Local optimality gives
\[
 h=\max\{0,|A|-|B'|,|A'|-|B|\}=O(b)
\]
since $v$ has lost only $O(b)$ edges.
Use $h$ pairs from $A$ to $A'$, and match the rest of $A$ to $B'$ and the rest of $A'$ to $B$. Match the unused vertices of $B$ to $C'$, those of $B'$ to $C$, and complete the matching from $C$ to $C'$. Only the first $h$ pairs cost units of $U$. All indicated pairs between the two neighbourhoods have length two or four. The final number of pairs between $C$ and $C'$ is $d-|B|-|B'|-h\ge s/4-o(n)$, so all counts are feasible. Earlier triangles all meet bad vertices, costing $O(b)$ edges per good vertex. Thus the indicated pairs of groups have linear sizes and missing degree $O(\eta n+b)+f$ in the allowed link. Apply Lemma~\ref{lem:table} with $\rho=\sqrt\eta$.

The $O(b^2)$ edges between bad vertices and the $b$ matchings of cost $O(b)$ use $O(b^2)$ units altogether, where $b^2\le9J^2/(\eta^2 n^2)=o(J)$. Hence $U$ remains nonnegative by~\eqref{eq:nine-cost}, also when $J=0$. To form a triangle of type $112$ on good vertices, we have $\Omega(n^3)$ choices for two consecutive length-one edges. Missing closing edges and forbidden extensions exclude only $o(n^3)$ choices. By Section~\ref{sec:choices} remove the remaining $U=o(n^2)$ such triangles with maximum degree $o(n)$. Now $U=0$. Henceforth each $V_i$ consists of its surviving good vertices.

Every vertex has $s/4+o(n)$ neighbours in each group at distance one and $s+o(n)$ at distance four. Colour each edge of length four independently red or blue with equal probability. We count allowed triangles of type $144$ whose two length-four edges have the same colour.
\begin{itemize}
\item[$\bullet$] An edge between $V_i,V_{i+1}$ has $s+o(n)$ allowed centres in $V_{i+5}$. Of these $s/4+o(n)$ give two red edges and as many give two blue edges.
\item[$\bullet$] A red edge between $V_i,V_{i+4}$ has $s/4+o(n)$ allowed candidates in each of $V_{i-1},V_{i+5}$. Requiring the other length-four edge to be red leaves $s/4+o(n)$ in total.
\end{itemize}
By Chernoff bounds these estimates hold simultaneously with high probability, and each blue pair graph has degrees $s/2+o(n)$ and $s/4+o(n)$ common neighbours for any two distinct vertices on one side. Taking a first blue edge and then using the common neighbours gives $\Omega(n^2)$ blue three-edge paths between every opposite pair.

In the graph formed by the length-one edges and the red edges, give each allowed triangle of type $144$ weight $4/s$. The edge sums are $1+o(1)$ and the minimum degree is $\Omega(n)$, so Lemma~\ref{lem:packing} with $m=n$ leaves an uncovered graph of maximum degree $o(n)$. Complete the remaining length-one edges with blue pairs by Section~\ref{sec:choices}. Unused red and used blue edges have maximum degree $o(n)$. Thus the length-four graphs differ from the blue graphs by $o(n)$ in degree and $o(n^2)$ in each path count. Length-two edges are untouched.

For type $224$, order the groups as $V_{2i}$, $i\in\mathbb Z/9\mathbb Z$. In Lemma~\ref{lem:mixed} take $Q=s/2$. Each $E_i$ consists of length-two edges, and each vertex misses $o(n)$ neighbours in the opposite group. Each remaining length-four graph $D_i$ is a single block with the required degrees and paths. Local balance persists, and $U=C_1=0$ gives $\sum_i|E_i|=C_2=2C_4=2\sum_i|D_i|$. Thus the quotas hold automatically and the lemma completes the decomposition.
\end{proof}

For $12\mid n$, take nine groups $V_0,\ldots,V_8$ of size $n/3$ in the original cyclic order. From $K_{n,n,n}$ delete a regular bipartite graph of degree $n/4$ between each pair of consecutive groups. Each vertex has $n/12$ neighbours in each adjacent group, so triangles of type $112$ exist. In every fractional triangle decomposition their total weight is $U=(4C_1+C_2-2C_4)/9=0$.

\section{The binary case}\label{sec:near}

In the binary case, the base graphs in Lemma~\ref{lem:mixed} may split into two blocks. We study the resulting quota conditions and reduce the case of six aligned splits to two configurations, treated in Section~\ref{sec:proof-main}.

\begin{theorem}\label{thm:near}
Let $G$ run through a binary sequence of locally balanced tripartite
graphs with $n$ vertices in each class and minimum partite degree at least
$3n/4$. Let $\mathcal F$ forbid at most $f=o(n)$ triples through any
pair. For all sufficiently large $n$, $G$ has an allowed triangle
decomposition unless $n=4t$ with $t$ odd and $G$ is isomorphic to
$G_{(0\,1)}(t)$.
\end{theorem}

We choose signs in the original graph, count the monochromatic triangles needed and prescribe indegrees for the mixed triangles. The prohibitions exclude at most $f$ extensions of each pair and at most $f$ neighbours of each vertex in a link. In total, at most $n^2f=o(n^3)$ triangles are forbidden.

\subsection{Monochromatic triangles and exceptional vertices}\label{sec:budget}

Let $A_0,A_1,A_2$ be the classes and $q=n/4$, possibly nonintegral. We also write $G$ for the graph of uncovered edges, which remains locally balanced when we remove triangles, and $e=|E(G)|/3$ for the number of edges in each layer. For any assignment of signs, let $D$ consist of the equal-sign edges. A mixed triangle uses one such edge and a monochromatic triangle three, so the required number of monochromatic triangles is
\[
 T=(|D|-e)/2.
\]
All degrees are even, so the cut of size $3e-|D|$ is even and the \emph{budget} $T$ is integral. Removing a mixed triangle preserves $T$, and removing a monochromatic one lowers it by one.

In the original graph, let $x,y,z$ be the deviations of $|A_0^+|,|A_1^+|,|A_2^+|$ from $n/2$, $m$ the number of missing pairs in each layer and $2M_0$ the number of missing opposite-sign pairs. Expanding the same-sign pair counts gives
\begin{equation}\label{eq:near-budget}
 T=\delta+M_0+xy+yz+zx,\qquad \delta=nq-m .
\end{equation}
If $x,y,z=o(n)$, then
\begin{equation}\label{eq:near-budget-lower}
 T\ge(1-o(1))(\delta+M_0).
\end{equation}
To see this, let $w=\max\{x,y,z\}-\min\{x,y,z\}$. In the two extreme classes the smaller plus and smaller minus sets have total size $n-w$, so at most $q(n-w)$ same-sign pairs are missing between these classes. Thus $qw\le\delta+2M_0$ and $w^2=o(\delta+M_0)$. Now~\eqref{eq:near-budget-lower} follows from $3(xy+yz+zx)=(x+y+z)^2-\tfrac12((x-y)^2+(y-z)^2+(z-x)^2)\ge-w^2$. In particular $T=0$ forces $\delta=M_0=w=0$ and then $x=y=z=0$.

In the original graph, let $h_v$ count the nonneighbours of $v$ in each of the other two classes and $m_v$ its opposite-sign nonneighbours in both classes together. Put $d_v=q-h_v$, so $\sum_v d_v=3\delta$ and $\sum_v m_v=4M_0$. Reversing the sign of $v$ replaces $m_v$ by $2h_v-m_v$, changing $M_0$ by $h_v-m_v$. At all but $o(n)$ vertices we have $d_v+m_v=o(n)$, so this change is $q-o(n)$. By Section~\ref{sec:choices} we may locally minimize $M_0$ to obtain $m_v\le h_v$ everywhere. In the next lemma only part \textup{(ii)} needs this inequality.

We must keep the budget nonnegative when covering exceptional vertices, even for sublinear $T$.
\begin{lemma}\label{lem:binary-cover}
Under the hypotheses of Theorem~\ref{thm:near}, fix a sign assignment with $|A_i^\pm|=n/2+o(n)$ for each $i$ and $M_0=o(n^2)$. Let $B$ be any set of $o(n)$ vertices. Call the vertices in $B$ bad and the others good.
\begin{enumerate}[leftmargin=2.5em]
\item[(i)] We can cover all edges inside $B$ by allowed triangles with good third vertices, using $o(M_0)$ monochromatic triangles.
\item[(ii)] Suppose also that $m_v\le h_v$ everywhere and $m_v=o(n)$ uniformly at good vertices. The packing in \textup{(i)} extends to an allowed packing covering all edges at $B$, with every triangle meeting $B$ and $o(\delta+M_0)$ monochromatic triangles in total.
\end{enumerate}
\end{lemma}
\begin{proof}
For \textup{(i)} always choose a mixed triangle if possible. Each edge has at least $n/2-o(n)$ available extensions, since earlier choices cost $O(|B|)$ edges at each bad vertex. If forced to take a monochromatic triangle, the endpoints together miss $2q-o(n)$ vertices of the opposite sign in the third class, hence each misses at least $q-o(n)$. By $\sum_v m_v=4M_0$ there are only $O(M_0/n)$ such vertices and thus $O((M_0/n)^2)=o(M_0)$ such edges.

For \textup{(ii)} take the bad vertices $v$ in turn. The two remaining neighbourhoods of $v$ have equal size $d\ge3q-O(|B|)$, and split into $Y_0,Z_0$ of the same sign as $v$ and $Y_1,Z_1$ of the other sign, all of size at least $q-o(n)$. Put
\begin{equation}\label{eq:binary-imbalance}
 \ell=d-|Y_0|-|Z_0|=h_v-m_v+o(n),
\end{equation}
where the error is bounded by the sum of the two errors in the sign class sizes plus $O(|B|)$.
Each vertex of the remaining allowed link misses at most $q+O(|B|)+f<d/2$ neighbours, since a good vertex loses only $O(|B|)$ edges to good vertices. Take a perfect matching $M$ by Hall's theorem. As $e_M(Y_1,Z_1)-e_M(Y_0,Z_0)=\ell$, retain $|\ell|$ edges of the more frequent type (none if tied) as the \emph{initial matching}. The remaining counts of types $00$ and $11$ agree, so $(Y_0,Z_1)$ and $(Y_1,Z_0)$ are now balanced. Each pair retains the smaller of its original side sizes, at least $q-o(n)$, with missing degree $o(n)$ by goodness. The same criterion gives the two \emph{final matchings}.

Only retained edges of type $00$ give monochromatic triangles. By~\eqref{eq:binary-imbalance} the cost $(-\ell)_+$ is $o(n)$ per vertex, and a positive cost requires $d_v+m_v\ge q-o(n)$, possible at only $O((\delta+M_0)/n)$ vertices.
\end{proof}

\subsection{Indegree quotas for mixed triangles}\label{sec:binary-quotas}

For a decomposition into mixed triangles, we seek quotas satisfying Lemma~\ref{lem:mixed}. Index the six sign classes cyclically by
\[
 (V_0,V_1,V_2,V_3,V_4,V_5)=(A_0^+,A_1^-,A_2^+,A_0^-,A_1^+,A_2^-).
\]
Use $E_i$ between $V_i,V_{i+1}$ and $D_i$ between $V_{i-1},V_{i+1}$ as in Lemma~\ref{lem:mixed}, with indices modulo six. Each mixed triangle has a unique base in some $D_i$ and its centre in $V_i$. Thus $T=0$ is exactly $\sum_i|E_i|=2\sum_i|D_i|$.

Work in the graph left after deleting $o(n)$ vertices and removing triangles. Assume $T=0$, local balance and the size, degree, path and prohibition hypotheses of Lemma~\ref{lem:mixed} with $Q=q$. We seek quotas satisfying~\eqref{eq:near-rect}.

Call $D_i$ \emph{split} if it has two blocks, indexed by $+,-$. Distribute $|D_i^+|$ as evenly as possible among the $r_{v,+}$ for $v\in V_i$, and set $r_{v,-}=r_v-r_{v,+}$. Both are $q/2+o(n)$ since $|D_i^+|=q^2+o(n^2)$. For a single block set $r_{v,1}=r_v$. The totals hold since $\sum_{v\in V_i}r_v=|D_i|$ by~\eqref{eq:near-r}.

For each rectangle in~\eqref{eq:near-rect}, define the error as the number of edges minus the total demand. For fixed $i$, the matrix of these errors has zero margins. Indeed, on $L=L_{i+1}^{k'}$ the total demand is $\sum_{v\in L}r_v+|D_{i+1}^{k'}|=\sum_{v\in L}d_{E_i}(v)$, and similarly on the other side. Hence $E_i$ can have an error only if both $D_i$ and $D_{i+1}$ split. In that case the matrix has the form $\lambda\bigl(\begin{smallmatrix}1&-1\\-1&1\end{smallmatrix}\bigr)$ with $\lambda=o(n^2)$, since each end demands half the rectangle up to $o(n^2)$.

To correct $E_i$, transfer $|\lambda|$ units of quota for $D_{i+1}^+$ between the two halves $R_i^+,R_i^-$ of $V_{i+1}$ (towards $R_i^+$ for $\lambda>0$), with opposite transfers for $D_{i+1}^-$. This preserves the vertex and block totals. Spreading the changes evenly costs $O(1+|\lambda|/n)=o(n)$ per vertex. Only the error on $E_{i+1}$ can also change, by at most $|\lambda|$. If $D_{i+2}$ is a single block the zero margins force this error to vanish. Hence we can correct each run of splits in order unless all six pairs split.

Suppose all six $D_i$ split. The partitions of $V_i$ coming from $D_{i-1}$ and $D_{i+1}$ are $(R_{i-1}^h)_h$ and $(L_{i+1}^h)_h$. If for some $i$ they disagree on $\Omega(n)$ vertices even up to complementation, all four intersections have linear size since every half has size $q+o(n)$. First correct $E_{i+1},\ldots,E_{i+4}$ in order by transfers at $V_{i+2},\ldots,V_{i+5}$. At $V_i$ a transfer between $R_{i-1}^+$ and $R_{i-1}^-$ within $L_{i+1}^+$ corrects $E_{i-1}$ without affecting $E_i$. Interchange the partitions to correct $E_i$. Since each intersection has linear size, we can distribute the changes so that each vertex is used $o(n)$ times.

Assume now that the partitions agree exactly up to complementation at every group. We handle approximate agreement in Section~\ref{sec:binary-finish}. Give the two halves of each $V_i$ spins $\sigma(v)=\pm1$, writing $V_i^a$ for the vertices of spin $a$. Index the blocks of $D_i$ so that for some $\tau_i=\pm1$ their sides are
\[
 L_i^h=V_{i-1}^{\tau_i h},\qquad R_i^h=V_{i+1}^h
 \quad(h=\pm1).
\]
Write
\[
 F_i=\sum_{uv\in E_i}\sigma(u)\sigma(v),\qquad
 e_i^{++}=e_{E_i}(V_i^+,V_{i+1}^+),\qquad p_i=\sum_{v\in V_i^+}r_v .
\]

For aligned splits the six equations leave one constraint, an equality or a parity condition.
\begin{lemma}\label{lem:spin-cycle}
Under these hypotheses the following conditions suffice for
a decomposition into allowed mixed triangles.
\begingroup\renewcommand{\labelenumi}{(\roman{enumi})}\begin{enumerate}
\item If all $\tau_i=-1$, require $\sum_i F_i=0$.
\item If all $\tau_i=+1$, require $S:=\sum_i(-1)^i F_i=0$.
Here $S$ is always divisible by four.
\item If only $\tau_j$ is negative, require
\begin{equation}\label{eq:aligned-parity}
              \sum_i e_i^{++}-p_j\equiv0\pmod2 .
\end{equation}
\end{enumerate}\endgroup
\end{lemma}
\begin{proof}
Let $\lambda_i$ be the error on $V_i^+\times V_{i+1}^+$.
Moving $x_i$ units of $+$ quota from $V_i^-$ to $V_i^+$, with
opposite moves for $-$, cancels the errors exactly when
\begin{equation}\label{eq:aligned-cycle}
             x_i+\tau_{i+1}x_{i+1}=\lambda_i .
\end{equation}
Indeed the second end contributes its $+$ quota if $\tau_{i+1}=+1$
and its $-$ quota otherwise. We need integer $x_i=o(n^2)$, of
either sign, to apply Lemma~\ref{lem:mixed}.

The spin-weighted sum of the four errors at $E_i$ is $4\lambda_i$,
since the margins vanish. Hence
\begin{equation}\label{eq:aligned-corr}
 4\lambda_i=F_i-C_i-\tau_{i+1} C_{i+1},
 \qquad C_i=\sum_{v\in V_i}\sigma(v)(r_{v,+}-r_{v,-}).
\end{equation}
Summing~\eqref{eq:aligned-corr} in (i) gives $4\sum_i\lambda_i=\sum_iF_i$, and alternating signs in (ii) gives $4\sum_i(-1)^i\lambda_i=S$. When the corresponding sum vanishes, set $x_0=0$ and solve the first five equations of~\eqref{eq:aligned-cycle} in order. The last equation follows since the corresponding sum is zero.

In (iii) the product of the six factors $-\tau_{i+1}$ is $-1$, so substitution around the cycle expresses $2x_0$ as a signed sum of the six errors. Modulo two this is $\sum_i e_i^{++}-p_j$, since the $+$ quotas of positive-spin vertices occur twice except at $V_j$, where both quotas occur once. Thus~\eqref{eq:aligned-parity} gives integer solutions. In all cases the solutions obtained are $o(n^2)$ since each $\lambda_i=o(n^2)$.
\end{proof}

\subsection{Reduction to two configurations}\label{sec:binary-finish}
Return to the original graph. If all six pairs split and align up to $o(n^2)$ edge changes and $o(n)$ vertex changes, we distinguish two cases. The first uses four labels.

\begin{lemma}\label{lem:four}
Let $G$ be locally balanced with $n$ vertices in each class, minimum partite degree at least $3n/4$
and at most $f=o(n)$ forbidden extensions of each pair. Suppose that
$m=n^2/4-o(n^2)$ and each original class has four labels of size
$q+o(n)$ each, with only $o(n^2)$ missing pairs joining different
labels. For all sufficiently large $n$, $G$ has an allowed triangle
decomposition.
\end{lemma}

For the second configuration use the six groups and spins of Section~\ref{sec:binary-quotas}, now allowing errors in the blocks. Given $\tau_i=\pm1$, a pair between $V_{i-1}$ and $V_{i+1}$ is \emph{permitted} if its spin product is $\tau_i$. The two rectangles of spin product $-\tau_i$ are \emph{wrong rectangles}, and their edges are \emph{wrong edges}. A sign is \emph{consistent} if the three $\tau_i$ for pairs within it have product $+1$.

Reversing the spins in $V_i$ negates $\tau_{i-1},\tau_{i+1}$ without changing the permitted pairs. Thus we may negate any two products within a sign. If both signs are consistent, make all products positive. If exactly one sign is consistent, make all but one of the products positive. We then use Lemma~\ref{lem:spin-cycle}(ii) or (iii), respectively.
\goodbreak
\begin{lemma}\label{lem:aligned}
Let $G$ be the original locally balanced tripartite graph with
classes of size $n$ and minimum partite degree at least $3n/4$.
Suppose that the six sign classes admit spins with
$|V_i^a|=q+o(n)$, where $q=n/4$, and that the total number of
missing pairs in the $E_i$, missing permitted pairs in the $D_i$,
and wrong edges is $o(n^2)$.  Suppose at least one sign is consistent.
If at most $f=o(n)$ extensions at each pair are forbidden, then for
all sufficiently large $n$, $G$ has an allowed triangle decomposition
unless $n=4t$ with $t$ odd and $G$ is isomorphic to $G_{(0\,1)}(t)$.
\end{lemma}

We prove these lemmas in Sections~\ref{sec:four} and~\ref{sec:aligned}, respectively.

\begin{proof}[Proof of Theorem~\ref{thm:near} assuming Lemmas~\ref{lem:four} and~\ref{lem:aligned}]
Consider a sequence of counterexamples outside the exception. Adjust the signs as in Section~\ref{sec:budget}.

Temporarily omit $o(n)$ vertices so that $d_v+m_v=o(n)$ uniformly. Each $E_i$ misses $o(n)$ neighbours per vertex and the degrees in each $D_i$ are $q+o(n)$. In each of the six $D_i$ choose a sparsest rectangle with $\lfloor q\rfloor$ vertices on each side. Pass to a subsequence on which the six edge counts divided by $n^2$ and the two same-sign triangle counts divided by $n^3$ all converge.

Call $D_i$ split here if the density of its chosen rectangle tends to zero. The degrees then force the two cross rectangles to be almost full and the fourth almost empty, giving two blocks up to $o(n^2)$ changes. Otherwise any opposite pair has $\Omega(n^2)$ edges between its neighbourhoods, since resizing each to $\lfloor q\rfloor$ costs $o(n^2)$ edges. All but $O(n)$ of these edges give three-edge paths.

For every $V_i$ at which both $D_{i-1}$ and $D_{i+1}$ split, pass to a common subsequence on which all four intersection sizes divided by $n$ converge. Since each half has size $q+o(n)$, the two partitions agree up to complementation and $o(n)$ vertices or all four intersections have linear size.

If a sign spans $o(n^3)$ triangles, each of its groups has a vertex in $o(n^2)$ such triangles. Its two neighbourhoods give a rectangle with $o(n^2)$ edges even after resizing both sides to $\lfloor q\rfloor$. Thus all three pairs split. If the partitions failed to align in one group, all four intersections there would have linear size. Take an almost full block between the other groups. One intersection is joined to both sides up to $o(n^2)$ errors, giving $\Omega(n^3)$ triangles, a contradiction.

Restore the omitted vertices to their original sign classes. If all six pairs split and align, choose one partition of each group to define the spins and assign arbitrary spins to the restored vertices. Restoration and alignment affect only $o(n)$ vertices. Thus each $D_i$ differs by $o(n^2)$ pairs from the set of pairs in $V_{i-1}\times V_{i+1}$ of spin product $\tau_i$ for some $\tau_i=\pm1$.

A consistent sign admits compatible spins on all three groups and hence spans $\Omega(n^3)$ triangles. In an inconsistent sign every triangle uses a wrong edge, giving only $o(n^3)$ triangles. If either sign is consistent, apply Lemma~\ref{lem:aligned}. Otherwise make all products negative. Sign and spin give four labels with only $o(n^2)$ missing pairs between different labels, so Lemma~\ref{lem:four} applies.

In all remaining cases some sign spans $\Omega(n^3)$ triangles, since otherwise all six pairs would split and align.
Let $B$ consist of all restored vertices and
$o(n)$ further vertices chosen so that each retained vertex has only $o(n)$ errors
in each incident split pair. This is possible by averaging. Applied to the original graph, Lemma~\ref{lem:binary-cover}\textup{(ii)} gives a packing covering all edges at $B$ and leaving a nonnegative budget $T=o(n^2)$ by~\eqref{eq:near-budget-lower}. Reserve every remaining off-block edge of each split $D_i$. By Section~\ref{sec:choices} we can exhaust $T$ in the chosen sign and then cover each reserved edge with a centre in $V_i$. Indeed, even after excluding the $o(n^2)$ reserved edges, $\Omega(n^3)$ allowed monochromatic triangles remain in this sign. The off-block degrees are $o(n)$, and every base has $|V_i|-o(n)$ allowed centres.
We now have $T=0$. On the retained vertices all losses have maximum
degree $o(n)$, so the length-three path condition persists on each
unsplit pair and holds in each almost complete block. The quota
argument of Section~\ref{sec:binary-quotas} applies, since we have
excluded a full cycle of aligned splits. Lemma~\ref{lem:mixed}
gives the desired decomposition, a contradiction.
\end{proof}

\section{The Proof of Theorem~\ref{thm:main}}\label{sec:proof-main}

We first prove Lemmas~\ref{lem:four} and~\ref{lem:aligned}, completing the proof of Theorem~\ref{thm:near}. We then prove Theorem~\ref{thm:main} and Corollary~\ref{cor:threshold}.

\subsection{The four-label case}\label{sec:four}

\begin{proof}[Proof of Lemma~\ref{lem:four}]
The three partitions of the four labels into pairs give three binary splits. We exhaust all three budgets to remove the equal-label edges, then use two splits to verify Lemma~\ref{lem:spin-cycle}(i).

Among the $2h_v$ nonneighbours of $v$, let $P_a(v)$ count those with label $a$. Locally maximize the number of equal-label missing pairs, so the label at $v$ maximizes $P_a(v)$. This changes $o(n)$ labels by Section~\ref{sec:choices}, since all but $o(n)$ vertices have $2q+o(n)$ nonneighbours of their own label. Let $2M_*=o(n^2)$ count missing pairs with different labels.

Index the splits globally by $1,2,3$. At each vertex $v$, denote its label by $0$ and the label paired with it in split $i$ by $i$. In this local notation put $P_a=P_a(v)$, so $P_0\ge h_v/2$. Recall that $d_v=q-h_v$ and put
\[
 s_i(v)=h_v-\frac{P_0+P_i}{2}.
\]
Thus $2s_i(v)$ counts opposite-sign nonneighbours in split $i$. In split $i$ let $2M_i$ count the original missing opposite-sign pairs and $T_i$ denote the current budget. Since any two distinct labels are separated twice, $\sum_i M_i=2M_*$. Initially $T_i\ge(1-o(1))(\delta+M_i)$ by~\eqref{eq:near-budget-lower}. At every stage,
\begin{equation}\label{eq:near-equal}
 \sum_{i=1}^3 T_i
 =|\{xy\in E(G):x,y\text{ have the same label}\}|.
\end{equation}
Indeed, the endpoints of an edge with distinct labels lie on the same side in exactly
one split, while those of an equal-label edge do so in all three.

Take $\eta\to0$ slowly with $1+f=o(\eta n)$, all class-label size errors $o(\eta n)$ and $\delta+M_*=o(\eta^2n^2)$. Call $v$ bad if $d_v+2h_v-P_0\ge\eta n$. There are $b=o(\eta n)$ bad vertices with $b^2=o(\delta+M_*)$, since $b\eta n\le3\delta+4M_*$. Each good vertex has only $O(\eta n)$ nonneighbours of other labels and $O(\eta n)$ neighbours of its own label in each of the other two classes.

Order the splits so $M_1\le M_2\le M_3$, renumbering the local labels accordingly. Since $M_3\le M_*$ and $\sum_i M_i=2M_*$, we have $M_2\ge M_*/2$. Cover edges between bad vertices by Lemma~\ref{lem:binary-cover}\textup{(i)} for split $1$. This costs $o(M_1)$ there and at most $b^2=o(\delta+M_i)$ in each other split.

All remaining neighbours of a bad vertex $v$ are good. For each local label $a$ let $Y_a,Z_a$ be its multiplicities in the two neighbourhoods of $v$, each of size $d$. Then $n_a=Y_a+Z_a$ satisfies
\begin{equation}\label{eq:near-D}
 n_a=2q-P_a+o(\eta n),\qquad d=4q-h_v+o(\eta n).
\end{equation}
We match only vertices with distinct labels. The cost in split $i$ is then the number $w_i$ of pairs with labels $0,i$, with $\sum_i w_i=n_0$. We bound the $w_i$ from below to guarantee a matching.

Let $2s'_i(v)$ count the good vertices of opposite sign in split $i$ originally nonadjacent to $v$. Set
\[
       l_i(v)=\left\lfloor(3s'_i(v)+d_v)/4\right\rfloor .
\]
Each missing opposite-sign pair between bad and good vertices contributes $1/2$ to $\sum_{v\ {\rm bad}}s'_i(v)$, so this sum is at most $M_i$. Since $\sum_v d_v=3\delta$ and the earlier cost was $o(M_i+\delta)$, we have $\sum_{v\ {\rm bad}}l_i(v)\le3(M_i+\delta)/4\le T_i$.

At each bad vertex $\sum_i s_i(v)=2h_v-P_0$, so $\sum_i l_i\le3(2h_v-P_0+d_v)/4\le n_0$ since $n_0=2h_v-P_0+2d_v+o(\eta n)$ by~\eqref{eq:near-D} and $2h_v-P_0+d_v\ge\eta n$. By~\eqref{eq:near-equal} the total budget covers $\sum_{v\ {\rm bad}}n_0(v)$ since no remaining edge joins two bad vertices. First reserve $l_i(v)$ units of budget $i$ for each bad vertex $v$. Then distribute the remaining demand at each vertex among splits with unused budget.

We check that every such allocation permits a matching. Fix $v$ and write $s_i=s_i(v)$ and $\{i,j,k\}=\{1,2,3\}$. Since $s'_i=s_i+O(b)$ and $P_0\ge h_v/2$, we have $s_i\le3h_v/4$, $s_j+s_k\ge h_v-P_0/2$ and
\[
\begin{aligned}
 l_i-(2s_i-h_v)&\ge h_v-5s_i/4+d_v/4-o(n)\ge q/16-o(n),\\
 l_j+l_k-(h_v-P_0)&\ge 5P_0/8-h_v/4+d_v/2-o(n)\ge q/16-o(n).
\end{aligned}
\]
Since $n_0+n_i-d=2s_i-h_v+o(\eta n)$ by~\eqref{eq:near-D}, the bounds $l_i\le w_i\le n_0-l_j-l_k$ give
\begin{equation}\label{eq:near-interval}
                 n_0+n_i-d+q/20\le w_i\le 2q-h_v-q/20.
\end{equation}

Form a multigraph on the labels with multiplicities $t_{0i}=w_i$ and $t_{jk}=d-n_0-n_i+w_i$ for complementary pairs $0i,jk$. Here $w_i\ge l_i\ge0$ and $t_{jk}\ge q/20$ by~\eqref{eq:near-interval}. The degree at label $a$ is $n_a$, since $\sum_i w_i=n_0$ and $\sum_a n_a=2d$. Orienting with outdegrees $Y_a$ gives the matching table, with an arc $a\to c$ counting one pair from label $a$ on the first side to label $c$ on the second.

Put $\rho=\sqrt\eta$. A label group of size below $\rho n$ accounts for $q-o(n)$ missing neighbours on its side. Since $h_v\le q$, all other groups on that side have size $q+o(n)$. If $Y_a,Z_c<\rho n$ for distinct $a,c$, force all $ac$ edges to have tail $c$ to avoid matching two small groups.

Make $Y_u$ copies of each label $u$ and match each edge to a copy of a possible tail. By Hall's theorem, it suffices to check that each set of labels has enough copies for all edges whose possible tails lie in that set. Before forcing $ac$, the slack is $Y_u$ on $\{u\}$ and $Z_u$ on its complement. On the complementary pairs $\{0,i\}$ and $\{j,k\}$ the slacks are $Y_0+Y_i-w_i$ and $Z_0+Z_i-w_i$, respectively. Both are at least $q/20-o(n)$ by~\eqref{eq:near-interval} since each side has at most $h_v$ original nonneighbours.

If we force the $ac$ edges to have tail $c$, only sets containing $c$ and excluding $a$ lose slack. The pair bounds give $t_{ac}\le\min(Y_a+Y_c,Z_a+Z_c)-q/20+o(n)\le\min(Y_c,Z_a)$, settling $\{c\}$ and the complement of $\{a\}$. For $\{c,u\}$ with $u\notin\{a,c\}$ we have $t_{ac}+t_{cu}\le n_c=Y_c+Z_c\le Y_c+Y_u$ since $Z_c<\rho n$ and $Y_u=q+o(n)$.

Realize these tables in turn by Lemma~\ref{lem:table}. Across distinct labels the missing degree in each allowed link stays $O(\eta n+b)+f=o(\rho n)$ since every triangle used meets a bad vertex. This covers the bad vertices within the budgets. Discard them.

By~\eqref{eq:near-equal}, assign the remaining equal-label edges to splits according to their budgets. Complete each edge to a triangle using the label paired with that of its endpoints in the assigned split. This uses one unit of the budget for that split alone. Equal-label degrees are $o(n)$ and each edge has $q-o(n)$ allowed choices, so Section~\ref{sec:choices} applies. This exhausts all budgets.

Use the first split for signs and the second for spins. They distinguish all four labels, so each $D_i$ has two blocks of opposite spins and $\tau_i=-1$. The blocks and the $E_i$ are complete up to $o(n)$ missing neighbours per vertex. Since $T_1=T_2=0$, the $E_i$ contain $2e$ edges, including all $e$ equal-spin edges. Thus the $E_i$ have equally many edges of each spin product, so $\sum_i F_i=0$ and Lemma~\ref{lem:spin-cycle}(i) applies.
\end{proof}

\subsection{One or two consistent signs}\label{sec:aligned}

\begin{proof}[Proof of Lemma~\ref{lem:aligned}]
Normalize as in Section~\ref{sec:binary-finish}, choosing the negative product in the inconsistent sign, if any. After exhausting $T$ and covering the wrong edges, we need~\eqref{eq:aligned-parity} if exactly one sign is consistent and $S=0$ if both are consistent.

Together the twelve wrong rectangles contain $12q^2+o(n^2)$ missing pairs, so $m=nq-o(n^2)$ and the sequence is binary. Adjust signs as in Section~\ref{sec:budget}, assigning arbitrary spins to the $o(n)$ vertices that move. Keeping the signs fixed, locally minimize the number of missing permitted pairs. Section~\ref{sec:choices} applies since all but $o(n)$ vertices are incident with $o(n)$ such missing pairs and flipping their spin would raise this to $2q+o(n)$. Writing $a_v$ for the resulting count at $v$, we have
\begin{equation}\label{eq:aligned-opt}
 m_v\le h_v,\qquad
 a_v=\min_{\text{two spin choices at }v}
       \{\text{number of missing permitted pairs at }v\}.
\end{equation}

Choose $\eta\to0$ sufficiently slowly that $\eta n\to\infty$, $f=o(\eta n)$,
the twelve size errors are $o(\eta n)$ and the three error counts in Lemma~\ref{lem:aligned},
$\delta$ and $M_0$ are $o(\eta^2 n^2)$. Take
$B=\{v:d_v+m_v+a_v\ge\eta n\}$. Then $b=|B|=o(\eta n)$.
Good vertices have $O(\eta n)$ missing neighbours in the required
rectangles and $O(\eta n)$ wrong edges. Indeed, each has $2h_v-m_v-a_v=2q-O(\eta n)$
nonneighbours in wrong rectangles.

Cover the edges inside $B$ by Lemma~\ref{lem:binary-cover}(i). For each bad vertex $v$ use the sets $Y_0,Z_0,Y_1,Z_1$ from the proof of part (ii). The error in~\eqref{eq:binary-imbalance} is $o(\eta n)$. We refine the matchings there by requiring every initial edge to be permitted. Write $\alpha,\beta,\gamma,\zeta$ for the original missing counts in the sign classes corresponding to $Y_0,Z_0,Y_1,Z_1$, respectively. Thus
\[
 \alpha+\gamma=\beta+\zeta=h_v,\qquad \gamma+\zeta=m_v .
\]
The four sizes are $2q$ minus the corresponding counts up to $o(\eta n)$. At $v$ exclude the pairs $yz$ with $vyz\in\mathcal F$. Between good vertices the missing degree in each permitted same-sign rectangle and each opposite-sign rectangle stays at most $O(\eta n+b)+f=O(\eta n)$.

Relabel spins locally on entire sign classes, including nonneighbours. For $Y_0,Z_0$ multiply by the respective permitted products with the class of $v$. For $Y_1$ multiply by the permitted product with $Z_1$. A pair from $v$ to either of the first two classes or between the last two is now permitted exactly when its local spins agree.

The \emph{correlation} of a matching is the sum of local spin products on its edges. Let $C_v$ be the correlation of the final matching on $Y_0,Z_1$ minus that on $Z_0,Y_1$. We vary $C_v$ to adjust $S$ or satisfy the parity condition.

\begin{claim}\label{cl:matching}
Using only permitted initial edges, we can prescribe $C_v$
independently at all bad vertices from arithmetic progressions
of step four extending in each direction at least
\begin{equation}\label{eq:aligned-cap}
                    3d_v+\eta n/2 .
\end{equation}
\end{claim}

\begin{proof}[Proof of the claim]
First ignore missing edges. Consider two sides of size $s$ with spin sums $A,W$ and with $a,w$ vertices of positive spin, respectively. A matching with $x$ positive--positive pairs has correlation $s-2a-2w+4x$. As $x$ ranges from $(a+w-s)_+$ to $\min(a,w)$, the correlation ranges in steps of four between
\begin{equation}\label{eq:aligned-match}
             -s+|A+W|,\qquad s-|A-W|.
\end{equation}
Put $L=\sqrt\eta\,n$. For each final matching, retain the full progression~\eqref{eq:aligned-match} if one side has at least $L$ vertices of each spin. Otherwise the smaller spin group on each side has size less than $L$. Prescribe no pairs between these two groups. This fixes the other three counts, all nonnegative since $s\ge q-o(n)>2L$. We lose at most $4L$ at either end, since the minority pair count varies by at most $L$ and each unit changes correlation by four. Every positive entry involves a group of size at least $L$.

If $\ell<3L$, then $|\ell|=o(n)$ and $m_v=h_v+o(n)$ by~\eqref{eq:binary-imbalance}. The missing counts on the two sides of the initial matching sum to $m_v$ for $\ell\ge0$ and $2h_v-m_v$ otherwise, at most $q+o(n)$ in either case. Thus one side has at least $q/2-o(n)$ vertices of each spin. Use a largest spin group on the other side and its permitted partner for all $|\ell|$ pairs. For $\ell<0$ the permitted product on $Y_0,Z_0$ in local spins is the product of the three $\tau$'s in that sign, which may be negative.

The two final matchings have total size $4q-h_v-o(n)$, with the sum of the four absolute spin sums at most $2h_v+o(n)$. Indeed the spins initially differ in size by $o(n)$ and we lose $2h_v$ nonneighbours and $o(n)$ other vertices. Taking differences in~\eqref{eq:aligned-match}, even after the possible losses of $8L$, gives a progression reaching at least $4q-3h_v-o(n)=3d_v+q-o(n)$ in both directions.

If $\ell\ge3L$, choose any $z\equiv\ell\pmod2$ with $|z|\le\eta n$. In $Y_1,Z_1$ use $(\ell+z)/2$ positive--positive and $(\ell-z)/2$ negative--negative initial pairs in local spins. Each spin group in $Y_1,Z_1$ starts with at least $q-\max(\gamma,\zeta)-o(\eta n)\ge\ell-o(\eta n)$ vertices and retains at least $\ell/3\ge L$. Thus both final matchings have their full progressions.
Let $A,A',W,W'$ be the local spin sums on $Y_0,Z_0,Y_1,Z_1$ before the initial matching. Afterwards the last two become $W-z,W'-z$. Put $s_{\rm tot}=|Y_0|+|Z_0|=4q-2h_v+m_v+o(\eta n)$. For $\varepsilon=\pm1$ the maximum of $\varepsilon C_v$ at fixed $z$ is, by~\eqref{eq:aligned-match},
\[
 s_{\rm tot}-|A-\varepsilon(W'-z)|-|A'+\varepsilon(W-z)|.
\]
Increasing $z$ by two reduces the positive counts on $Y_1,Z_1$ by one each. Both correlations change by two modulo four, so the residue of $C_v$ modulo four is unchanged. Each endpoint moves by at most four, so successive progressions overlap or are adjacent in this residue class.

To bound both endpoints, use $|W|+|W'|\le m_v+o(\eta n)$ and
\[
 |A+\varepsilon z|+|A'-\varepsilon z|=\max\{|A+A'|,|A-A'+2\varepsilon z|\}.
\]
Put $H=2h_v-m_v=\alpha+\beta$. Of these $H$ missing same-sign neighbours, $a_v$ have the local spin of $v$ and the others have the opposite spin. The original spin classes differ in size by $o(\eta n)$, so~\eqref{eq:aligned-opt} gives $|A+A'|=H-2a_v+o(\eta n)$.

Since $|A-A'|\le H+o(\eta n)$, choose $z$ nearest to $-\varepsilon(A-A')/2$ within its range and parity class. Thus $|A-A'+2\varepsilon z|$ is at most $(H-2\eta n)_++o(\eta n)$ and the maximum at most $H-2\min(a_v,\eta n)+o(\eta n)$. Subtracting this and the bound on $|W|+|W'|$ from $s_{\rm tot}$ gives at least
\[
 4d_v+m_v+2\min(a_v,\eta n)-o(\eta n)\ge3d_v+\eta n-o(\eta n)
\]
as $d_v+m_v+a_v\ge\eta n$. This proves~\eqref{eq:aligned-cap}.

After covering edges between bad vertices, matchings at one bad vertex cannot change the margins at another. Once the $C_v$ are chosen, combine the initial and final counts at each $v$ into a table for the four sign--spin groups on each side. Each positive entry has a side of size at least $L$. Apply Lemma~\ref{lem:table} at each bad vertex in turn with $\rho=L/n$ since the missing degrees stay $O(\eta n+b)+f=o(L)$. No matching edge between good vertices is wrong.
\end{proof}

Once the edges inside $B$ are covered, the remaining budget is independent of the $C_v$. Each bad vertex costs exactly $(-\ell)_+$ units, with $\ell$ fixed by its neighbourhoods.

Let $K$ count the original wrong edges between good vertices. All survive. After discarding the isolated bad vertices, each wrong edge of $D_i$ has $q-o(n)$ allowed centres of either spin in $V_i$. By the cost estimate in the proof of Lemma~\ref{lem:binary-cover}\textup{(ii)}, covering all edges at $B$ costs $o(\delta+M_0)$ units in total. Thus by~\eqref{eq:near-budget-lower} the remaining budget $T=o(n^2)$ is nonnegative and stays positive if initially positive. In our normalization a consistent sign spans $\Omega(n^3)$ allowed monochromatic triangles of either common spin. Since wrong degrees are $O(\eta n)$, Section~\ref{sec:choices} lets us cover the wrong edges by mixed triangles and exhaust $T$ with these monochromatic triangles, prescribing spins independently with degree loss $o(n)$. We choose the counts and spins below.

\emph{Case 1. One consistent sign.}
Let $\tau_j$ be the unique negative product, so $V_j$ has the consistent sign. We use the formulas for $r_v$ and $p_j$ even before all wrong edges are removed. Removing a monochromatic triangle of this sign preserves the $E_i$ and lowers the $D_{j+1}$-degree at its vertex in $V_j$ by one, increasing $p_j$ exactly for common spin $+$.

Removing a mixed triangle centred in $V_i$ decreases $r_v$ by one only at its centre. The parity of $\sum_i e_i^{++}$ changes exactly for a positive-spin centre and opposite base spins. On a wrong base the spins are opposite precisely for $i\ne j$, whereas $p_j$ changes for a positive-spin centre with $i=j$. Thus either construction switches~\eqref{eq:aligned-parity} precisely for spin $+$. If initially $T>0$ or $K>0$, choose the spin of the last such triangle to enforce~\eqref{eq:aligned-parity} and apply Lemma~\ref{lem:spin-cycle}(iii).

If initially $T=K=0$ and $b>0$, leave one bad vertex $v$ for last.
Before choosing the matchings, normalize the spins so that $V_j$ lies in the original class of $v$.
This renaming preserves the permitted pairs, bad vertices and
optimality in~\eqref{eq:aligned-opt}, and both permitted products
incident with the sign class of $v$ are positive. Here $h_v=q$,
$m_v=0$, so $\ell>0$. Varying the matchings at $v$ does not affect
the final $p_j$, since the only good--good edges they remove lie
between the other two classes.

In local spins let $x,x'$ count the positive--positive pairs in the two final matchings. Then $C_v-4(x-x')$ is constant since the two remaining positive counts on $Y_1,Z_1$ change in unison. Undoing the local spin changes at $v$ can reverse only $Y_1$, replacing $x'$ by $a'-x'$ for the fixed positive count $a'$ on $Z_0$. All edges at bad vertices are removed in any case. Thus the number of positive--positive edges removed from the $E_i$ is $x-x'$ plus a constant modulo two. Consecutive terms in Claim~\ref{cl:matching} switch~\eqref{eq:aligned-parity}.

It remains to consider $T=K=b=0$. Each spin group has size at most $q$, since every vertex opposite it in a wrong rectangle misses the entire group. As the four sizes in each class sum to $4q$, they all equal $q$. This accounts for all missing pairs. Label the groups so that missing pairs in the first two layers have equal labels. Around each sign triangle the missing spin products multiply to the negative of the permitted product. Thus the matching of missing label pairs in the last layer swaps the two labels of the consistent sign and fixes the others, giving $G_{(0\,1)}(q)$. Since $r_v=q$ and all $E_i$ are complete, the left side of~\eqref{eq:aligned-parity} is $6q^2-q^2=5q^2$, which is even unless $q$ is odd, precisely the excluded case.

\emph{Case 2. Two consistent signs.}
All $\tau_i=+1$. Let $S_g$ denote $S$ on the original graph induced by the good vertices. Put $H_b=\sum_{v\in B}d_v$ and $U=\sum_{i,a}\big||V_i^a\setminus B|-q\big|$. We have $b\le U=O(b+K/n)$. Indeed the deviations sum to $-b$, and any positive deviation $u$ forces at least $u$ wrong edges at each of the $q+o(n)$ good vertices opposite that group in a wrong rectangle.

Deleting $B$ leaves $3m-2\sum_{v\in B}h_v+O(b^2)$ missing pairs, of which $3nq-2qb+O(U^2)-K$ lie in wrong rectangles. In the expansion of the twelve products of group sizes each group occurs twice, giving the term $-2qb$. In the absence of missing opposite-sign pairs each $E_i$ would contribute to $S_g$ a signed product of spin sums of magnitude at most $U^2$. Bounding the number of missing opposite-sign pairs by subtraction gives
\begin{equation}\label{eq:aligned-correction}
 |S_g|\le K+2H_b-3\delta+O(U^2)\le K+H_b+o(K+b\eta n),
\end{equation}
since $H_b\le3\delta$, $K=o(n^2)$ and $b=o(\eta n)$.

Apply Claim~\ref{cl:matching} without spin reversals. Triangles with two bad vertices remove no good--good edge, and the initial matchings remove only same-sign edges between good vertices. The final matchings at $v$ use layers with indices differing by three, so their contribution to $S_g$ is $C_v$ up to a fixed sign.

If $b>0$, we may therefore choose the total matching contribution from a progression of step four extending at least $3H_b+b\eta n/2$ in both directions. If $b=0$, this contribution is zero. A triangle on a wrong base contributes $\pm2$ according to the centre spin, since the base spins are opposite and the two consecutive layers enter $S$ with opposite signs. Monochromatic triangles contribute zero. If $K+b>0$, the total contribution $P$ can take every value in an arithmetic progression of step four with endpoints $P_{\min},P_{\max}$. By~\eqref{eq:aligned-correction},
\[
 \min\{-P_{\min},P_{\max}\}\ge 3H_b+b\eta n/2+2K>|S_g|.
\]
If $K=b=0$, then $U=S_g=0$ and we take $P=0$. For each such $P$, the remaining graph is locally balanced with $T=0$. In each block, every vertex misses $o(n)$ neighbours on the opposite side. For the initial quotas of Section~\ref{sec:binary-quotas}, alternating the six identities~\eqref{eq:aligned-corr} gives $S_g-P=4\sum_i(-1)^i\lambda_i\equiv0\pmod4$. Hence $P=S_g$ is attainable, giving $S=0$, as required by Lemma~\ref{lem:spin-cycle}(ii).
\end{proof}

\subsection{The parity obstruction and the exact threshold}\label{sec:threshold}

In Lemma~\ref{lem:spin-cycle}(iii), condition~\eqref{eq:aligned-parity} is also necessary for a mixed decomposition. A mixed triangle contributes an odd number to $\sum_i e_i^{++}$ exactly when its centre lies in $V_j^+$, and there must be $p_j$ such triangles. For the exceptional graphs we can count directly.
\goodbreak\begin{proposition}\label{prop:obstruction}
For every odd $t$, the locally balanced graph $G_{(0\,1)}(t)$ has minimum partite degree $3t$ and no triangle decomposition.
\end{proposition}
\begin{proof}
Each vertex misses one group in each of the other two classes. Give labels $0,1$ the positive sign and labels $2,3$ the negative sign. There are $12t^2$ edges with equal endpoint signs and $36t^2$ edges altogether. Each triangle uses at least one equal-sign edge, so every triangle in a decomposition must be mixed.

Mark the positive groups $X_0,Y_1,Z_0$ and take the cyclic order $X,Y,Z$. Select all edges between the marked groups and, from each marked group, all edges to group $2$ in the next class and group $3$ in the preceding class. This selects $9t^2$ edges.

Every mixed triangle contains zero or two selected edges. Indeed, the endpoints of any edge between positive groups are either both unmarked or both marked. In the latter case exactly one of the two edges to the negative vertex is also selected. If the triangle has just one positive vertex, the two negative labels are distinct. Thus either both edges at the positive vertex are selected or neither is. This contradicts the odd count $9t^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Proposition~\ref{prop:obstruction}, the exceptional graphs have no decomposition even without prohibitions. For these graphs $p=n/4$, so the bound on $p+f$ forces $f=0$.

Outside this family, $p\le n/4$ and $f\le\xi n$ suffice for some absolute $\xi>0$ and all sufficiently large $n$. Otherwise counterexamples with $n\ge k$ and $f\le n/k$ for each $k$ give a sequence with $f=o(n)$. Theorems~\ref{thm:nine} and~\ref{thm:near} exclude nine-cycle and binary subsequences, so Theorem~\ref{thm:down}\textup{(S)} gives a contradiction. For $f>\xi n$ and $p+f\le n/4$ apply Theorem~\ref{thm:down}\textup{(D)} with $\eta=\xi$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:threshold}]
The upper bound follows from Theorem~\ref{thm:main}. Proposition~\ref{prop:obstruction} supplies the extra unit when $n\equiv4\pmod8$.

For the general lower bound, let $n>3$, $q=\lfloor n/4\rfloor$ and $h=q+1$. In each class, give $a=\lfloor n/2\rfloor$ vertices the positive sign and the remaining $b=n-a$ vertices the negative sign. Between each pair of classes, delete an $h$-regular bipartite graph within each sign. This is possible by cyclic shifts since $h\le a\le b$. The remaining graph $G$ has all partite degrees equal to $n-h=\lceil3n/4\rceil-1$. Each triangle uses at least one equal-sign edge, and a fractional triangle decomposition of $G$ would have total weight $n(n-h)$. However, the number of equal-sign edges is
\[
 3(a^2+b^2-nh)=n(n-h)+\tfrac12\bigl(3(b-a)^2-n(4h-n)\bigr)<n(n-h),
\]
since $b-a\le1$ and $4h-n\ge1$. Thus $G$ has no fractional triangle decomposition.

We now use the same construction to show that the bound in Theorem~\ref{thm:unified} is sharp for $A=\varnothing$. For $n\ge8$ we can choose the deleted graphs so that their union has a triangle decomposition. For each sign, identify the corresponding groups in $X,Y,Z$ with $\Z/s\Z$, where $s$ is their common size. For each $x\in\Z/s\Z$ take the triples $(x,y,z)$ given by
\[
 (x,x+j,x+2j)\quad(0\le j<q),\qquad (x,x+q,x+1).
\]
For each of the $h$ choices of shifts, every vertex of this sign occurs once as $x$ varies. The differences $(y-x,z-x,z-y)$ are $(j,2j,j)$ and $(q,1,1-q)$, respectively. In each coordinate the $h$ values are distinct modulo $s$, since $s\ge2q$, $q\ge2$ and the residue of $1-q$ is $s+1-q>q$. Thus no pair occurs twice. Taking both signs gives a partial Latin square $P$ with $\Delta(P)=h$ whose triangles give the required deletions. Any fractional completion gives weight one to each triple of $P$, so its restriction to the triangles of $G$ would be a fractional triangle decomposition of $G$, a contradiction.
\end{proof}

\section{Sharpness and further applications}\label{sec:consequences}

We complete the proof of sharpness in Theorem~\ref{thm:unified}, determine the fractional avoidance threshold and prove Theorem~\ref{thm:array-thresholds}\textup{\ref{it:regular-avoidance}}. We then apply Theorem~\ref{thm:local} and its weighted version to fractional Steiner triple systems and $K_r$-decompositions.

\subsection{Latin squares and avoidable arrays}\label{subsec:latin-arrays}

The construction in Section~\ref{sec:threshold} shows that Theorem~\ref{thm:unified} is sharp for $A=\varnothing$. For $P=\varnothing$, we use Lee's forbidden label triples~\cite[proof of Proposition~1.7]{Lee} with multiplicities chosen separately in each class.

\begin{proposition}\label{upper}
For every $n\ge1$, there is an array $A$ with $m(A)=\lfloor n/4\rfloor+1$ such that $|A\cap L|$ is odd for every Latin square $L$ of order $n$.
\end{proposition}
\begin{proof}
Put $q=\lfloor n/4\rfloor$. Label each class by $\Gamma$ and take $A=A_0(\lambda)$. We choose the multiplicities so that $\phi(K)=1$ in~\eqref{par}.

For odd $n$ use the same multiplicities in all classes, each $q$ or $q+1$, with the multiplicity of zero odd. This is possible since $n-4q\in\{1,3\}$. In~\eqref{par} the determinant vanishes and the first term is odd.

For even $n$ give each class $q$ copies of each nonzero label and $n-3q-1$ zeros. These $n-1$ labels sum to zero in $\F$. Give the remaining vertex a different nonzero label in each class. Then $s_X+s_Z,s_Y+s_Z$ are distinct and nonzero, so the determinant in~\eqref{par} is one.

The largest multiplicity is $q+1$. For $n\ge3$, each class uses at least three labels, so the set of labels in $Y$ meets every translate of the set of labels in $Z$. Thus every label in $X$ is a sum of two labels, one from each of $Y,Z$. For $n\le2$ the zero-labelled vertices in $Y,Z$ forbid the unique zero-labelled vertex in $X$. Hence $m(A)=q+1$. In particular, $m(A)=2$ when $n=6$.
\end{proof}

We next consider fractional completion and avoidance. A \emph{fractional
Latin square} is a nonnegative array on $X\times Y\times Z$ with all
line sums equal to one. It extends $P$ if it has weight one on $P$ and
avoids $A$ if it has weight zero on $A$. Let $a^*(n)$ be the largest
integer $m$ such that every array $A$ of order $n$ with $m(A)\le m$ is
avoided by some fractional Latin square.

\begin{corollary}\label{cor:restricted}
For a partial Latin square $P$ and a forbidden array $A$ compatible with $P$, the condition $4\Delta(P)+3m(A)\le n$ guarantees a fractional Latin square extending $P$ and avoiding $A$.
\end{corollary}
\begin{proof}
Delete the edges of the triangles of $P$ from $K_{n,n,n}$ and forbid each surviving triangle in $A$. The graph is locally balanced with minimum partite degree $n-\Delta(P)$. Apply Corollary~\ref{cor:domain} with $a=\Delta(P)/n$, $b=m(A)/n$ and restore $P$ with unit weights.
\end{proof}
\begin{theorem}\label{thm:avoid}
For every $n\ge1$, the fractional avoidance threshold is $a^*(n)=\lfloor n/3\rfloor$.
\end{theorem}
\begin{proof}
Take $P=\varnothing$ in Corollary~\ref{cor:restricted} for the lower bound. For the upper bound we adapt the three-block construction of Pebody recorded in~\cite[p.~8]{CO}. Choose nonnegative integers $a,b,c$ of sum $n$, differing by at most one if $3\nmid n$ and equal to $k+1,k,k-1$ if $n=3k$. In each class use labels $1,2,3$ with multiplicities $a,b,c$, respectively. Forbid triples with all three labels equal. Each pair loses at most $\lfloor n/3\rfloor+1$ extensions. An allowed triple covers at most one equal-label pair, but there are
\[
 3(a^2+b^2+c^2)=n^2+(a-b)^2+(b-c)^2+(c-a)^2>n^2
\]
such pairs. A fractional Latin square has total weight $n^2$, so it cannot cover all these pairs. Each pair has at least $n-\lfloor n/3\rfloor-1$ allowed extensions, proving sharpness in the tripartite case of Theorem~\ref{thm:local}.
\end{proof}

\subsection{Regular forbidden arrays}\label{subsec:regular-arrays}

We prove Theorem~\ref{thm:array-thresholds}\textup{\ref{it:regular-avoidance}}. By Theorem~\ref{thm:down}\textup{(K)}, near $n/4$ it suffices to determine when a zero-sum array with $\phi(K)=1$ extends to an $m$-regular array.

Throughout the proof, each label occurs in each class. If $A_0=A_0(\lambda)$ is contained in an $m$-regular array, every label class has size at most $m$. Write
\[
 |X_i|=m-a_i,\qquad |Y_i|=m-b_i,\qquad |Z_i|=m-c_i,\qquad d=4m-n.
\]
Then $a,b,c$ are nonnegative integer vectors, each with entries summing to $d$. We assume that $d$ is bounded and $n$ is sufficiently large. Let $T_{ijk}$ count the added triples of labels $(i,j,k)$. Thus $T_{ijk}=0$ when $i+j+k=0$ and
\begin{equation}\label{eq:label-margins}
 \sum_k T_{ijk}=D^{XY}_{ij}:=(m-a_i)(m-b_j)c_{i+j},
\end{equation}
with the other two equations obtained cyclically.

We record a count valid also for signed solutions supported on nonzero-sum triples. For $u=(i,j,k)$ with $i+j+k=0$, put $L_u=\sum_{h\ne0}T_{i+h,j+h,k+h}$. Translate the labels in the three classes by $i,j,k$, respectively, so that $u$ becomes $000$. Using the translated indices, put
\[
 N=\sum_{r,s}D^{XY}_{rs},\quad
 P=\sum_{\rm cyc}\sum_s D^{XY}_{0s},\quad
 E=\sum_{\rm cyc}\sum_r D^{XY}_{rr},\quad
 R=\sum_{\rm cyc} D^{XY}_{00},
\]
where the cyclic sums run over $XY,YZ,ZX$. Then
\begin{equation}\label{eq:label-diagonal}
 L_u=(P+E-N)/2-R=m^2(a_0+b_0+c_0-d/2)+O(m).
\end{equation}
Indeed, a nonzero-sum triple with $p$ zero labels, $e$ equal-label pairs and $r$ pairs of zeros contributes $(p+e-1)/2-r$ to the first expression. This is one for three equal nonzero labels and zero otherwise. The second equality follows from~\eqref{eq:label-margins}.

\begin{lemma}\label{lem:regular-necessary}
If every label occurs in each class, $\phi(K)=1$ and $A_0$ is contained in an $m$-regular array, then $m\equiv n\pmod2$ and $d\ge5$.
\end{lemma}
\begin{proof}
By~\eqref{eq:zero-sum-parity}, any $r$-regular array meets $A_0$ in $r\phi(K)$ triples modulo two. Taking the full array and the given $m$-regular array gives $n\equiv |A_0|\equiv m\pmod2$. If $d=0$, all label classes have size $n/4$, giving $\phi(K)=0$ by~\eqref{par}.

Suppose $1\le d\le4$. Since the vector entries are integers, $L_u\ge0$ and~\eqref{eq:label-diagonal} imply, in the original indices,
\[
 a_i+b_j+c_{i+j}\ge d/2\qquad(i,j\in\Gamma).
\]
If one vector has no zero entry, then $d=4$ and it is all ones. The inequality forces a second all-ones vector, as zeros in both other vectors would give a sum of one. Thus two of $s_X,s_Y,s_Z$ agree and $n$ is even, contrary to~\eqref{par}.

Suppose each vector has a zero. If $a_i=a_{i'}=0$ for $i\ne i'$, take $b_j=0$. Then $c_{i+j},c_{i'+j}\ge d/2$, so $d$ is even and both entries equal $d/2$. Interchanging $b,c$ gives $s_Y=s_Z=(d/2)(i+i')$, again a contradiction. The same holds cyclically.

Thus each vector has a unique zero, at $r_X,r_Y,r_Z$, respectively. For $d=3$ all other entries are one, contradicting the inequality at two zeros. For $d=4$ the unique entry of $a$ equal to two occurs at $r_Y+r_Z$, and similarly for $b,c$. Hence $s_X=s_Y=s_Z=r_X+r_Y+r_Z$, a contradiction.
\end{proof}

The next lemma reduces the construction to the $48$ nonzero-sum label triples. Write $\partial T$ for the three pair marginals of a table $T$ and $D$ for the demands in~\eqref{eq:label-margins} and its cyclic forms.

\begin{lemma}\label{lem:regular-lift}
Suppose $m\equiv n\pmod2$. If a real table $w$ supported on nonzero-sum triples satisfies $\sum_k w_{ijk}=c_{i+j}$ and the two cyclic equations, there is a signed integer table $T$ on the same domain with
\[
 \partial T=D,\qquad T_{ijk}=m^2w_{ijk}+O(m).
\]
Any nonnegative integer solution of $\partial T=D$ on this domain gives an $m$-regular array containing $A_0$.
\end{lemma}
\begin{proof}
Put $U=\lfloor m^2w\rfloor$ entrywise. The demands $D-\partial U$ are $O(m)$ and locally balanced, since we obtain $D$ by assigning $m$ to each pair, subtracting the contributions of $A_0$ and grouping by labels.

Allowing all label triples, realize the residual demands by a signed integer table of total absolute weight $O(m)$. First clear each pair of nonzero labels using the triangle with third label zero. At each nonzero label the two remaining demands agree by local balance, so use the triangle with the other two labels zero. The three remaining demands agree and can be cleared with $000$.

For zero-sum label triples $u,v$, possibly equal, take two vertex-disjoint triangles with these labels in $K_{4t,4t,4t}$, with $t$ large and $t$ vertices of each label in each class. Forbid only zero-sum triples and use the absorber for this pair from the proof of Lemma~\ref{lem:pair-absorption}. For each label triple, subtract its multiplicity in the empty state from its multiplicity in the full state. This gives a signed integer table $Q_{u,v}$ of bounded total absolute weight supported on nonzero-sum triples. The absorber edges cancel, so $\partial Q_{u,v}=\partial(e_u+e_v)$, where $e_u$ denotes the unit table at $u$.

Write the residual table as a sum of signed unit tables. Since $\omega$ depends only on the endpoint labels and $U$ contributes zero modulo two, the number of zero-sum terms is congruent to $m\phi(K)-|A_0|\equiv(m-n)\phi(K)\equiv0\pmod2$ by~\eqref{eq:zero-sum-parity}. Pair these terms. Up to sign, replace $e_u+e_v$ by $Q_{u,v}$ and $e_u-e_v$ by $Q_{u,v}-Q_{v,v}$. The margins are unchanged and the total absolute weight remains $O(m)$. Adding $U$ proves the first assertion.

For the second assertion, let $T$ be a nonnegative integer solution of $\partial T=D$ supported on the nonzero-sum triples. Split the label classes into vertices, first in $X$, then in $Y$, then in $Z$. In the multiset given by $T$, maintain multiplicity $\sigma_u\sigma_v c_{i+j}$ for groups $u\subseteq X_i$, $v\subseteq Y_j$ of sizes $\sigma_u,\sigma_v$, and similarly on the other layers.

To split off one vertex from a group of size $r>1$, take its bipartite link. All degrees are divisible by $r$. Select a subgraph with each degree divided by $r$, taking between $\lfloor\mu/r\rfloor$ and $\lceil\mu/r\rceil$ copies of each edge of multiplicity $\mu$. The fractional choice $\mu/r$ is feasible, so flow integrality gives such a subgraph. This preserves the pair multiplicities required after the split. When we start splitting $Z_k$, the multiplicity of each $xy\in X_i\times Y_j$ in its link is at most its total multiplicity $c_{i+j}\le d<|Z_k|$. If $\mu\le r$, the new vertex receives at most one copy and the remainder has at most $r-1$ copies. Thus the final triples are distinct. Adding them to $A_0$ gives the required array.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:array-thresholds}\textup{\ref{it:regular-avoidance}}]
Let $m_0=\min\{m\in\mathbb Z:4m-n\ge5,\ m\equiv n\pmod2\}$. We show that $a_{\rm reg}(n)=m_0-1$, which gives the stated formula by considering $n$ modulo eight.

We first show that $a_{\rm reg}(n)\ge m_0-1$. If an $m$-regular array $A$ with $m<m_0$ is unavoidable, Theorem~\ref{thm:unified} gives $m>n/4$. Since $m_0\le\lfloor n/4\rfloor+3$, Theorem~\ref{thm:down}\textup{(K)} gives a labelling using all four labels in each class with $A_0\subseteq A$ and $\phi(K)=1$. This contradicts Lemma~\ref{lem:regular-necessary}.

For the reverse inequality, we construct an unavoidable $m_0$-regular array. Set $m=m_0$, so $5\le d=4m-n\le12$. Choose the following vectors, writing $2111$ for $(2,1,1,1)$ in label order $0,1,2,3$, and similarly for the others.
\[
\begin{array}{c|cccccccc}
 d&5&6&7&8&9&10&11&12\\ \hline
 a&2111&2211&2122&1322&2322&3322&2333&2433\\
 b&2111&2121&2122&1232&2322&3232&2333&2343\\
 c&2111&2112&2122&2222&2322&3223&2333&3333
\end{array}
\]
For odd $d$ the three vectors agree and $m-2$ is odd. For even $d$ the three sums $s_X,s_Y,s_Z$ are distinct. Thus $\phi(K)=1$ in every case by~\eqref{par}.

Set $w_{ijk}=0$ if $i+j+k=0$. Otherwise put
\begin{equation}\label{eq:regular-weights}
 24w_{ijk}=9(a_{j+k}+b_{i+k}+c_{i+j})+3(a_i+b_j+c_k)-7d.
\end{equation}
Summing over $k\ne i+j$ gives $\sum_k w_{ijk}=c_{i+j}$, and similarly for the other two margins. For $d=8$ subtract $\frac1{24}\sum_{r=1,2}(e_r-e_3)^{\otimes3}$ from $w$, where $e_r$ is the unit vector at $r$. Both boxes avoid zero-sum triples and the correction has zero pair marginals.

For $u=(i,j,k)$ of sum zero put $B_u=\{(i+h,j+h,k+h):h\ne0\}$. We show that $w$ is positive on all nonzero-sum triples except for the following sets, where it vanishes.
\[
 B_{231}\cup B_{312}\quad(d=6),\qquad B_{000}\quad(d=8).
\]
Here $231$ denotes $(2,3,1)$, and similarly for the other triples. For $t=i+j+k\ne0$, the first three entries in~\eqref{eq:regular-weights} are evaluated at $i+t,j+t,k+t$.

For $d=5,9$ all entries are at least $\ell=(d-1)/4$, giving $24w_{ijk}\ge8\ell-7>0$. For $d=7,11$ each vector is constant $\ell=(d+1)/4$ except for one entry $\ell-1$ at the same label $v$. If $p,q$ count the occurrences of $v$ after and before translation by $t$, then
\[
 24w_{ijk}=8\ell+7-9p-3q,\qquad p+q\le3.
\]
For $d=7$ we have $v=1$ and $p\le2$ since the translated triple has sum zero. This gives positivity in both cases.

For $d=6$, each vector has entries one and two, with the twos on $\{0,1\},\{0,2\},\{0,3\}$, respectively. Let $p,q$ count the twos after and before translation. Then $24w_{ijk}=-6+9p+3q$ and $p+q\ge2$, since translation interchanges the two values in two coordinates. If $p=0$, the translated triple has sum zero and must be $231$ or $312$. In either case $q=2$.

For $d=8$ put $u=(-1,1,0,0)$ and $v=(-1,0,1,0)$. Before the correction,
\[
 24w_{ijk}=16+9(u_{i+t}+v_{j+t})+3(u_i+v_j).
\]
This is positive unless $i+t=j+t=0$, when $i=j=k=t$. At $111,222,333$ the values $1,1,-2$ become zero after the correction. At every other affected triple the original value is at least seven and changes by one. For $d=10,12$ we add eight to the uncorrected values of $24w$ for $d=6,8$, respectively.

Take the integer table $T$ from Lemma~\ref{lem:regular-lift}. Its entries are positive wherever $w>0$. For the remaining blocks, substituting the displayed vectors into~\eqref{eq:label-margins} and the exact count in~\eqref{eq:label-diagonal} gives
\[
 L_{231}=L_{312}=3m/2-3\quad(d=6),\qquad L_{000}=3m/2-4\quad(d=8).
\]
To transfer one unit between the entries of $B_u$ indexed by $h$ and $h'$, add alternating signs on $u+\{h,h'\}^3$, starting with a minus sign at the entry to be decreased. The two opposite corners receive opposite signs. All eight triples have nonzero sum, and the margins are unchanged. For $d=6$ this box misses the other exceptional block, since the two centres differ by $(1,2,3)$ and each point of the box uses only two possible shifts from its centre.

Use $O(m)$ such transfers to make the three entries in each block differ by at most one. They are then positive, and all other entries on the nonzero-sum triples remain $\Theta(m^2)$. Lemma~\ref{lem:regular-lift} now gives an $m_0$-regular array containing $A_0$. Since $\phi(K)=1$, it is unavoidable.
\end{proof}

\subsection{Fractional Steiner triple systems}\label{subsec:frac-sts}

For a nonempty $3$-graph $\mathcal H$ on $n$ vertices, let $\partial\mathcal H$ be the graph of pairs lying in a triple of $\mathcal H$ (the shadow) and $\delta_2^+$ the minimum number of triples containing a shadow edge. A perfect fractional Steiner triple system assigns nonnegative weights to the triples so that the weights through each shadow edge sum to one. Following Lee and Zheng~\cite{Lee,Zheng}, let $\theta^f_{\rm STS}(\varepsilon)$ be the infimum of $c\in[0,1]$ such that $\delta(\partial\mathcal H)\ge(1-\varepsilon)(n-1)$ and $\delta_2^+\ge c(n-2)$ guarantee such a system for all large $n$. Write $\theta^*_{\rm STS}=\lim_{\varepsilon\downarrow0}\theta^f_{\rm STS}(\varepsilon)$. For the integral problem, see Lee~\cite{Lee}. Recently, Zhang and Ge~\cite{ZG} determined the exact minimum codegree threshold for a spanning Steiner triple system for all sufficiently large $n\equiv1,3\pmod6$.

\begin{samepage}
The following theorem confirms a conjecture of Lee~\cite[Conjecture~5.1]{Zheng}.
\begin{theorem}\label{thm:sts}
If $\delta_2^+(\mathcal H)\ge\tfrac23\Delta(\partial\mathcal H)$, then $\mathcal H$ has a perfect fractional Steiner triple system. In particular, $\theta^f_{\rm STS}(\varepsilon)=\theta^*_{\rm STS}=2/3$ for every $0\le\varepsilon<1$.
\end{theorem}
\end{samepage}
\begin{proof}
Apply Theorem~\ref{thm:local} to the shadow with $E(\mathcal H)$ as the allowed triangles. For fixed $c>2/3$ we have $c(n-2)\ge2(n-1)/3$ for large $n$.

For Lee's lower bound~\cite[Proposition~5.2]{Zheng}, partition $3a$ vertices into three equal sets, $a\ge2$, and allow all triples except those meeting all three sets. The shadow is complete and $\delta_2^+=2a-2$. Every allowed triple uses an internal pair, so $3\binom a2<\binom{3a}2/3$ precludes a fractional system. The ratios $(2a-2)/(3a-2)$ and $(2a-2)/(3a-1)$ tend to $2/3$, giving the threshold lower bound even at $\varepsilon=0$ and sharpness in Theorem~\ref{thm:local} for ordinary graphs, respectively.
\end{proof}

\subsection{Clique decompositions}\label{subsec:cliques}

In an $r$-partite graph, local balance means that each vertex has the same degree into all other classes. Write $\hat\delta$ for the minimum partite degree. A fractional $K_r$-decomposition assigns nonnegative weights to the $r$-cliques so that the weights through each edge sum to one.

For $r\ge4$, known bounds include $(1-1/(30r^2))n$ for locally balanced $r$-partite graphs with $n$ vertices in each class (for fixed $r$ and large $n$)~\cite{LSYZ} and $(1-1/(100r))n$ for ordinary graphs on $n$ vertices~\cite{Montgomery}.

We use Theorem~\ref{thm:weighted} and Lemma~\ref{lem:capacity} to bound the triangle weights in the induction step.

\begin{proposition}\label{prop:partite-cliques}
For $r\ge4$, every locally balanced $r$-partite graph with $n$ vertices in each class and $\hat\delta\ge (1-8/(29r-38))n$ has a fractional $K_r$-decomposition.
\end{proposition}
\begin{proof}
Put $D_3=3$, $D_4=8$ and $D_r=D_{r-1}+3+3/D_{r-1}$ for $r\ge5$. We prove by induction that any symmetric cross-pair densities $0\le W\le1+1/D_r$ on $r$ finite probability spaces, with all row integrals one, are the pair marginal densities of a joint law. Omit atoms of zero mass. For $r=3$ allow every triple of active pairs. The inequality $\min(a,b)\ge a+b-4/3$ for $a,b\le4/3$ gives $c_{ij}\ge2/3$ in Theorem~\ref{thm:weighted}. The pair marginals give total mass one.

In the induction step ($r\ge4$) put $e=1/D_r$, $f=1/D_{r-1}$ and $c=(1+f)/(1+e)$. On any three classes we seek a density $T$ with pair marginals $W$ and
\[
 0\le T_{ijk}\le U_{ijk}:=cW_{ij}W_{ik}W_{jk}.
\]
Write $H=1+e-W$, so all rows of $H$ have integral $e$. Put
$s_{ij}=\mathbb E_k W_{ik}W_{jk}=1-e^2+\mathbb E_k H_{ik}H_{jk}$. We realize the excess over $W$ and subtract it from $U$. The excess demands $R_{ij}=\mathbb E_k U_{ijk}-W_{ij}$ are locally balanced, since $\mathbb E_{j,k}U_{ijk}-1$ gives the row integral in either direction. With $a=f-(1+f)e>0$ they satisfy
\[
 R_{ij}=W_{ij}(cs_{ij}-1)\ge aW_{ij},\qquad
 d_i=\mathbb E_j R_{ij}\le c(1+e^3)-1=a+(1+f)e^2,
\]
since $\mathbb E_{j,k}W_{ij}W_{ik}W_{jk}=1+e^3-\mathbb E_{j,k}H_{ij}H_{ik}H_{jk}$ for fixed $i$.

To apply Lemma~\ref{lem:capacity} to $R$, delete any family $\mathcal B$ from the support of $U$ with $\mathbb E_k\mathbf1_{\mathcal B}U_{ijk}\le R_{ij}$ at every pair. Write $\mathcal A$ for the remaining support. For $W_{ij}>0$, use $\min(W_{ik},W_{jk})\ge W_{ik}W_{jk}/(1+e)$ to obtain
\[
 \mathbb E_k\mathbf1_{\mathcal A}W_{ik}W_{jk}\ge s_{ij}-R_{ij}/(cW_{ij})=1/c,\qquad
 \mathbb E_k\mathbf1_{\mathcal A}\min(R_{ik},R_{jk})\ge\frac{a}{c(1+e)}\ge\tfrac23\big(a+(1+f)e^2\big).
\]
Indeed, writing $L=D_{r-1}$ and $D=D_r$, the last inequality is equivalent to
$(L-2)D(D-L-1)\ge2(L+1)^2$. Equality holds at $(L,D)=(3,8)$, and for $L\ge8$ the difference is $L-5-21/L-18/L^2\ge0$.
Thus Theorem~\ref{thm:weighted} realizes $R$ on $\mathcal A$. Lemma~\ref{lem:capacity} gives a realization $0\le B\le U$ of $R$, so $T=U-B$ works.

Choose such a $T$ for each triple of classes containing the first. Sample $w$ according to the first measure. In every other class, multiply the mass at $i$ by $W_{wi}$. The new masses sum to one by the row condition. Omit zero masses, as $T_{wij}=0$ if $W_{wi}W_{wj}=0$. The densities $T_{wij}/(W_{wi}W_{wj})$ are at most $cW_{ij}\le1+f$ and have row integrals one for the new measures by $\mathbb E_j T_{wij}=W_{wi}$. Apply the induction hypothesis to the remaining classes and average the resulting distributions over $w$. This recovers $W_{wi}$ by the change of measure and $W_{ij}$ by $\mathbb E_w T_{wij}=W_{ij}$.

To normalize the graph demands set $t=(r-1)/4$ and $\alpha=1/(D_r+1+t)\ge8/(29r-38)$ since $D_r\le8+27(r-4)/8$. Starting with the adjacency matrix $A$, repeatedly subtract a maximal common positive weight from the edges of a transversal $K_r$ while keeping all weights nonnegative and each weighted partite degree $nd_i$ at least $n(1-\alpha)$. Each subtraction preserves local balance and either removes a support edge or makes a new degree tight, so the process terminates.

Let $u_i=d_i-1+\alpha$ be the final surplus. We claim the common class mean $M$ of $d_i$ is at most $1-\alpha+t\alpha^2$. Otherwise each class has total surplus above $(r-1)\alpha^2n/4$. Build a clique in the support of $A$. At each step choose a vertex $i$ of largest positive surplus among the common neighbours in all unused classes. Since $A\le1$, at most $(1-d_i)n=(\alpha-u_i)n$ candidates are lost in each other unused class, each with surplus at most $u_i$. The loss there is at most $u_i(\alpha-u_i)n\le\alpha^2n/4$. Thus positive surplus remains after $r-1$ steps, giving another clique on which to subtract weight.

With masses $d_i/(nM)$, the residual matrix $A$ gives densities
\[
 W_{ij}=\frac{M A_{ij}}{d_i d_j}\le\frac{1-\alpha+t\alpha^2}{(1-\alpha)^2}\le1+\frac1{D_r}
\]
with row integrals one. The last inequality reduces to $D_r(D_r+2t)\le(D_r+t)^2$. The joint law from the induction assigns mass $A_{ij}/(n^2M)$ to each pair and hence is supported on cliques. Multiply by $n^2M$ and restore the saved weights.
\end{proof}

The recurrence gives $D_r=3r+O(\log r)$. By Proposition~3.1 and the inequality before Corollary~1.6 of~\cite{BKLOT}, the fractional partite threshold is at least $1-1/(r+1)$. Thus the difference between one and the fractional partite threshold is of order $1/r$.

Proposition~\ref{prop:partite-cliques} holds also for ordinary graphs on $n$ vertices with $\delta$ replacing $\hat\delta$. Take $r$ copies of the vertex set and lift each edge in both directions between each pair of copies. The resulting graph is locally balanced and its $r$-cliques project to cliques since there are no loops. Sum the weights given by Proposition~\ref{prop:partite-cliques} over the lifts of each clique and divide by $r(r-1)$, the number of lifts of each edge.

For fixed $r\ge4$, $\varepsilon>0$ and sufficiently large $n$, the bound $(1-8/(29r-38)+\varepsilon)n$ gives integral $K_r$-decompositions. For minimum partite degree in $r$ classes of size $n$ we require local balance~\cite[Corollary~1.6]{BKLOT}. For minimum degree in an ordinary graph on $n$ vertices we require $r-1$ to divide every degree and $\binom r2$ to divide the edge count~\cite[Corollary~1.2]{GKLMO}.

\subsection*{Declaration of generative AI use}

The authors used ChatGPT (GPT-6 Pro and GPT-6.3 Astra) to develop the proofs and to help draft and revise the manuscript. The authors have independently verified the proofs and take full responsibility for the content of this paper.


\begin{thebibliography}{10}
\pdfbookmark[1]{References}{refs}

\bibitem{ABLP}
J.~Allsop, C.~Bowtell, T.~Lesgourgues, and K.~Petrova.
\newblock Improved bounds on completion of partial Latin squares.
\newblock {\em arXiv preprint arXiv:2609.37877}, 2026.

\bibitem{Andren}
L.~J. Andr\'{e}n.
\newblock {\em On Latin squares and avoidable arrays}.
\newblock Ph.D. thesis, Ume\r{a} University, 2010.

\bibitem{ACO}
L.~J. Andr\'{e}n, C.~J. Casselgren, and L.-D.~\"{O}hman.
\newblock Avoiding arrays of odd order by Latin squares.
\newblock {\em Combin. Probab. Comput.}, 22(2):184--212, 2013.

\bibitem{ACM}
L.~J. Andr\'{e}n, C.~J. Casselgren, and K.~Markstr\"{o}m.
\newblock Restricted completion of sparse partial Latin squares.
\newblock {\em Combin. Probab. Comput.}, 28(5):675--695, 2019.

\bibitem{BKLOT}
B.~Barber, D.~K\"{u}hn, A.~Lo, D.~Osthus, and A.~Taylor.
\newblock Clique decompositions of multipartite graphs and completion of
  Latin squares.
\newblock {\em J. Combin. Theory Ser. A}, 151:146--201, 2017.

\bibitem{CO}
J.~Cutler and L.-D.~\"{O}hman.
\newblock Latin squares with forbidden entries.
\newblock {\em Electron. J. Combin.}, 13(1):Paper No.~R47, 2006.

\bibitem{DH}
D.~E. Daykin and R.~H\"{a}ggkvist.
\newblock Completion of sparse partial Latin squares.
\newblock In B.~Bollob\'{a}s, editor, {\em Graph Theory and Combinatorics}
  (Cambridge, 1983), pages 127--132. Academic Press, London, 1984.

\bibitem{DHLP}
M.~Delcourt, C.~Henderson, T.~Lesgourgues, and L.~Postle.
\newblock Beyond Nash-Williams: Counterexamples to clique decomposition
  thresholds for all cliques larger than triangles.
\newblock {\em Proc. Amer. Math. Soc.}, 154(10):4107--4125, 2026.

\bibitem{DLP}
M.~Delcourt, T.~Lesgourgues, and L.~Postle.
\newblock Triangle decompositions of two-dimensional simplicial complexes.
\newblock {\em arXiv preprint arXiv:2611.28360}, 2026.

\bibitem{DP}
M.~Delcourt and L.~Postle.
\newblock A proof of Nash-Williams' conjecture.
\newblock {\em arXiv preprint arXiv:2606.11178}, 2026.

\bibitem{EGJ}
S.~Ehard, S.~Glock, and F.~Joos.
\newblock Pseudorandom hypergraph matchings.
\newblock {\em Combin. Probab. Comput.}, 29(6):868--885, 2020.

\bibitem{GKLMO}
S.~Glock, D.~K\"{u}hn, A.~Lo, R.~Montgomery, and D.~Osthus.
\newblock On the decomposition threshold of a given graph.
\newblock {\em J. Combin. Theory Ser. B}, 139:47--127, 2019.

\bibitem{Gustavsson}
T.~Gustavsson.
\newblock {\em Decompositions of large graphs and digraphs with high minimum degree}.
\newblock Ph.D. thesis, Stockholm University, 1991.

\bibitem{Hagg}
R.~H\"{a}ggkvist.
\newblock A note on Latin squares with restricted support.
\newblock {\em Discrete Math.}, 75(1--3):253--254, 1989.

\bibitem{HC}
H.~He and G.~Cheng.
\newblock Fractional triangle decompositions at partite minimum degree
  $4n/5$.
\newblock {\em arXiv preprint arXiv:2609.31758}, 2026.

\bibitem{Lee}
H.~Lee.
\newblock Toward a high-dimensional Dirac's theorem.
\newblock {\em SIAM J. Discrete Math.}, 39(2):657--680, 2025.

\bibitem{LSYZ}
S.~Longbrake, M.~Simkin, L.~Yepremyan, and M.~Zheng.
\newblock An improved minimum degree threshold for fractional clique
  decompositions in partite graphs.
\newblock {\em arXiv preprint arXiv:2611.08432}, 2026.

\bibitem{MontgomeryPartite}
R.~Montgomery.
\newblock Fractional clique decompositions of dense partite graphs.
\newblock {\em Combin. Probab. Comput.}, 26(6):911--943, 2017.

\bibitem{Montgomery}
R.~Montgomery.
\newblock Fractional clique decompositions of dense graphs.
\newblock {\em Random Structures Algorithms}, 54(4):779--796, 2019.

\bibitem{ZG}
M.~Zhang and G.~Ge.
\newblock Exact minimum codegree thresholds for Steiner triple systems in
  $3$-uniform hypergraphs.
\newblock {\em arXiv preprint arXiv:2612.36405}, 2026.

\bibitem{Zheng}
M.~Zheng.
\newblock Codegree conditions for (fractional) Steiner triple systems.
\newblock {\em SIAM J. Discrete Math.}, 40(3):959--987, 2026.

\end{thebibliography}
\end{document}